\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs,array}
\usepackage{tikz}
\usetikzlibrary{calc,patterns,arrows.meta}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ER}{\exists\mathbb{R}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\CBP}{\mathsf{CBP}}
\newcommand{\RmNP}[1]{\mathcal R_m^{\NP}(#1)}
\newcommand{\Rmp}[1]{\mathcal R_m^p(#1)}
\newcommand{\PT}{\mathsf{P}}
\newcommand{\PosSLP}{\mathsf{PosSLP}}
\newcommand{\NPS}{\NP^{\PosSLP}}
\newcommand{\HAP}{\mathrm{HAP}}
\newcommand{\HPP}{\mathrm{HPP}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\rot}{\mathrm{rig}}
\newcommand{\cv}{\mathrm{conv}}
\newcommand{\simp}{\mathrm{simple}}
\newcommand{\ETRINV}{\textnormal{\textsc{ETR-Inv}}}
\newcommand{\ALS}{\textnormal{\textsc{Affine-Length-Sum}}}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\cl}{cl}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\left|#1\right|}

\title{\LARGE Minimizing the Convex Hull of a Polygon Packing\\[3pt]
\large Exact Complexity of Area and Perimeter under Translations and Rigid Motions}
\author{\href{https://orcid.org/0009-0001-9786-9751}{Tonan Kamata}\\
  \small JAIST, Japan\\
  \footnotesize\texttt{kamata@jaist.ac.jp}
  \and \href{https://orcid.org/0009-0007-8119-9267}{Keigo Oka}\\
  \small Google\thanks{Work done in a personal capacity.}\\
  \footnotesize\texttt{ogiekako@gmail.com}
  \and Yushi Uno\\
  \small Osaka Metropolitan University, Japan\\
  \footnotesize\texttt{yushi.uno@omu.ac.jp}}
\date{}
\hypersetup{pdfauthor={Tonan Kamata, Keigo Oka, Yushi Uno},pdftitle={Minimizing the Convex Hull of a Polygon Packing},
 pdfsubject={Exact complexity of area and perimeter under translations and rigid motions}}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
We study the exact complexity of packing polygons with pairwise disjoint
interiors subject to a bound on the area or perimeter of their convex hull.
Vertex coordinates and the threshold are rationals encoded in binary.
Placements use real parameters. Under translations, the area problem is complete for the
existential theory of the reals. The corresponding perimeter problem is complete for
nondeterministic polynomial time with a $\PosSLP$ oracle. Allowing rotations
makes both problems complete for the existential theory of the reals.
Each result holds for convex pieces and for arbitrary simple polygons.
The translational reductions encode products by supporting chords and
sums of Euclidean lengths by pairs of cuts. For rigid motions, a small
set of convex pieces forces a triangular space for the remaining packing.
A Lean~4 formalization verifies the eight classifications in a
transcript model of oracle computation (\cref{sec:lean}), assuming the known hardness
of packing convex polygons in a square.
\end{abstract}

\section{Introduction}\label{sec:intro}
What is the smallest convex region in which a collection of polygons
can be packed? Once we fix the placement, taking the convex hull minimizes
both area and perimeter by inclusion. Choosing the placement introduces
a distinction between the objectives. With translations, a hull edge has
a displacement vector affine in the translations. Twice the area is the sum of determinants of consecutive hull
vertices in counterclockwise order. Perimeter sums the edge lengths. Our classification
traces the effect of this distinction on the exact decision problems.

\begin{theorem}\label{thm:main}
Given a nonempty list of simple polygons with rational vertices and a
rational threshold, decide whether the polygons admit a placement with
pairwise disjoint interiors whose convex hull has the specified measure
at most the threshold. The entries below give completeness under
deterministic polynomial-time many-one reductions.
\begin{center}
\normalfont\small
\begin{tabular}{@{}llcc@{}}
\toprule
Allowed motions & Measure & Convex polygons & Simple polygons \\
\midrule
Translations & Area & $\ER$ & $\ER$ \\
Translations & Perimeter & $\NPS$ & $\NPS$ \\
Rigid motions & Area & $\ER$ & $\ER$ \\
Rigid motions & Perimeter & $\ER$ & $\ER$ \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
Boundary contact is allowed. Each piece moves independently, and rigid
motions allow all rotations and translations without reflection. Simple
polygons may be nonconvex. The input size includes the number of pieces.
We use $\PosSLP$ for the positivity problem for integer arithmetic circuits
and $\ER$ for the existential theory of the reals as a complexity class.
The classification does not assert that the two completeness classes are distinct.

\subsection{Proof overview}
The two reductions for rigid motions in \cref{sec:rigid} share a triangular
container. For translations, \cref{sec:template} gives the common proof
strategy. The area construction in \cref{sec:cham} supplies the contacts
reused for perimeter in \cref{sec:length}. Readers interested in the
oracle complexity alone can start with the definition of $\RmNP{B}$
in \cref{sec:complexity} and the definition of complex basis pursuit in
\cref{sec:class}, then read \cref{sec:circuits,sec:certificates}.
\Cref{sec:conclusion} combines the reductions.
\paragraph{Translations and area.}
A grid of convex polygons transmits
linear expressions in the horizontal displacements of its rows to
points on its upper boundary. At each test three points become
collinear exactly when two variables satisfy an inversion constraint.
The reduction faces two problems. First, vacancies are necessary for
the pieces to move, yet a completely different arrangement must not
meet the budget. We start from a unique tiling and use a quantitative
midpoint criterion for convexity to choose a sufficient precision.
Second, a small gap in the grid could invalidate the equations.
We bound the area from below using only a subset of the upper points.
This pays for the displacement errors and forces them to vanish.
The omitted points must then lie below the chords that test the
inversion constraints. All pieces are convex, including the three
polygons forming the base and walls.

\paragraph{Translations and perimeter.}
For translations, the perimeter threshold problem is equivalent to
\ALS{} (\cref{thm:als}). Here bits and bounded real variables satisfy
linear constraints, and one budget bounds the sum of the norms of
affine images in the plane. For the
upper reduction, an enclosing closed walk uses only linear constraints
after sorting abscissae. For hardness, cutting off a corner creates
a segment of the specified length. A second cut cancels the changes
to the adjacent segments. Exchangeable triangles encode bits.
Small errors in real signals require a quantitative comparison.
We show that linear tests have a greater effect on perimeter than the savings
available from an erroneous cut. The construction handles vectors
of length zero and uses no gap assumption.

The continuous subproblem we use is exact complex basis pursuit
($\CBP$). It asks whether $Az=b$ has a complex solution with
$\sum_j |z_j|\le T$ for Gaussian rational data and rational $T$.
After guessing the bits, the remaining minimization reduces to
$\CBP$ by an exact linear penalty and a conjugation argument.
Conversely, a polynomial-time computation of the input to $\CBP$
can be expressed using bits and linear constraints on bounded real
variables. Thus \ALS{} and the packing problem are complete for
the class $\RmNP{\CBP}$ obtained by a polynomial-length Boolean
guess followed by a single positive query to $\CBP$ (\cref{cor:alsclass}).

\paragraph{One template, two outline functionals.}
Both hardness constructions share their rigid grid and the contacts that
transport linear forms to the upper boundary (\cref{sec:template}).
They differ in the functional that bounds the objective from below.
The area of a polygon through listed points is quadratic in the points,
so a single triangle can test a polynomial equation in two variables.
The perimeter bound is linear in the points once the edge directions
are fixed, and optimizing the directions turns each cut into a norm
minus a linear function. For fixed bits the resulting conditions are
convex, and only the comparison of a sum of norms with a threshold
remains.

\paragraph{From circuits to lengths.}
A single tight budget can fix the directions of many vectors at once.
For each desired unit direction $u$ we arrange equality in
$\langle u,w\rangle\le |w|$. The directions themselves can have
exponential bit length. We describe them indirectly using affine
forms whose auxiliary variables cancel from the sum.
The main step is to multiply two independently specified unit complex
numbers near $1$ in this representation. This adds their arguments.
A nonlinear change of argument then gives a mixed second difference
whose leading term is a product of small real numbers. Shrinking a
common scale at each circuit layer makes the total error smaller than
the gap between distinct integers, even when intermediate values are
doubly exponential. One budget checks all answers in a guessed
oracle transcript, including negative answers.

\paragraph{From lengths to circuits.}
For $\CBP$, testing the sum of lengths against a rational threshold
may require exponentially many bits of precision. We prove that
small arithmetic circuits describe sufficiently accurate approximations on the affine subspace. We compute a positive integer $b$ of polynomial
bit length such that raising the threshold by $2^{-b}$ preserves
a no answer on the given instance. This allows a certificate
even when the true minimum equals the original threshold.
Smooth each term of the sum
and rescale each coordinate pair by a power of two comparable to its
length at the smoothed optimum. The Hessian can still have extremely
different eigenvalues. In dimension $d$ we use $d$ stages of Newton
iteration. At stage $k$ we choose $k$ coordinate axes whose projection
onto the top $k$ eigenspace has a well-conditioned inverse.
The affine space of this restricted problem crosses the remaining
eigenspace, so its optimum already has error controlled by the
$(k+1)$st eigenvalue. A coarse starting point, the scales and the
coordinate indices suffice to describe this iteration. The verifier
guesses the final rational circuits and checks their outputs directly.

\paragraph{Rotations.}
We first reduce packing in a square to packing in a fixed
$3$-$4$-$5$ triangle. Two quadrilaterals obtained by cutting a
dissection of the triangle force a square pocket for the original
instance. We then put the entire triangular packing instance,
including those two quadrilaterals, into a pocket of a free assembly.
For area, cutting the dissection at its other end gives two new
quadrilaterals whose optimal hull leaves the requisite triangular
pocket. For perimeter, two centrally symmetric hexagons in their
optimal relative placement leave two such pockets. A triangle fills
one, leaving the other for the packing instance.
All added pieces have fixed rational coordinates.

\subsection{Related work}

\paragraph{Geometric packing.}
NP-hardness of minimizing the area of the convex hull, when the number of
pieces is part of the input, is stated in
\cite{ParkBaeAltAhn2016-bundling,AltDeBergKnauer2017-containers,Alt2016-packingsurvey},
with reference to \textsc{Partition}-based reductions for packing into a fixed
container \cite{DanielsMilenkovic1997-containment}. Constant-factor
approximation algorithms for packing convex polygons into a minimum-area
rectangle or convex container are known
\cite{AltDeBergKnauer2017-containers,DeBergKnauer2020-corrigendum}. Recently
Abrahamsen et al.~\cite{AbrahamsenEtAl2026-stackingstars} gave
$O(\log n)$-approximations for star-shaped pieces under translations and under
rigid motions, and proved that both versions of minimum-area convex-container
packing are $\mathsf{APX}$-hard, even for stars of constant complexity.
For a constant number $k$ of pieces under translations, exact algorithms exist
for $k=2$ \cite{AhnCheong2012-aligning} and $k=3$
\cite{ParkBaeAltAhn2016-bundling}. For $k=2$ under rigid motions, Ahn and
Cheong \cite{AhnCheong2012-aligning} give $(1+\varepsilon)$-approximations.
Jung and Ahn \cite{JungAhn2026-smallesthulls} give $(1+\varepsilon)$-approximation
schemes for every fixed $k$, including the perimeter objective under
translations. For the perimeter objective, global-optimization formulations
have been studied \cite{KallrathEtAl2023-perimeter}. Online variants are
studied in \cite{AbrahamsenBeretta2021-online}.

On the side of exact complexity, Abrahamsen, Miltzow, and Seiferth
\cite{AbrahamsenMiltzowSeiferth2024-packing} showed that packing polygons into
a \emph{fixed} container is complete for the class $\ER$ in many settings. Under
rigid motions, packing convex polygons into a square is $\ER$-complete. Under
translations, packing polygons into a polygonal container is in $\NP$
because a guess of separating axes leaves only linear constraints.
For a container chosen by the placement itself, the hull edges also
enter the objective.

\paragraph{Exact arithmetic.}
Allender et al.~\cite{AllenderBurgisserKjeldgaardPedersenMiltersen2009-allender}
relate $\PosSLP$ to unit-cost arithmetic and place it in the counting
hierarchy. Tarasov and Vyalyi~\cite{TarasovVyalyi2005-sdp} reduce
arithmetic circuit evaluation to exact semidefinite programming.
Complex basis pursuit has a semidefinite formulation, since
$\sqrt{x^2+y^2}\le t$ is equivalent to positive semidefiniteness of
the matrix with diagonal $t+x,t-x$ and off-diagonal $y$.
The general lower bound leaves open whether one sum of planar lengths
suffices. Our lower bound uses this restricted form, and our upper
bound exploits the Hessian of that same sum.

In polygon connection, Kamata, Oka and Uno~\cite{KamataOkaUno2026-connecting}
obtain a characterization by choices from a finite list of lengths.
For hull perimeter the lengths vary continuously even under translations.

\section{Preliminaries}\label{sec:prelim}

\subsection{Problems}

A \emph{polygon} is a compact set bounded by a simple closed polygonal curve.
It is the closure of its interior, and its interior is connected. A polygon is
given by the list of its vertices, which have rational coordinates. A
\emph{rigid motion} is a map $x\mapsto Rx+t$ with $R$ a rotation matrix and
$t\in\R^2$. A \emph{placement} of polygons $P_1,\dots,P_n$ assigns to each
$P_i$ an allowed motion $g_i$ (a translation, or a rigid motion) such that the
interiors of $g_1(P_1),\dots,g_n(P_n)$ are pairwise disjoint. We write
\[
  U=\bigcup_i g_i(P_i), \qquad H=\conv U .
\]
Since $\conv U=\conv\bigcup_i\conv g_i(P_i)$, the objective depends only on
the hulls of the pieces, while feasibility depends on the pieces themselves.

\begin{definition}
Write $\tr$ for translations and $\rot$ for rigid motions.
The input classes $\cv$ and $\simp$ consist of convex polygons and
all simple polygons, respectively. For $M\in\{\tr,\rot\}$ and $\mathcal{C}\in\{\cv,\simp\}$, an instance of
$\HAP^M[\mathcal{C}]$ (resp.\ $\HPP^M[\mathcal{C}]$) consists of polygons
$P_1,\dots,P_n$ in the class $\mathcal{C}$ and a rational $L$. The question is
whether a placement with motions of type $M$ exists such that
$\area H\le L$ (resp.\ $\per H\le L$).
\end{definition}

\subsection{Complexity notions}\label{sec:complexity}

All rational data are in binary. Input vertices and thresholds are rational,
and placements may use arbitrary real parameters.
$\PosSLP$ asks whether the output of a division-free arithmetic circuit
over $0,1$ with gates $+,-,\times$ is strictly positive.
For example, $m$ successive squarings of $1+1$ describe $2^{2^m}$
with only $O(m)$ gates. We use $\NPS$ for nondeterministic polynomial
time with polynomially many adaptive queries to this problem.
A circuit output $g$ is an integer, so testing $1-g>0$ decides
the complementary predicate. Rational arithmetic circuits may use
division by nonzero quantities. One can verify that every division
is defined and compare two outputs in $\PT^{\PosSLP}$ by keeping
integer numerator and denominator circuits, with sharing, and
testing signs. Binary integer constants can be built by doubling and
adding bits.

$\ER$ is the class of problems that reduce in polynomial time to the
existential theory of the reals
\cite{Schaefer2010-schaefer,SchaeferCardinalMiltzow2024-compendium}.
For a class $\mathcal{K}$ of languages, $\exists\cdot\mathcal{K}$ is the class
of languages of the form $\{x:\exists y\in\{0,1\}^{p(|x|)},\ (x,y)\in B\}$ with
$B\in\mathcal{K}$ and $p$ a polynomial.

For a decision problem $B$, let $\Rmp{B}$ be the class of languages
polynomial-time many-one reducible to $B$. We write
\[
  \RmNP{B}=\exists\cdot\Rmp{B}
\]
for its polynomial-time nondeterministic many-one closure
(cf.\ \cite[Section~2.3]{Rothe1995-promise}). Explicitly, $L\in\RmNP{B}$
if some polynomial $p$ and deterministic polynomial-time function $F$
satisfy
\[
  x\in L\quad\Longleftrightarrow\quad
  \exists y\in\{0,1\}^{p(|x|)}\ \ F(x,y)\in B .
\]
Each guess gives one instance of $B$, and a yes answer accepts that
branch. We reserve $\NP^B$ for general oracle access. Throughout,
completeness for a class uses deterministic polynomial-time many-one
reductions.

\begin{definition}[\ETRINV{} \cite{AbrahamsenAdamaszekMiltzow2022-artgallery}]
An \ETRINV{} formula over real variables $z_1,\dots,z_\nu$ is a conjunction
of constraints of the forms $z_i=1$, $z_i+z_j=z_k$, and $z_i\cdot z_j=1$. The problem
\ETRINV{} asks whether the formula has a solution in $[1/2,2]^\nu$. It is
$\ER$-complete.
\end{definition}

\subsection{Support functions, monotonicity, and rigidity}

For a compact convex set $K$ and $\theta\in\R$ let
$u_\theta=(\cos\theta,\sin\theta)$ and $h_K(\theta)=\max_{x\in K}\ip{x}{u_\theta}$.
Then $h_{K+t}(\theta)=h_K(\theta)+\ip{t}{u_\theta}$ and
$h_{\conv(A\cup B)}=\max(h_A,h_B)$. We also write $h_K(u_\theta)$ for
$h_K(\theta)$. The \emph{width} of $K$ in direction $u$ is
$w_K(u)=h_K(u)+h_K(-u)$, the distance between the two supporting lines of $K$
orthogonal to $u$, and the \emph{minimum width} of $K$ is
$w(K)=\min_uw_K(u)$. Cauchy's formula states
$\per K=\int_0^{2\pi}h_K(\theta)\,d\theta=\int_0^{\pi}w_K(u_\theta)\,d\theta$
(see e.g.\ \cite{Schneider2014-convexbodies}).

\begin{lemma}[Monotonicity and rigidity]\label[lemma]{lem:rigidity}
Let $K\subseteq K'$ be compact convex sets, and assume $K$ has nonempty interior.
Then $\area K\le\area K'$ and $\per K\le\per K'$. If either inequality is an
equality, then $K=K'$.
\end{lemma}

\begin{proof}
Monotonicity is clear for area, and follows from $h_K\le h_{K'}$ and Cauchy's
formula for perimeter. Suppose $x\in K'\setminus K$. Strict separation gives
$\theta_0$ with $\ip{x}{u_{\theta_0}}>h_K(\theta_0)$. By continuity
$h_{K'}(\theta)\ge\ip{x}{u_\theta}>h_K(\theta)$ for $\theta$ near $\theta_0$, so
$\per K'>\per K$. For area, choose an interior point $y$ of $K$ and $r>0$ with
$B(y,r)\subseteq K$ and $B(x,r)\cap K=\emptyset$. The set
$\conv(\{x\}\cup B(y,r))\cap B(x,r)\subseteq K'\setminus K$ has nonempty
interior, so $\area K'>\area K$.
\end{proof}

\begin{lemma}[Two translates]\label[lemma]{lem:two-translates}
For a compact convex set $K$ and $t\in\R^2$,
$\conv(K\cup(K+t))=K+[0,t]$ and $\per\conv(K\cup(K+t))=\per K+2\abs{t}$.
\end{lemma}

\begin{proof}
Both convex sets have support function
$\max(h_K,h_K+\ip{t}{u_\theta})=h_K+\max(0,\ip{t}{u_\theta})$, so they are
equal. By Cauchy's formula the perimeter is
$\per K+\abs{t}\int_0^{2\pi}\max(0,\cos\theta)\,d\theta=\per K+2\abs{t}$.
\end{proof}

\begin{lemma}[Diameter bounds]\label[lemma]{lem:diameter}
Let $H$ be a compact convex set. Then $\per H\ge 2\diam H$. If $H$ contains a
convex set of minimum width $w$, then $\area H\ge\frac12\, w\diam H$.
\end{lemma}

\begin{proof}
The first inequality holds because $H$ contains a segment of length $\diam H$,
whose perimeter as a degenerate convex set is $2\diam H$. For the second, let
$[a,b]\subseteq H$ be a segment of length $\diam H$. The width of $H$ in the
direction orthogonal to $ab$ is at least $w$, so the two supporting lines of
$H$ parallel to $ab$ touch $H$ at points $c,d$ whose distances to the line $ab$
add up to at least $w$. Then $H\supseteq\conv\{a,b,c,d\}$, whose area is at
least $\frac12\abs{ab}\cdot w$.
\end{proof}

\subsection{Pockets, waste, and tilings}

\begin{lemma}[Pocket lemma]\label[lemma]{lem:pocket}
Let $H$ be a convex set and let $F=F_1\cup\dots\cup F_k\subseteq H$ be a
union of polygons. Put $\Pi=\cl(H\setminus F)$. If a polygon $Q\subseteq H$
satisfies $\interior Q\cap\interior F_i=\emptyset$ for every $i$, then
$Q\subseteq\Pi$. If moreover
$\Pi=\Pi_1\cup\Pi_2$ with closed sets $\Pi_1,\Pi_2$ whose intersection is
finite, then $Q\subseteq\Pi_1$ or $Q\subseteq\Pi_2$.
\end{lemma}

\begin{proof}
Every point of $F_i$ is a limit of interior points of $F_i$. Hence an open set
that meets $F_i$ meets $\interior F_i$, and so $\interior Q\cap F=\emptyset$. Thus
$\interior Q\subseteq H\setminus F\subseteq\Pi$, and $Q=\cl\interior Q\subseteq\Pi$.
For the second claim, $\interior Q$ minus the finite set $\Pi_1\cap\Pi_2$ is a
connected open set. It is covered by the two disjoint relatively closed sets
$\Pi_1\setminus\Pi_2$ and $\Pi_2\setminus\Pi_1$, so it lies in one of them, and
$Q$ lies in its closure.
\end{proof}

\begin{lemma}[Zero waste]\label[lemma]{lem:zero-waste}
Let $H$ be a convex polygon with nonempty interior, and let $Q_1,\dots,Q_k\subseteq H$
be polygons with pairwise disjoint interiors and $\sum_i\area Q_i=\area H$.
Then $\bigcup_iQ_i=H$.
\end{lemma}

\begin{proof}
Let $x\in H\setminus\bigcup_iQ_i$. Since $\bigcup_iQ_i$ is closed, some disc
$B(x,r)$ misses it. Since $H$ is convex with nonempty interior,
$\area(B(x,r)\cap H)>0$. Hence $\area H>\area\bigcup_iQ_i=\sum_i\area Q_i$,
a contradiction.
\end{proof}

We say that polygons $Q_1,\dots,Q_k$ \emph{tile} a set $H$ if
$\bigcup_iQ_i=H$ and their interiors are pairwise disjoint.

\subsection{Cells of the translational configuration space}

Fix triangulations of the input polygons. Under translations, the placement is a
vector $t=(t_1,\dots,t_n)\in(\R^2)^n$. Two triangles $\tau+t_i$ and
$\tau'+t_j$ have disjoint interiors if and only if $t_j-t_i\notin\interior(\tau-\tau')$,
where $\tau-\tau'=\{a-b:a\in\tau,\ b\in\tau'\}$.
The polygon $\tau-\tau'$ has at most six edges, each parallel to an edge of
$\tau$ or $\tau'$. So the condition says that $t_j-t_i$ lies in the closed
outer half-plane of at least one of these edges.

\begin{definition}[Cells]\label[definition]{def:cells}
A \emph{selector} $c$ chooses, for every pair of triangles $(\tau,\tau')$ from
distinct pieces $P_i,P_j$, one edge of $\tau-\tau'$. The \emph{cell} $C_c$ is
the set of $t$ such that, for every such pair, $t_j-t_i$ lies in the closed
outer half-plane of the chosen edge.
\end{definition}

The feasible set of the translational problems is the union of all cells. Each
cell is a rational polyhedron, given by polynomially many inequalities with
polynomially bounded bit length, and it is invariant under adding a common
vector to all $t_i$.

\subsection{An upper bound for both objectives}\label{sec:membership}

\begin{theorem}\label{thm:member}
All problems $\HAP^M[\mathcal{C}]$ and $\HPP^M[\mathcal{C}]$ lie in $\ER$.
\end{theorem}

\begin{proof}
We use the characterization of $\ER$ by real verification algorithms
\cite{EricksonVanDerHoogMiltzow2022-smoothing}. A problem is in $\ER$ if and
only if there is a polynomial-time algorithm on the real RAM which, given the
instance and a real witness of polynomial length, accepts for some witness
exactly on yes-instances. The witness consists of a pair
$(c_i,s_i)=(\cos\phi_i,\sin\phi_i)$, describing the rotation of piece $i$, and
a vector $t_i$ for each piece (with $(c_i,s_i)=(1,0)$ under translations). For
the perimeter version it also contains a number $d_{pq}$ for every pair of
input vertices $p,q$.

The verifier checks $c_i^2+s_i^2=1$ and computes the placed vertices. It tests
interior-disjointness by checking, for every pair of triangles from different pieces in the fixed
triangulations, that one of their at most six edge directions separates them.
It computes the convex hull by Graham's scan, which uses only comparisons of
polynomials in the coordinates. For area it evaluates the shoelace formula. For
perimeter it checks $d_{pq}\ge0$ and $d_{pq}^2=\abs{p-q}^2$ for all pairs and
sums $d_{pq}$ over the hull edges. Finally it compares the result with $L$.
An overlap of interiors contains a point off all the
triangulation edges and is therefore detected. Weak separation permits
contact. Duplicate vertices and collinear points in the hull computation
can be removed by equality and orientation tests.
\end{proof}

\section{Rigid motions}\label{sec:rigid}
We use the hardness of packing convex polygons in a square under rigid
motions \cite{AbrahamsenMiltzowSeiferth2024-packing}. The common
intermediate container for our two reductions is the triangle
$T_\mu=\conv\{(0,0),(3\mu,0),(0,4\mu)\}$ for positive rational $\mu$.

\subsection{Forcing a triangular pocket by perimeter}
\begin{lemma}[Centrally symmetric pairs]\label[lemma]{lem:sym-pair}
Let $K$ be a centrally symmetric convex polygon with minimum width $w$, and let
$K'$ be the image of $K$ under a rigid motion with
$\interior K\cap\interior K'=\emptyset$. Then
\[
  \per\conv(K\cup K')\ \ge\ \per K+2w .
\]
If the minimum width of $K$ is attained only in the directions $\pm n$, then
equality holds if and only if $K'=K+wn$ or $K'=K-wn$.
\end{lemma}

\begin{proof}
Let $c$ and $c'$ be the centers of $K$ and $K'$, and $d=c'-c$. The
projection of $K$ onto the line $\R u_\theta$ is the interval of length
$w_K(u_\theta)$ centered at $\ip{c}{u_\theta}$, and similarly for $K'$. The
projection of $\conv(K\cup K')$ is the smallest interval containing both, so
\[
  w_{\conv(K\cup K')}(u_\theta)\ \ge\ \abs{\ip{d}{u_\theta}}+\tfrac12\bigl(w_K(u_\theta)+w_{K'}(u_\theta)\bigr).
\]
Integrating over $\theta\in[0,\pi]$ and using $\per K'=\per K$ gives
$\per\conv(K\cup K')\ge2\abs{d}+\per K$. Let $n'$ be a unit normal of a line
separating $K$ from $K'$, oriented from $K$ to $K'$. By symmetry,
$\ip{d}{n'}\ge\frac12(w_K(n')+w_{K'}(n'))\ge w$. Hence $\abs d\ge w$, which
proves the inequality.

Suppose equality holds. Then $\abs d=\ip{d}{n'}=w$, so $d=wn'$ and
$w_K(n')=w_{K'}(n')=w$. Write $K'=\rho K+s$ with a rotation $\rho$. Then
$w_{K'}(n')=w_K(\rho^{-1}n')$, so both $n'$ and $\rho^{-1}n'$ lie in $\{\pm n\}$.
Thus $\rho$ is the identity or the rotation by $\pi$. As $K$ is centrally
symmetric, $K'$ is a translate of $K$ in both cases, namely $K'=K+d=K\pm wn$.
Conversely, $K\pm wn$ is interior-disjoint from $K$, and
$\per\conv(K\cup(K\pm wn))=\per K+2w$ by \cref{lem:two-translates}.
\end{proof}

Let
\[
  G=\conv\{(37,7),\,(13,25),\,(-13,25),\,(-37,-7),\,(-13,-25),\,(13,-25)\}.
\]
Its edges have lengths $30$, $26$, $40$, $30$, $26$, $40$, so $\per G=192$. The
width of a convex polygon is minimized in a direction normal to one of its
edges. Between two consecutive such directions it has the form
$\abs{\ip{a-b}{u_\theta}}$ for a fixed pair of vertices $a,b$, which is a
positive sine function of $\theta$ on an interval of length less than $\pi$,
hence concave there. The widths of $G$ in these directions are $50$ (vertical), $\frac{278}5$,
and $\frac{254}5$, so the minimum width $50$ is attained only in the directions
$\pm e_2$, where $e_2=(0,1)$. Let $G_\lambda=\lambda G$. By \cref{lem:sym-pair},
the perimeter of the hull of two interior-disjoint rigid copies of $G_\lambda$ is
at least $292\lambda$. Up to a rigid motion, equality holds only for $G_\lambda$
and $G_\lambda+50\lambda e_2$. Their hull
$H^\ast=G_\lambda+[0,50\lambda e_2]$ is the octagon with vertices
$\lambda(13,-25)$, $\lambda(37,7)$, $\lambda(37,57)$, $\lambda(13,75)$, and their
reflections in the point $\lambda(0,25)$. The two copies meet along the segment
$\lambda([-13,13]\times\{25\})$. $H^\ast$ minus the two copies consists of two
pockets whose closures are shown in \cref{fig:hexagons}. One is
\[
  \Pi=\conv\{V,C_1,C_2\},\quad V=\lambda(13,25),\ C_1=\lambda(37,7),\ C_2=\lambda(37,57),
\]
and the other is its image $\Pi'$ under the rotation by $\pi$ about $\lambda(0,25)$. The
triangle $\Pi$ has a right angle at $V$, legs $VC_1$ of length $p=30\lambda$ in
direction $u=(\frac45,-\frac35)$ and $VC_2$ of length $q=40\lambda$ in direction
$v=(\frac35,\frac45)$, and its hypotenuse $C_1C_2$ is an edge of $H^\ast$.
Thus $\Pi$ is the image of $T_{10\lambda}$ under a rotation followed
by a translation, since $\det(u,v)=1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.059]
  \fill[gray!30] (37,7)--(13,25)--(-13,25)--(-37,-7)--(-13,-25)--(13,-25)--cycle;
  \fill[gray!30] (37,57)--(13,75)--(-13,75)--(-37,43)--(-13,25)--(13,25)--cycle;
  \draw[thick] (37,7)--(13,25)--(-13,25)--(-37,-7)--(-13,-25)--(13,-25)--cycle;
  \draw[thick] (37,57)--(13,75)--(-13,75)--(-37,43)--(-13,25)--(13,25)--cycle;
  \node at (0,0) {$G_\lambda$};
  \node at (0,50) {$G_\lambda+50\lambda e_2$};
  \fill[blue!12] (-13,25)--(-37,43)--(-37,-7)--cycle;
  \draw (-13,25)--(-37,43)--(-37,-7)--cycle;
  \node[font=\scriptsize] at (-30,20) {$\Pi'$};
  \filldraw[fill=green!12] (13,25)--(37,7)--(37,57)--cycle;
  \node at (29,24) {$\Pi$};
\end{tikzpicture}
\caption{The minimum-perimeter placement of the two hexagons. A third
piece occupies the left triangle, leaving the right triangle available.}
\label{fig:hexagons}
\end{figure}

\begin{proposition}\label[proposition]{prop:triangle-container}
Packing convex polygons in $T_\mu$ under rigid motions reduces to
$\HPP^{\rot}[\cv]$ by adding two hexagons and a triangle.
\end{proposition}
\begin{proof}
Set $\lambda=\mu/10$ and add two copies of $G_\lambda$ and a copy
of $\Pi'$ with budget $292\lambda$. A packing in $T_\mu$ fits in $\Pi$.
Conversely the hexagons alone exhaust the budget. Normalize them by
a common rigid motion. By \cref{lem:rigidity} the hull is $H^\ast$.
Each other polygon lies in one closed pocket by \cref{lem:pocket}.
The extra triangle occupies its pocket completely by equality of areas.
A half-turn about $\lambda(0,25)$ exchanges the pockets, so the remaining
pieces give a packing in $T_\mu$. All new data have polynomial bit length.
\end{proof}

\subsection{Two cuts of a triangle}
\label{sec:rigid-convex}

\begin{theorem}\label{thm:rigid-convex}
Under rigid motions, both $\HAP^{\rot}[\cv]$ and $\HPP^{\rot}[\cv]$
are $\ER$-complete.
\end{theorem}

The reductions use two versions of the same dissection. Cut near one end of
the common edge to leave a square in a triangular container. Cut near
the other end to leave a triangle in a free assembly of minimum hull
area. The two remaining quadrilaterals have a unique placement in the
first case and fix the hull in the second. Neither argument depends
on the unused area in the packing instance.

\paragraph{One dissection.}
Set
\[
 O=(0,0),\quad A=(3,0),\quad B=(0,4),\quad
 D=(d,d),\qquad d=12/7 .
\]
The line $y=x$ meets $AB$ at $D$. Write $T=OAB$, $P=OAD$, $Q=ODB$
for the closed triangles. Denote a scaled copy of $T$ by $T_\mu=\mu T$,
as in \cref{prop:triangle-container}.
For $0<e<1/2$ use the following two pairs of pieces.
\begin{align*}
 P_s(e)&=P\cap\{x\ge e\}, & Q_s(e)&=Q\cap\{y\ge e\},\\
 P_a(e)&=P\cap\{y\le c\}, & Q_a(e)&=Q\cap\{x\le c\},
                \qquad c=(1-e)d .
\end{align*}
All four are convex quadrilaterals. In the reference placement, the
closures of the respective complements in $T$ are
\[
        S_e=[0,e]^2,\qquad C+T_e,\quad C=(c,c).
\]
Indeed $P$ is the part of $T$ below $y=x$, and $Q$ the part above.
In the second cut the line $AB$ has equation $4x+3y=12$,
and $4c+3c=12(1-e)$. The second pair still contains $O,A,B$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.06,line join=round, font=\small]
\foreach \shift/\letter in {0/0,5/1,10/2}{
 \begin{scope}[xshift=\shift cm]
  \coordinate (o) at (0,0);
  \coordinate (a) at (3,0);
  \coordinate (b) at (0,4);
  \coordinate (d) at ({12/7},{12/7});
  \ifcase\letter
   \filldraw[fill=blue!12] (o)--(a)--(d)--cycle;
   \filldraw[fill=orange!19] (o)--(d)--(b)--cycle;
   \node at (1.67,.55) {$P$};
   \node at (.57,1.98) {$Q$};
   \node[above right] at (d) {$D$};
   \node[below=6mm] at (1.5,0) {Dissection};
  \or
   \filldraw[fill=blue!12] (.45,0)--(a)--(d)--(.45,.45)--cycle;
   \filldraw[fill=orange!19] (0,.45)--(.45,.45)--(d)--(b)--cycle;
   \filldraw[fill=teal!26] (0,0) rectangle (.45,.45);
   \node[above right] at (d) {$D$};
   \node at (1.85,.55) {$P_s$};
   \node at (.59,2.05) {$Q_s$};
   \draw[thin] (.21,.21)--(-.48,.76) node[above] {$S_e$};
   \node[below=6mm] at (1.5,0) {Fixed container};
  \else
   \coordinate (c) at ({.55*12/7},{.55*12/7});
   \coordinate (x) at ($(c)+(.45*3,0)$);
   \coordinate (y) at ($(c)+(0,.45*4)$);
   \filldraw[fill=blue!12] (o)--(a)--(x)--(c)--cycle;
   \filldraw[fill=orange!19] (o)--(c)--(y)--(b)--cycle;
   \filldraw[fill=teal!26] (c)--(x)--(y)--cycle;
   \node at (1.53,1.44) {$T_e$};
   \node[above right] at (d) {$D$};
   \node[below right] at (c) {$C$};
   \node at (1.88,.41) {$P_a$};
   \node at (.40,2.04) {$Q_a$};
   \node[below=6mm] at (1.5,0) {Free hull};
  \fi
  \draw[thick] (o)--(a)--(b)--cycle;
  \node[below left] at (o) {$O$};
  \node[below right] at (a) {$A$};
  \node[above] at (b) {$B$};
 \end{scope}}
\end{tikzpicture}
\caption{The two cuts. Green regions are available to the packing
instance. The cuts are enlarged for visibility. Only in the middle
panel is the outer triangle a prescribed container.}
\label{fig:two-cuts}
\end{figure}

\begin{lemma}\label[lemma]{lem:two-cuts}
For all sufficiently small $e>0$, both statements hold.
\begin{enumerate}[label=(\roman*),itemsep=2pt]
 \item The only rigid packing of $P_s(e),Q_s(e)$ in $T$ is the reference
 placement.
 \item Every rigid packing of $P_a(e),Q_a(e)$ with hull area at most
 $6$ is the reference placement up to a common rigid motion.
\end{enumerate}
\end{lemma}

\begin{proof}
First suppose $e=0$. Two rigid copies of $P,Q$ with hull area at most
$6$ must tile their convex hull by \cref{lem:zero-waste}. A separating
line then cuts out a common full edge. Indeed, the two triangles are
the intersections of the hull with the two closed half-planes, by
taking closures on either side of the line. The edge lengths are
\[
       3,\ 15/7,\ 12\sqrt2/7\qquad\text{and}\qquad
       4,\ 20/7,\ 12\sqrt2/7 ,
\]
respectively. Thus the common edge must be $OD$ in both triangles.
Its identification is unique because the triangles are on opposite
sides and reflections are forbidden. This gives the reference
placement up to a common rigid motion. In the fixed container case
the common motion must preserve the scalene triangle $T$ and hence
is the identity.

\paragraph{Passing to a first-order motion.}
Suppose one of the conclusions fails along a sequence $e\downarrow0$.
In (ii) fix the first piece by a common motion. The remaining motions
are bounded. In (i) this follows from containment, and in (ii) the
first piece contains a fixed disc, so \cref{lem:diameter} bounds the
hull diameter. Pass to a convergent subsequence. In the limit we have
an interior-disjoint placement of the full triangles, since a common
interior point would persist for all sufficiently small cuts. Hull
area is continuous in the vertices. Thus the limiting motions are
the identity by the preceding paragraph. Here the two individual
triangles are scalene as well.

Write each motion as a rotation by $\theta_i$ about $O$ followed by
a translation $t_i$, with angles tending to zero. Divide the
displacements by $\delta=\max_i\{|\theta_i|,\|t_i\|_2\}>0$.
After another subsequence we obtain, uniformly on bounded sets,
\[
          g_i(z)=z+\delta v_i(z)+o(\delta),\qquad
          v_i(z)=b_i+\omega_i Jz,\qquad J(x,y)=(-y,x).
\]
At least one velocity is nonzero. There is no assumption relating
$\delta$ and $e$.

For any fixed $z$ in the relative interior of $OD$, with $n=(-1,1)$
pointing from $P$ to $Q$, non-overlap gives
\begin{equation}\label{eq:seam-velocity}
                   n\cdot(v_Q(z)-v_P(z))\ge0 .
\end{equation}
In fact both unplaced pieces agree locally with their two
half-planes in a fixed disc about $z$ once $e$ is small. If the
inequality were reversed, the point
$z+\delta(v_P(z)+v_Q(z))/2$ would be strictly inside both moved
half-planes and hence both pieces. The inequality extends to the
endpoints by continuity of the velocities. The same reasoning at
a fixed outer edge of the container gives nonpositive outward
velocity for the incident piece. This argument uses only portions
of the edges that eventually survive the cuts.

\paragraph{Fixed container.}
In (i) the integral of the outward normal velocity on the boundary
of each full triangle is zero, since $\operatorname{div} v_i=0$.
Add the two integrals. Each outer edge contributes a nonpositive
integrand, and on $OD$ the combined integrand is
$n\cdot(v_P-v_Q)/\|n\|_2\le0$ by \eqref{eq:seam-velocity}.
Thus the outer normal velocities vanish pointwise. Each triangle
has two nonparallel outer edges. A rigid velocity with zero normal
component along one edge has zero angular velocity, by taking
differences along that edge. Two such edges also kill the
translation. This contradicts the normalization.

\paragraph{Free hull.}
In (ii) let $g$ be the motion of $Q_a(e)$ and write
$v_Q=(u,v)+\omega Jz$ for its velocity field. The hull contains
the triangles $OA\,g(B)$ and $g(O)A\,g(B)$. Their doubled areas are
\[
       12+3\delta v+o(\delta),\qquad
       12-4\delta u+o(\delta),
\]
respectively, by taking determinants. The area bound implies
$v\le0$ and $u\ge0$. At $O$, \eqref{eq:seam-velocity} gives
$v-u\ge0$, so $u=v=0$. At $D$ it now gives $2d\omega\ge0$.

Finally the fixed point $Z=(A+D)/2$ belongs to $P_a(e)$ for
$e<1/2$. The triangles $OAZ$ and $OZ\,g(B)$ have disjoint
interiors since $A$ and $g(B)$ lie on opposite sides of $OZ$.
Both triangles are in the hull, and the sum of their doubled areas is
\[
       \det(A,Z)+\det(Z,g(B))
                 =12+4\delta Z_y\omega+o(\delta).
\]
Thus $\omega\le0$. Again both velocity fields vanish, a contradiction.
\end{proof}

\paragraph{Choice of the constant.}
Fix one sufficiently small dyadic $e>0$ for both conclusions of
\cref{lem:two-cuts}. Its existence suffices for a uniform reduction
because the dissection is independent of the input. Equivalently,
test $e=2^{-j}$ for $j=2,3,\ldots$ by real quantifier
elimination on the two fixed-size placement problems, excluding the
prescribed placements after normalization. This terminates after a
constant number of trials.

\begin{proof}[Proof of \cref{thm:rigid-convex}]
Start with a $\ER$-hard instance of packing convex polygons
into a square under rigid motions
\cite{AbrahamsenMiltzowSeiferth2024-packing}. Scale it to a unit
square. To pack in $T$, scale the input pieces by $e$ and add
$P_s(e),Q_s(e)$. A square packing fills as much of $S_e$ as needed.
Conversely, \cref{lem:two-cuts}(i) fixes both quadrilaterals even
without the other pieces, so \cref{lem:pocket} puts every remaining
piece in $S_e$. Rescaling recovers the input packing. Membership for
the triangular container uses the constraints of \cref{thm:member}
with the three containing half-planes.

For area, take this triangular packing instance, scale all its
pieces by $e$ and add $P_a(e),Q_a(e)$ with hull area budget $6$.
A packing of the triangular instance fits in $C+T_e$ after scaling
and translation. Conversely the hull of the two new pieces alone
has area at most $6$. By \cref{lem:two-cuts}(ii) we can put them in
reference position. Their hull is $T$, of area $6$, so the entire
hull equals $T$ by \cref{lem:rigidity}. The only pocket is $C+T_e$.
Using \cref{lem:pocket} and undoing the similarity gives a packing
of the triangular instance.

For perimeter apply \cref{prop:triangle-container} with $\mu=1$
to the same triangular packing instance. The perimeter budget is
$292/10=146/5$. The two hexagons force the hull, and the triangle
filling one pocket leaves just a rigid copy of $T$.

The area construction adds four quadrilaterals to the original
square instance. The perimeter construction adds two quadrilaterals,
two hexagons and a triangle. All added pieces are fixed rational
polygons. Normalizing the input square uses only division by its
side length, and all subsequent scale factors are fixed rationals.
Thus the reduction has polynomial bit cost. Membership for both
hull problems follows from \cref{thm:member}.
\end{proof}
\section{One template for the two lower bounds}\label{sec:template}

The lower bound for area (\cref{thm:cham}, $\ER$-hardness) and the
reduction from \ALS{} to perimeter (\cref{thm:als}) are
proved by the same construction plan. This section states the plan
once, so that \cref{sec:cham,sec:length} can be read as two instances
of it. The key difference is how the outline bounds the objective in (S3).
Steps (S1) to (S3) below are proved in the section of each instance.
Step (S4), which turns the resulting inequality into a solution of
the core, is one lemma (\cref{lem:template}). Both instances produce an
inequality of the same form, and the lemma has two cases according to
the sign of one term in it.

\subsection{The template}\label{sec:template-steps}

\paragraph{The algebraic core.}
Each reduction starts from a restricted algebraic problem, its
\emph{core}: a system of linear tests on real variables (bounded for perimeter), each
test with at most four terms and bounded coefficients, together with
local nonlinear terms $g_1,\ldots,g_h$, each a function of two of the
variables, and a threshold $G_0$. The question is whether the linear
tests hold and
\[
  \textstyle\sum_{j=1}^h g_j\le G_0 .
\]
In the area core (\cref{def:areacore}) the local term of an $F$-test on
$(r,t)$ is a positive multiple of $\abs{F(r,t)}$, where $F(r,t)=r+t+rt$, and $G_0=0$, so the
condition says that every $F$-test holds. Unlike the perimeter core,
the area core imposes no box constraints. The geometry need only realize
solutions with $\abs{u_i}\le8\epsilon$ at scale $0<\epsilon\le1/16$.
\Cref{lem:areacore}(b) supplies such a solution for every yes instance. In the perimeter core
(\cref{def:core}) the local terms are perimeter changes caused by cutting corners
(the \emph{clips} in \cref{sec:template-functionals}) and the threshold is
an arbitrary rational with $\abs{G_0}\le2$; the perimeter core also has
bits. The reduction from the source problem to the core is pure
algebra (\cref{lem:areacore,lem:core}).

\paragraph{The geometric realization.}
For an objective $\Phi\in\{\area,\per\}$ the construction outputs
convex pieces and a budget $L$, and its soundness proof runs through
four steps.
\begin{enumerate}[label=(S\arabic*),itemsep=2pt]
\item\emph{Rigidity.} The pieces tile a convex polygon, after small
alterations. Every placement within the budget is close to this zero
tiling (\cref{lem:lock,lem:uniquegrid} for area, \cref{lem:perlock}
for perimeter).
\item\emph{Transport.} Near the zero tiling, horizontal displacements
of designated rows represent the variables of the core. Contacts at
corners cut across grid junctions add and subtract them, and deliver
the linear forms of the tests as displacements of tips on the upper
boundary (\cref{sec:contacts}, reused in \cref{sec:alsgrid}). The
deviation from the intended displacements is bounded by an error
measure that vanishes at exact realizations.
\item\emph{Outline bound.} For points of the hull listed in cyclic
order, a functional of the listed points bounds $\Phi$ from below,
even when some listed points are not hull vertices. For area it is the
area of the polygon through the points. For perimeter it is the
calibration sum \eqref{eq:cal} for a cyclic list of unit directions
fixed in advance.
\item\emph{Accounting.} A placement determines read data: values of
the bits, a point $z$ for the real variables, a penalty $\mathcal P\ge0$, and a
read local value $\hat G$ computed from the read data. The outline
bound gives, for some $\kappa_P,\kappa_G>0$,
\begin{equation}\label{eq:accounting}
  \Phi(\text{hull})\ \ge\ L+\kappa_P \mathcal P+\kappa_G(\hat G-G_0).
\end{equation}
The penalty collects the deviations from an exact realization and the
violations of the linear tests; the second term compares the local
terms read from the hull with the threshold. One may take for
$\mathcal P$ the slack $\Phi-L-\kappa_G(\hat G-G_0)$; then
\eqref{eq:accounting} is an identity and its content is
$\mathcal P\ge0$.
\Cref{lem:template} turns \eqref{eq:accounting} into a solution of
the core.
\end{enumerate}
Steps (S1) and (S2) are shared; the perimeter construction reuses the
row contacts of the area construction. Step (S4) has the same form
\eqref{eq:accounting} in both. The two instances differ in step (S3),
in the form of the outline functional. This difference determines the
local terms that a gadget can produce, hence the sign of
$\hat G-G_0$, and through it which case of \cref{lem:template}
applies.

\subsection{The two outline functionals}\label{sec:template-functionals}

Let $O,P,Q$ be consecutive listed points with $P$ between $O$ and $Q$.
Moving $P$ and $Q$ by displacements that depend on two variables $r$
and $t$ changes the area functional by the signed area of the
triangle $OPQ$, which is
\[
  \tfrac12\det(P-O,\,Q-O).
\]
Write the displaced points as $P=P_0+ru$ and $Q=Q_0+tv$.
The determinant has linear terms in $r,t$ and a mixed term
$rt\det(u,v)$. Its constant term vanishes by collinearity.
In \cref{sec:small} we choose the displacements so that all three
coefficients agree, giving a multiple of $r+t+rt$ in \eqref{eq:detexact}.

For perimeter, fix the cyclic list of unit directions $e_i$. The
calibration sum $\sum_i(e_{i-1}-e_i)\cdot p_i$ of \eqref{eq:cal} is
\emph{linear} in the listed points. A product of two variables cannot
arise from it. Nonlinearity enters only through the choice of the
directions: at a corner with incoming direction $a$ and outgoing
direction $b$, cut by lengths $U,V\ge0$, inserting one direction $c$ of
the arc from $a$ to $b$ contributes $(c\cdot a-1)U+(c\cdot b-1)V$, and
\begin{equation}\label{eq:clipmax}
  \max_{c}\bigl((c\cdot a-1)U+(c\cdot b-1)V\bigr)
  =\lVert Ua+Vb\rVert_2-U-V ,
\end{equation}
attained in the direction of $Ua+Vb$ when this vector is nonzero. For the zero vector every direction works. We call the right side $\operatorname{clip}_\sigma(U,V)$ when
the turn angle is $4\arctan\sigma$ with $0<\sigma\le1/10$, so $a\cdot b=\gamma_\sigma
=\cos(4\arctan\sigma)$. \Cref{sec:core} gives rational formulas
for these directions.

\begin{lemma}\label[lemma]{lem:clipconvex}
For $\gamma\in(-1,1)$ the function
$(X,Y)\mapsto\sqrt{X^2+Y^2+2\gamma XY}-X-Y$ is convex on $\R^2$.
Consequently, for every fixed assignment of the bits, the set of real
variables satisfying the linear tests of a perimeter core and
$\sum_j\operatorname{clip}_{\sigma_j}(X_j,Y_j)\le G_0$ is convex.
\end{lemma}

\begin{proof}
Choose unit vectors $a,b$ with $a\cdot b=\gamma$. Then
$\sqrt{X^2+Y^2+2\gamma XY}=\lVert Xa+Yb\rVert_2$ is a norm composed
with a linear map, hence convex, and subtracting the linear function
$X+Y$ preserves convexity. A sum of convex functions is convex, its
sublevel sets are convex, and the linear tests cut out a polyhedron.
\end{proof}

The area core has no such property: a single $F$-test defines the
hyperbola $(1+r)(1+t)=1$.

\subsection{The accounting lemma}\label{sec:template-lemma}

We state step (S4) abstractly. A core has bits $\beta$ ranging over a
finite set, real variables $z\in\R^n$, for each $\beta$ a finite family
of affine functions $\tau$ (the linear tests $\tau(z)\le0$), a function
$G\colon\R^n\to\R$ (the sum of the local terms) and a threshold $G_0$.
Write
\[
  R_\beta(z)=\max\bigl(\{0\}\cup\{\tau(z):\tau\text{ is a test for }\beta\}\bigr)
\]
for the largest violation of a test. A \emph{solution} is a pair
$(\beta,z)$ with $R_\beta(z)=0$ and $G(z)\le G_0$. The area core has no
bits, $G$ is a sum of positive multiples of $\abs{F(r,t)}$ over the
$F$-tests, and $G_0=0$. The perimeter core has
$G(z)=\sum_j\operatorname{clip}_{\sigma_j}(X_j^+,Y_j^+)$, where
$x^+=\max(x,0)$; on the box with the tests $-X_j,-Y_j\le0$ this is the
sum of \cref{def:core}.

\begin{lemma}\label[lemma]{lem:template}
Let a core and a construction with objective $\Phi$ and budget $L$ be
given. Assume that every placement $X$ with $\Phi(X)\le L$ determines
bits $\beta$, a point $z\in\R^n$ and reals $\mathcal P\ge0$ and $\hat G$ that
satisfy \eqref{eq:accounting}, with constants $\kappa_P,\kappa_G>0$
that do not depend on $X$, and put $R=R_\beta(z)$. If one of the following two conditions holds
for all such $X$, then every placement with $\Phi\le L$ yields a
solution of the core with the bits $\beta$.
\begin{enumerate}[label=(\Alph*),itemsep=2pt]
\item\emph{(Sign-definite case.)} $\hat G\ge G_0$, and if $\mathcal P=0$ and
$\hat G=G_0$ then $(\beta,z)$ is a solution.
\item\emph{(Sign-indefinite case.)} For some $K_1,K_2>0$ and $M\ge1$
and some $\mathcal D\ge0$,
\[
  \mathcal P=\mathcal D+R,\qquad \abs{\hat G-G(z)}\le K_1(\mathcal D+R),
\]
the function $G$ satisfies $\abs{G(0)}\le K_2$ and
$\abs{G(z)-G(z')}\le K_2\lVert z-z'\rVert_\infty$, every $\beta$ and
$z$ satisfy $\lVert z\rVert_\infty\le1+R_\beta(z)$ (for example
because the tests include $\abs{z_i}\le1$), and for every $\beta$
either $R_\beta\ge1/M$ on all of $\R^n$, or every $z\in\R^n$ is within
$MR_\beta(z)$ in infinity norm of a point where $R_\beta=0$. Finally
\[
  \kappa_P\ge2\kappa_G K_1,\qquad \kappa_P>4\kappa_G M(2K_2+\abs{G_0}) .
\]
\end{enumerate}
If moreover every solution of the core yields a placement with
$\Phi\le L$ (completeness), the core has a solution if and only if
some placement has $\Phi\le L$.
\end{lemma}

\begin{proof}
Let $\Phi(X)\le L$.

In case (A), $0\ge\Phi(X)-L\ge\kappa_P \mathcal P+\kappa_G(\hat G-G_0)$ with
both terms nonnegative, so $\mathcal P=0$ and $\hat G=G_0$, and $(\beta,z)$ is
a solution.

In case (B), $\lVert z\rVert_\infty\le1+R$, so
$\abs{G(z)}\le K_2(2+R)$. The last condition gives
$\kappa_P\ge8\kappa_G MK_2\ge8\kappa_G K_2$. Suppose first that
$R_\beta\ge1/M$ everywhere. Then
\[
  0\ge\Phi(X)-L\ge\kappa_P(\mathcal D+R)-\kappa_G K_1(\mathcal D+R)
  -\kappa_G\bigl(K_2(2+R)+\abs{G_0}\bigr)
  \ge\tfrac14\kappa_PR-\kappa_G(2K_2+\abs{G_0}),
\]
using $\kappa_G K_1\le\kappa_P/2$ and $\kappa_G K_2\le\kappa_P/8$. With
$R\ge1/M$ the right side is positive, a contradiction. Otherwise take
$z^*$ with $R_\beta(z^*)=0$ and $\lVert z-z^*\rVert_\infty\le MR$. Then
\[
\begin{aligned}
  \kappa_G\bigl(G(z^*)-G_0\bigr)
  &\le\kappa_G(\hat G-G_0)+\kappa_G K_1(\mathcal D+R)+\kappa_G K_2MR
  \\ &\le\Phi(X)-L-\kappa_P(\mathcal D+R)+\tfrac12\kappa_P(\mathcal D+R)+\tfrac18\kappa_PR\le0 ,
\end{aligned}
\]
so $(\beta,z^*)$ is a solution.

The last sentence combines this with completeness.
\end{proof}

Both cases start from the same inequality \eqref{eq:accounting} and
differ only in the sign of the local part $\hat G-G_0$. In case (A) it
is nonnegative: the threshold is the minimum of the local terms, every
term of \eqref{eq:accounting} is nonnegative, and a placement at the
budget makes each of them vanish. The reading is then exact, and
step (S4) uses nothing quantitative: no error bound for the linear tests, no
Lipschitz constant, and the penalty $\mathcal P$ need not dominate the
violation $R$. In case (B) the local part can be negative, because the
threshold may lie above the minimum. A negative local part can pay for a
positive penalty, so a placement within the budget is only
approximately feasible, and the proof needs the quantitative
hypotheses. Only case (B) needs the linear error bound $M$.
For the perimeter core, let $s$ be ten times the total number of rows
and variables after replacing bits by real variables and adding the
bounds in \eqref{eq:bit}. Then \cref{lem:coreerr} gives
$M=s^{s^2}$, so $\log M=O(s^2\log s)$.
The construction must also make the outline coefficient $\kappa_G$
small against the penalty coefficient $\kappa_P$; the perimeter construction does
this with the attenuation $\rho$ of \cref{sec:alslinear}.

\subsection{What the difference explains}\label{sec:template-difference}

\paragraph{Area.}
A bilinear local term lets one gadget enforce one polynomial equation.
Each $F$-test is checked by its own two pairs of blocks, one with
$\omega=1$ and one with $\omega=-1$, and each block can only add area. Hence the
local terms are nonnegative, the threshold $G_0=0$ is their minimum,
and a tight budget forces every term separately to vanish: this is
case (A) of \cref{lem:template}. The penalty is nonnegative for every placement whose displacements
lie within the contact tolerance $\eta$ chosen in the proof of
\cref{lem:settings}, not only for those within
the budget. The
resulting conditions are a conjunction of polynomial equations, which
is what an $\ETRINV{}$ instance needs. No bits are used.

\paragraph{Perimeter.}
By \cref{lem:clipconvex}, for fixed bits the feasible set of the
perimeter core is convex, so the local terms cannot enforce an
equation such as $F(r,t)=0$. Nonconvexity enters only through the bits,
which the construction realizes by exchanging pieces (the plugs of
\cref{sec:alsgrid}), that is, by the choice among cells. What remains
for the real variables is the comparison of the minimum of a sum of
norms over a polyhedron with a threshold. Clips are nonpositive, but
the threshold need not be the minimum of their sum, so a tight budget
does not force the terms one by one. The accounting needs case (B) of
\cref{lem:template}. The resulting threshold problem reduces
to $\CBP$ by \cref{sec:class}. Its certificates are verified with a
$\PosSLP$ oracle in \cref{sec:certificates}.

\section{Area under translations}\label{sec:cham}

\begin{theorem}\label{thm:cham}
Given convex polygons with rational vertices and a rational $L$,
deciding whether there exist translates with pairwise disjoint interiors
whose union has convex hull of area at most $L$ is $\ER$-complete.
This holds even when each polygon has at most six vertices.
In particular $\HAP^{\tr}[\simp]$ is also $\ER$-complete.
\end{theorem}

We use binary rational data and an exact threshold. We make no claim of
strong hardness. The only external hardness input is \ETRINV{}
\cite{AbrahamsenAdamaszekMiltzow2022-artgallery}.
The idea of propagating inequalities by contact and closing them into
equalities is related to the wires and anchors of
Abrahamsen, Miltzow and Seiferth
\cite{AbrahamsenMiltzowSeiferth2024-packing}. We give the geometric
construction and its soundness proof below.

\paragraph{Plan.}
Start with a tiling of a convex polygon. Alter its pieces very slightly.
This forces every low-area placement to be close to the displayed tiling.
Within that neighborhood we use three properties.
\begin{enumerate}[itemsep=2pt]
\item Two rows at a time carry opposite horizontal displacements.
At a corner cut diagonally across a grid junction the difference of two
row displacements adds to a vertical displacement. A path of such contacts
delivers a linear form to the top of the grid.
\item Two adjacent columns support a piece with two sloping lower sides. Together they put a
V-shaped lower bound on the position of its tip. The minimum of the V
moves in two coordinates. Three points on the upper hull can therefore
test a bilinear inequality by collinearity.
\item We first omit the testing point from each triple. The resulting area
bound includes a positive penalty for errors in the row displacements. At equality the
omitted points must lie below their respective chords. This last step
enforces the nonlinear equations without any numerical tolerance.
\end{enumerate}
In the template of \cref{sec:template}, item~1 is the transport step
(S2), items~2 and~3 produce the bilinear local term of step (S3), and
\cref{sec:lock,sec:tileproof} give the rigidity step (S1).
Throughout, positions in the drawing are input coordinates. A displacement
is the translation from these coordinates. No piece is given a constraint
on its motion. Fixing the base at displacement zero just removes a common
translation.

\subsection{A quantitative observation about almost tilings}\label{sec:lock}

\begin{lemma}\label[lemma]{lem:lock}
Let rational convex polygons $K_i$ tile a convex polygon of area $A$.
Suppose the only translations with disjoint interiors and convex union
are common translations. Given a rational $0<\eta<1$, one can compute
in polynomial time a positive dyadic $\rho$ of polynomial bit length
with the following property. Replace each $K_i$ by a convex polygon
$K'_i$ at Hausdorff distance at most $\rho$. If the $K'_i+t_i$ have
disjoint interiors, $t_1=0$, and hull area at most $A+\rho$, then
$\|t_i\|_\infty<\eta$ for every $i$.
\end{lemma}

\begin{proof}
We detail the effective bound since a qualitative compactness argument
would leave open the size of the reduction. Use the square
$B=[-1,1]^2$. Choose rational $0<r<1$ such that each $K_i$ contains
a translate of $2rB$, and a rational $R>1$ bounding their coordinates.
These are easy to obtain, for instance from a triangle in each piece.
For $\rho<r/2$ the perturbed pieces contain translates of $rB$ by the
support inequalities. The hull diameter is at most $2(A+1)/r$ by taking
a diameter segment and a point at distance at least $r$ from its line.
Thus a rational box of polynomial bit size bounds all translations and
both hulls. Enlarge it as necessary and write $D$ for a bound on their
diameters and on $1$.

Consider the following conditions on the \emph{original} pieces
$S_i=K_i+t_i$, with a parameter $0\le q\le1$.
\begin{enumerate}[label=(\roman*),itemsep=2pt]
\item For each pair choose a separating direction $n$ normal to an edge
of either original polygon, with $\|n\|_1=1$ and either sign allowed.
Require $\max_{S_i} n\cdot x\le\min_{S_j} n\cdot x+q$ in that direction.
\item For all $i,j$, require $(S_i+S_j)/2\subseteq\bigcup_k(S_k+qB)$.
\item Require $t_1=0$, the box bounds and
$\max_i\|t_i\|_\infty\ge\eta$.
\end{enumerate}
At $q=0$ these conditions are impossible. Indeed (ii) makes the compact
union closed under midpoints and hence convex.

These conditions are a Boolean combination of linear tests of polynomial
coefficient size. For (ii), write the failure of containment using a
witness point in the plane, the half-planes of the pairwise Minkowski
average, and one strictly violated half-plane per expanded polygon.
The normals of an expanded polygon come from the polygon and the square.
Eliminate the two coordinates by two rounds of Fourier--Motzkin
elimination on each conjunction, retaining strict signs. There is no need
to enumerate the choices. A bound on the row sizes is obtained by taking
the largest initial bit length after clearing denominators and replacing
it by twice that bound plus two at each elimination. Forming the initial
rows, including all possible normals, takes polynomial time.

Consequently every feasible $q$ is bounded below by a computable
inverse power of two with polynomially many bits. More explicitly, let $b$ bound the bit sizes of
the resulting integer rows including right sides and box constraints,
and let $d$ be the number of displacement coordinates plus one. In a
nonempty conjunction of sign conditions the closure is obtained by
weakening strict signs, by interpolation with a feasible point. Its
minimum $q$ occurs at a vertex. This minimum cannot be zero, since
(i)--(iii) together are closed in $(t,q)$, including (ii) by continuity
in Hausdorff distance. Cramer's rule gives the uniform lower bound
$1/(d!\,2^{bd})$.

Finally, a placement of the perturbed pieces satisfies (i) and (ii)
for $q\le C\sqrt{\rho}$ with an effectively bounded rational $C$.
For (i), separation of the perturbed pieces gives a gap at least
$-2\rho$ in a Euclidean unit direction for the original pieces.
If $t_j-t_i$ lies outside the interior of $K_i-K_j$, one facet
already gives (i) with zero slack. Otherwise a ray in the separating
direction exits that polygon within distance $2\rho$. The facet
crossed has normalized slack at most $2\rho$, since its normal
of $1$-norm one has Euclidean norm at most one. For (ii), the uncovered area in the perturbed hull is at
most $C_0\rho$. Indeed the area change of each piece is bounded by the
area of a parallel strip of width $\rho$ around one of the two convex
sets, at most $\pi D\rho+\pi\rho^2$ by the parallel-body formula.
Take $C_0=1+4n(D+1)$ for $n$ pieces.
If a point in that hull is at distance $h$ from the perturbed union,
the copy of the hull scaled about the point by $h/(2D)$ lies in the
uncovered region for $h>0$. Its area is at least
$4r^2(h/(2D))^2$. Thus every midpoint for the original union is within
$2\rho+D\sqrt{C_0\rho}/r$ of that union, by moving both endpoints and
the nearest piece. Taking $\rho$ sufficiently small that
$(2+DC_0/r)\sqrt{\rho}<1/(d!\,2^{bd})$ proves the claim.
\end{proof}

\subsection{Small signals and the upper boundary}\label{sec:small}

We describe the desired displacements first. We use a small dyadic
$\tau>0$ and put $\epsilon=\tau^2$. The number of pieces and the zero
tiling will be independent of $\tau$.

\paragraph{The algebraic core.}
The geometric part uses \ETRINV{} only through the following
restricted system, the \emph{area core}. It is the counterpart of
the core of \cref{def:core} for perimeter.

\begin{definition}\label[definition]{def:areacore}
An instance of the \emph{area core} with scale $\epsilon>0$ consists
of real signals $u_1,\ldots,u_n$, linear tests
$c+\sum_i a_iu_i\le0$, and \emph{$F$-tests} on pairs $(r,t)$ of
signals, which require
\[
 F(r,t)=r+t+rt=0 .
\]
Each linear test uses one to three distinct signals, each with
coefficient $\pm\frac12$ or $\pm1$, and its constant is
$c=c_1\epsilon+c_2\epsilon^2$ with rationals $|c_1|\le2$ and
$|c_2|\le4$. The question is whether all tests hold simultaneously.
\end{definition}

\begin{lemma}\label[lemma]{lem:areacore}
Given an instance of \ETRINV{} one can compute in polynomial time
an instance of the area core with the following properties, for every
$\epsilon>0$.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item Every solution of the area core yields a solution of the
\ETRINV{} instance.
\item If $\epsilon\le1/16$, every solution of the \ETRINV{} instance
yields a solution of the area core with $|u_i|\le8\epsilon$ for all $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Give every constraint of the source its own block of fifteen signals.
The first slots of a block carry the occurrences of the variables of its
constraint. Two occurrences of the same variable are linked by the two
tests $\pm(u-u')\le0$; then no variable index has to be stored in a
signal. An occurrence of a variable $z$ stands for $u=\epsilon z$, and
the tests $\epsilon/2-u\le0$ and $u-2\epsilon\le0$ encode the range
$\frac12\le z\le2$ of \ETRINV{}. The constraints $z=1$ and
$z+z'=z''$ scale to linear equations, each written as two tests of
opposite signs.

For the square of a signal $w$ we use the relation
\[
 F(r,t)=(1+r)(1+t)-1,\qquad J(r)=(1+r)^{-1}-1 ,
\]
so that $F(r,t)=0$ means exactly $t=J(r)$ (and $r\ne-1$). Take six
fresh signals and the three $F$-tests
\[
 F(w,t_1)=F(-w,t_2)=F\bigl(\tfrac12(t_1+t_2),t_3\bigr)=0 ,
\]
whose arguments are defined by linear equations. Since
$\frac12(J(w)+J(-w))=w^2/(1-w^2)$ and $J(w^2/(1-w^2))=-w^2$, these
tests hold if and only if $t_3=-w^2$; for the direction from the
$F$-tests to $t_3=-w^2$ no bound on $w$ is needed, because each
$F$-test already forces its argument to differ from $-1$. Replace
$zz'=1$ by $uu'=\epsilon^2$ and write it as
\[
 4uu'=(u+u')^2-(u-u')^2=4\epsilon^2 ,
\]
using two square chains, for $w=u+u'$ and $w=u-u'$, and one linear
equation between their outputs with constant $\pm4\epsilon^2$.

All tests have the stated form. For (a), the range tests and links
give a well-defined value $z=u/\epsilon\in[\frac12,2]$ for each
variable, and the tests of each constraint give the constraint. For
(b), set the occurrence signals to $\epsilon z$, the square chains to
their intended values, and the unused slots to $0$. Then $|w|\le4\epsilon\le\frac14$, the
denominators $1\pm w$ and $1-w^2$ do not vanish, and every intended
value is at most $8\epsilon$ in absolute value. Trivial constant tests may be
decided immediately, and a fresh variable fixed to $1$ ensures
nonempty lists.
\end{proof}

The core has no single budget: every $F$-test is an equation of its
own. The construction below checks each test by a separate local
area term, and the tightness of the total area makes every term
exact. \Cref{sec:template-difference} explains why the perimeter
core cannot have this form.

\paragraph{Blocks.}
Use one block for each linear inequality, and four for each $F=0$
test. Write $m$ for the number of blocks, $K=12$, $W=Km+1$.
The grid is $[0,W]\times[0,H]$, with $H$ specified below. In describing
the upper boundary we subtract $H$ from all heights. Set
\[
 f(x)=\tau x(W-x),\qquad p_j=\tfrac12+Kj\quad(0\le j\le m).
\]
Place the nominal tips of the posts at $(p_j,f(p_j))$, and endpoints
$(0,0),(W,0)$. In a block starting at $p=p_j$ use coordinates relative
to $O=(p,f(p))$, and let $E=(K,bK)$ be the next post in these coordinates.
Here $b$ is the slope of the chord. A linear test uses one tip at
abscissa $p+6$, of nominal height $f(p+6)$, to be raised by
$\max(0,c+\sum a_i u_i)$.

For each nonlinear test use the following pair of blocks once for
$\omega=1$ and once for $\omega=-1$. Put
\[
 d=7/2,\qquad D=15/2,\qquad k=\frac{dD}{d+D},\qquad
 s=\frac{f(p+D)-f(p)}D .
\]
The first block has two intended tips, in coordinates relative to $O$,
\begin{align}
 P&=(d+kr,\ s(d+kr)-\omega dkr),\nonumber\\
 Q&=(D+kt,\ s(D+kt)+\omega Dkt).\label{eq:pqtips}
\end{align}
At zero signal $P$ lies on $OQ$. Direct expansion gives
\begin{equation}\label{eq:detexact}
 \det(P,Q)=\omega dDk\,F(r,t).
\end{equation}
The condition that $P$ be on or below $OQ$ is $\det(P,Q)\ge0$.
Omitting $P$, the excess area over $OE$ is
$K(Q_y-bQ_x)/2$. Its change from zero signal is
$Kk(s-b+\omega D)t/2$. In the second block a vertical tip at the
midpoint abscissa, initially on $f$, has prescribed displacement
\begin{equation}\label{eq:balance}
 -k(s-b+\omega D)t .
\end{equation}
The two changes cancel exactly. The $s,b$ in this expression belong to
the first block.

The reference upper chain joins the endpoints, posts and all nominal
tips except $P$ in order of abscissa. They lie on $f$. Its integral above
height $H$ in the original coordinates is denoted by $I_0$. At a solution with $\abs{u_i}\le8\epsilon$ for all $i$ (as supplied
by \cref{lem:areacore}(b)) the same chain with the intended
displacements is concave and has integral
$I_0$. Indeed slopes of successive chords of $f$ decrease by $\tau$ times
the span of the two chords. The combined span of two successive
chords is at least $6$, and all changes of coordinates are $O(\tau^2)$
with absolute constants. The omitted tips
are then on the chain. In soundness we do not assume this concavity.

\subsection{How contacts implement the prescribed tips}\label{sec:contacts}

A grid cell is a nearly unit convex polygon with a vertical side against
each horizontal neighbor and a horizontal side against each vertical
neighbor. Indices increase upwards and to the right, starting at $1$.
Write $(X_{ij},Y_{ij})$ for the displacement of cell $(i,j)$.
We describe the positive-length contacts used in the construction.
Their simultaneous geometric realization, as well as the exclusion of
other arrangements, is proved in \cref{sec:tileproof}.

\paragraph{Frame.}
Let $T=10^9 WH$. The base is the rectangle
$[-7,W+7]\times[-T,0]$ extended below its bottom edge by a triangle
with apex at its midpoint abscissa and slopes $\pm1/5$.
The left wall has vertices
$(-7,0),(0,0),(0,H),(-7,H-1)$. The right wall is its reflection in
$x=W/2$. The walls rest on the base. Their outer vertical edges continue
the sides of the base. Together with the filled grid they form the
convex polygon $B_0$ of area $A$. The output budget is
\begin{equation}\label{eq:actualbudget}
 L=A+I_0 .
\end{equation}

\paragraph{Rows and anchors.}
For $n$ scalar signals take $H=3n+4$ rows. Rows $3i,3i+1$ carry
$u_i,-u_i$ respectively, $1\le i\le n$. All other rows carry zero.
Every unpaired row touches both walls. In each paired row the output leaves
clearance from both walls, except at the anchors. At the left end of a pair cut a triangle out
of the two end cells, with its vertical base on the wall and apex on
their common horizontal line. Its half-height is $1/5$ and its width
is $a/5$, where each anchor has a different positive rational
\[
 a\in[\alpha/2,\alpha],\qquad \alpha=(10^9W)^{-1}.
\]
Use this triangle as a separate convex piece. Its two oblique sides
have $dx/dy=a,-a$ from bottom to top. Use the reflected construction
at the right end with its own $a$. With the walls fixed and both end
columns at zero vertical displacement, left and right contacts require
the sum of the two row displacements to be at least and at most zero,
respectively. Indeed an anchor moving vertically by $v$ contributes
$-av,av$ to the two left bounds when flush against the wall.
A horizontal displacement away from the wall can only increase both
left bounds. The reflected statement holds on the right. The inequalities along rows are
$X_{i,j}\le X_{i,j+1}$. Hence equality holds along both rows.
To realize $u_i,-u_i$, move the left triangle by $-u_i/a$ and the
right by $u_i/a$ vertically, using the corresponding $a$ at each end.

\paragraph{Vertical paths.}
Vertical neighbors give $Y_{i+1,j}\ge Y_{ij}$. At a chosen junction
of four cells we also put a contact from the lower-left cell to the
upper-right cell. Use the normal $(\lambda,1)$ pointing into the
upper-right cell with $\lambda>0$. Thus a step up and to the right gives
\begin{equation}\label{eq:step}
 Y_{i+1,j+1}\ \ge\ Y_{ij}+\lambda(X_{ij}-X_{i+1,j+1}).
\end{equation}
For a signal $u_a$ the lower-minus-upper horizontal differences at the
three successive row boundaries $i=3a-1,3a,3a+1$ are
$-u_a,2u_a,-u_a$ in the intended placement. To add $c_a u_a$ to
a vertical path, use the first boundary with $\lambda=|c_a|$ if
$c_a<0$, and the second with $\lambda=c_a/2$ if $c_a>0$.
For an ordinary linear form use one such step per nonzero term,
in increasing signal order, going straight up in between. We reserve
the third boundary for a second use of the same signal below.
The bottom of a column has lower bound $Y_{1j}\ge h_j$ by placing
the bottom edge at height $-h_j$ over the base.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.86,line join=round,>=Stealth,font=\small]
 \fill[blue!7] (0,0) rectangle (3,2.6);
 \fill[blue!16] (0,0) rectangle (3,1.3);
 \draw[thick] (0,0) rectangle (3,2.6);
 \draw (0,1.3)--(3,1.3);
 \filldraw[fill=orange!35] (0,.45)--(.67,1.3)--(0,2.15)--cycle;
 \filldraw[fill=orange!35] (3,.45)--(2.33,1.3)--(3,2.15)--cycle;
 \draw[->,thick] (1.05,.65)--(1.95,.65) node[midway,above] {$u_i$};
 \draw[->,thick] (1.95,1.95)--(1.05,1.95) node[midway,above] {$-u_i$};
 \node at (1.5,-.4) {Opposite rows};
 \begin{scope}[xshift=4.05cm]
 \fill[blue!15] (0,0)--(1.7,0)--(1.7,1.03)--(1.1,1.57)--(0,1.57)--cycle;
 \fill[orange!22] (1.1,2.6)--(1.1,1.57)--(1.7,1.03)--(2.8,1.03)--(2.8,2.6)--cycle;
 \draw (0,0) rectangle (2.8,2.6);
 \draw (1.7,0)--(1.7,1.03)--(2.8,1.03) (0,1.57)--(1.1,1.57)--(1.1,2.6);
 \draw[very thick] (1.1,1.57)--(1.7,1.03);
 \draw[->,thick] (.7,.68)--(2.1,1.94);
 \node at (1.4,-.4) {Diagonal step};
 \end{scope}
 \begin{scope}[xshift=8cm]
 \filldraw[fill=blue!9] (0,0)--(1.7,0)--(1.7,1.25)--(.45,2.2)--(0,2.2)--cycle;
 \filldraw[fill=blue!16] (1.7,0)--(3.4,0)--(3.4,2.2)--(2.95,2.2)--(1.7,1.25)--cycle;
 \filldraw[fill=orange!25,thick] (.45,2.2)--(1.7,1.25)--(2.95,2.2)--(1.7,2.62)--cycle;
 \fill (1.7,2.62) circle (.045) node[above] {$P$ or $Q$};
 \node at (.85,.6) {$v_-$}; \node at (2.55,.6) {$v_+$};
 \node at (1.7,-.4) {Two supports};
 \end{scope}
\end{tikzpicture}
\caption{Contacts, with slopes and tip heights exaggerated. The two
triangles at the ends of the rows can move vertically. The central
diagram shows the extra contact of two diagonal neighbors. The top
piece at right is triangular in the zero tiling and quadrilateral in
the output.}\label{fig:actualgrid}
\end{figure}

\paragraph{Routing and initial values.}
Within a block number columns $1,\ldots,13$ locally so the first
and last have their centers at the two posts in the unit grid.
Adjacent blocks share only their post column. A post column starts
at $h_j=0$. A linear test travels right to column $7$, starting
$\ell$ columns earlier for $\ell$ terms, with $h_j=c$ in its
starting column and $h_j=0$ in column $7$. Intermediate columns
start at $-M\epsilon$ for $M=10^5$. A counterweight
\eqref{eq:balance} uses columns $6,7$, starting at zero in $6$
and at $-M\epsilon$ in $7$. The two moving tips $P,Q$ are supported
by column pairs $(4,5)$ and $(8,9)$, respectively. Use a path through
columns $3,4,5$ for $P$, and one through $7,8,9$ for $Q$. In each
path the first column starts at zero and the other two at
$-M\epsilon$. The intermediate column supplies the left support,
and the last one supplies the right support. Unused columns start
at zero.
These paths are disjoint in their columns. Every designated diagonal
is internal. In particular the first junction line between columns
$1,2$ of the whole grid and the first line between rows $1,2$ have
no designated diagonals.

Given a solution with $\abs{u_i}\le8\epsilon$ for all $i$ (as
supplied by \cref{lem:areacore}(b)), start with $Y_{1j}=h_j$ and set
$Y_{i+1,j}=Y_{ij}$ unless a step enters $(i+1,j)$. There take the
maximum of $Y_{ij}$ and the right side of \eqref{eq:step} for that
step. A path has at most three steps (a linear test has at most three
signals, a moving tip uses two steps, a counterweight one), each
coefficient has magnitude at most $40$ by the bounds at the end of this
subsection (which assume $\tau W<1/100$, ensured in
\cref{lem:settings}), and a constant satisfies
$\abs{c}\le2\epsilon+4\epsilon^2\le3\epsilon$, since
$\epsilon=\tau^2<10^{-4}$. Hence all partial sums are strictly above
$-M\epsilon$, since $3+3\cdot40\cdot8<M$. Thus a final column with that
initial value receives the prescribed signed form. The final
column of a linear test receives the maximum of zero and its form.

\paragraph{The two supports of a moving tip.}
For each of $P,Q$ cut a downward-pointing triangle from the top of
its column pair. Its apex lies on their vertical seam at depth $1/5$.
The slopes of its lower sides from left to right are $-g,g$, where
$1<g<6/5$ is rational and distinct for each such triangle.
In the output its flat top is replaced with two segments meeting at
the desired zero-signal tip. Its lower sides are unchanged as lines.
A displacement $(x,y)$ of this piece must satisfy
\begin{equation}\label{eq:support}
 y\ge Y_- -g(x-X_-),\qquad
 y\ge Y_+ +g(x-X_+),
\end{equation}
where the subscripts denote supporting grid cells. Indeed each
support lies below the corresponding side. For intended motion
$(x_*,y_*)$ in \eqref{eq:pqtips}, send
\[
 v_-=y_*+gx_*,\qquad v_+=y_*-gx_*
\]
to the two columns. These are single signal terms since
$(x_*,y_*)=(kr,(s-\omega d)kr)$ or $(kt,(s+\omega D)kt)$.
To deliver both forms, write $w=r$ or $t$ for the signal in question.
The first step sends $v_-$ to the intermediate column by the usual
rule. Keep propagating that value vertically. From this same column,
also take a second diagonal step at the \emph{third} row boundary of
$w$, with $\lambda=2gk$. It adds $-2gkw=v_+-v_-$, so the last column
receives $v_+$. The first step arrives in time even if it used the
second boundary. This is why we need only diagonals of one orientation.
With exact rows and tight paths, \eqref{eq:support}
becomes $y\ge y_*+g|x-x_*|$. All nonzero coefficients of signals in the prescribed forms
have magnitude at most $40$ and at least $1/2$ for $\tau W<1/100$:
since $k=105/44<12/5$, $\abs{s},\abs{b}\le\tau W$ and $g<6/5$, the
largest is $k(D+g+\abs{s})<21$, from the support forms of $Q$.
The nonconstant coefficients have nonzero limits as $\tau\to0$.
In particular no designated diagonal vanishes in the limiting
construction.

\subsection{Building and recognizing the zero tiling}\label{sec:tileproof}

The remaining issue in constructing a grid is that diagonally opposite
unit squares share only a point. We stagger the ends of the straight
seams so that one diagonal pair shares an edge at each junction.
We make even the undesignated diagonals match in the zero tiling,
then open gaps at just those diagonals in the output.

\paragraph{Staggered grid.}
Write $\xi_{ij}$ for the abscissa of the seam after column $j$ in
row $i$, and $\zeta_{ij}$ for the height of the seam above row $i$
in column $j$. Boundary seams are $0,W$ and $0,H$, respectively.
At each internal junction prescribe $\lambda$ as in
\eqref{eq:step}, using the limiting coefficient at $\tau=0$.
For an undesignated junction use a distinct rational
$\lambda\in(3,4)$ avoiding all the designated magnitudes.
Choose small positive parameters $l_{ij}$ and impose
\begin{equation}\label{eq:stagger}
 \xi_{ij}-\xi_{i+1,j}=l_{ij},\qquad
 \zeta_{ij}-\zeta_{i,j+1}=\lambda l_{ij}.
\end{equation}

At every junction the lower-left and upper-right rectangles
overlap in a small rectangle. Cut it along the segment
\[
  (\xi_{i+1,j},\zeta_{ij})\ \text{ to }\
  (\xi_{ij},\zeta_{i,j+1}).
\]
It has slope $-\lambda$. Give the lower half to the lower-left cell
and the upper half to the upper-right cell. Locally the other two rectangles end at the
endpoints of the cut. The result is a tiling by rectangles with
some corners truncated. All cuts are disjoint since the seam coordinates
are within $\beta=1/(10^5 WH)$ of the corresponding integers.
The parameters achieving this will be chosen shortly. Cut the side
anchors and top triangles as described earlier, with the top triangles
based on the line of height $H$. These cuts are far from the
staggered corners. All pieces are convex.

\paragraph{Choice of numbers.}
Take as independent parameters the $l_{ij}$, the offsets $\xi_{1j}-j$
and the offsets $\zeta_{i1}-i$. Integrating \eqref{eq:stagger} along
each line gives all other offsets. We require the following two
properties, for the rectangles before corner cuts.
\begin{itemize}[itemsep=2pt]
\item A subset of widths summing to $W$ consists of one full row.
\item A subset of heights summing to $H$ consists of one full column.
\end{itemize}
As formal affine identities these hold because the internal $\xi$'s
are independently variable by the first recurrence. A vanishing
coefficient at a seam requires equal membership on both sides.
Thus the subset is a union of rows and the constant term gives
one row. The internal $\zeta$'s are likewise independently variable
by the second recurrence, since every $\lambda$ is nonzero.
Independence of the two families \emph{jointly} is unnecessary.

To preserve all nonidentities choose the parameters in any fixed
order as $N^{-1},\ldots,N^{-q}$, with $q$ their number.
After multiplying by the product of all denominators of the
$\lambda$'s, every coefficient of a subset equation is an integer
of absolute value at most $C=1000(WH+1)^2$ times that product.
Take an integer $N>4C+1000/\beta$. The first nonzero term dominates
the tail, and all offsets have magnitude below $\beta$. This uses
polynomial bit length. For the slope choices one may use distinct
equally spaced rationals in the indicated intervals and skip forbidden
values. In particular the side anchors have absolute slopes at least
$1/\alpha$, and the top triangles have absolute slopes in $(1,6/5)$.
The latter interval is disjoint from the path slopes for the linear
coefficients used here (integer or half-integer magnitudes, possibly
halved for a positive rightward step). The first tip and balance coefficients even after halving have
magnitude greater than $2$, and $2gk>4$.
The slopes $1/5,1/7$ in absolute value are reserved for the frame.

\begin{lemma}\label[lemma]{lem:uniquegrid}
Every translational tiling of a convex polygon by these pieces
is the displayed tiling up to a common translation.
\end{lemma}

\begin{proof}
For each unit normal $n$ subtract total edge length with normal $-n$
from total edge length with normal $n$. On any tiling all internal
lengths cancel, by subdividing along contacts. The result for the hull
is therefore the same as for $B_0$. This observation alone would
allow extra pairs of parallel sides. Here the two base slopes and
the two wall slopes have no opposing edges anywhere in the pieces.
Each of those four edges must be entirely exposed.
The hull cannot extend to the left of the base. Otherwise the
relative interior of the entire left edge of the base is interior to
the hull, so the edge must be covered by oppositely oriented vertical
edges of the other pieces. Their total length is less than $10^3WH<T$
by the dimensions above. The right edge works the same way. Hence the
width is exactly $W+14$. The upward horizontal edge length on the hull
is at least $W$ by cancellation. Together with the two exposed wall
slopes this uses the full horizontal projection of the upper chain.
The bottom slopes already use the full lower projection. Only vertical
edges can remain. The area, fixed by the sum of piece areas, determines
the height. Thus the hull is $B_0$. Each wall is fixed by its unique
exposed slope and the remaining region is the grid rectangle.

Each oblique anchor or top-triangle edge has only one possible
opposite mate of the same length, and neither can appear on the grid
boundary. They therefore coincide in full. Gluing the triangles back
along these edges reconstructs the nearly unit grid cells. An anchor
or a top triangle meeting two cells fixes both in their relative
positions. We can thus repartition each such group across its original
straight seam. No end-cell group meets a top group.

In any tiling of the rectangle by the resulting truncated cells,
each cell occupies a unique unit grid position to within $1/20$.
Here are details. Each cell is contained in its underlying rectangle
and contains that rectangle inset by $4\beta$ on all sides.
Through the middle third of a chosen cell take a horizontal line
avoiding the $4\beta$-neighborhoods of all horizontal rectangle
edges. The total forbidden length is at most $16WH\beta$. This line
cuts cells in full widths within $2\beta$ of $1$. Thus the left
coordinate of the chosen rectangle is within $2WH\beta$ of an
integer. The vertical argument is identical. The inset rectangles
preclude two cells at the same position, and the count gives a
bijection.

Horizontal lines at half-integer heights now cut exactly the cells of
a row, in their full widths. By the subset property these are the
cells of one original row. Similarly the columns are permuted. At
the first vertical junction line, for every consecutive row pair
the undesignated diagonal has its own slope with a unique opposite
mate, so the lower-left cell and upper-right cell must still meet
in that order. The row permutation therefore preserves every
successor relation. The first horizontal junction line forces the
column permutation in the same way. With both orders fixed, adding
the widths from the left and heights from the bottom gives each
rectangle's exact original coordinates. This fixes the entire tiling.
\end{proof}

\paragraph{Passing to the output pieces.}
Use the same stagger construction with the actual $\lambda$'s at
$\tau>0$ and the same independent parameters. All signs stay fixed.
Set $h=\tau$ for the following clearances.
\begin{enumerate}[itemsep=2pt]
\item At each undesignated diagonal move both cutting lines into their
respective cells by $h$ in vertical intercept. Keep all designated
diagonals tight. In paired rows move the vertical sides facing the
walls inward by $h$, retaining the original slanted anchor lines
and the original triangles. Set the lower boundaries in the first
row to $-h_j$ as prescribed.
\item Clip each top cell by the horizontal line of height $H-h$,
keeping its sloped support line if present. For a post or a vertical
output use instead the two lines joining the nominal tip to the
points of height $H-h$ on its two vertical sides, taking the
intersection of the lower half-planes. These cells have no support
cut. All post and vertical tip abscissae are at nominal unit-column
centers.
\item In each top triangle keep the lower vertex and the lines of
its lower sides. End those sides at height $H-h$ and join the ends
to the nominal tip in \eqref{eq:pqtips} at $r=t=0$. The tip lies
strictly between their abscissae. This gives a convex quadrilateral
since the slopes to the tip tend to zero and $g>1$.
\end{enumerate}
The base and walls are unchanged. Every listed change is by cutting a
corner, moving a supporting line, or adding an upper tip. No slot or
nonconvex piece is used.

\begin{lemma}\label[lemma]{lem:settings}
A positive dyadic $\tau$ of polynomial bit length can be chosen in
polynomial time so that all the following hold.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item In every placement of area at most $L$, after fixing the base,
all displacements have norm $\|\cdot\|_\infty<10^{-4}$ and all the
specified contact inequalities are necessary.
\item For a solution with $\abs{u_i}\le8\epsilon$ for all $i$, the prescribed displacements satisfy
non-overlap, and the only points needed for the upper boundary
between the walls are the intended tips and endpoints.
\end{enumerate}
\end{lemma}

\begin{proof}
We give the details for choosing the scale and for local validity of
the inequalities. At the zero tiling every contact used is along a
common edge of positive length. Choose a point in the relative interior
of each such common segment, for instance its midpoint. In a small
square centered there each of the two polygons is locally just the
corresponding closed half-plane. Indeed all nonincident inequalities
are strict there after merging collinear sides. Take the square radius
below a tenth of the minimum of their slacks divided by the respective
normal $1$-norms, also below one tenth of the distance to either
segment endpoint in the infinity norm. Use a common smaller positive
dyadic $\eta<10^{-4}$, allowing a further factor of ten.
Thus under translations of norm below $\eta$, and sufficiently small
changes of the displayed lines, reversing the required inequality
creates interior overlap inside the square. The two contacting lines
remain parallel, with either the same original intercept or the
prescribed shift at the floor. New split roof edges converge to the
same upper half-plane and are strict at all these witnesses unless
they are the contact being tested, which never occurs. This argument
also applies to the base contacts and the two wall contacts of each
unpaired row. Apply \cref{lem:lock} to \cref{lem:uniquegrid} with this
$\eta$. Ensure that all vertex changes (allowing an extra vertex
on a limiting edge) and $I_0$ are below the resulting bound $\rho$.
This gives (a).

For (b), in the placement from a solution the row displacements are
as prescribed, each column uses the upward recursion, and each top
piece uses its intended displacement. Their magnitudes, including
anchor travel, are bounded by $C_1\tau^2$ with, for example,
$C_1=10^6/\alpha$. Each pair that shared an edge in the tiling has a
separating line. Along the grid axes this follows from monotonicity.
At designated diagonals use \eqref{eq:step}, at supports use
\eqref{eq:support}, and at anchors use the equalities for the two
slopes and vertical contact with the wall. The bottom bounds give
separation from the floor. At undesignated diagonals and recessed
vertical sides the gap of order $\tau$ dominates relative motion
of order $C_1\tau^2$.

For clarity, consider also contacts only at a vertex of the template.
At an internal staggered junction each endpoint has exactly three
incident cells, pairwise sharing edges. The same holds at the point
of an anchor or support triangle inside the grid. At an endpoint
of an anchor base the three incident pieces are the two contacting
pieces and the wall, with all three pairs covered by the preceding
checks. On the open top boundary only two pieces meet at a subdivision
point. At the two bottom corners of the grid all three pairs
share edges as well. Hence no further point contact requires an
inequality. Pairs disjoint in the template stay separated on taking
the scale small enough. Finally, every top vertex other than a
prescribed tip is below height $H$ inside the grid, since the
recession exceeds the vertical travel. The pieces stay between the
walls. The concave chain from \cref{sec:small} has slopes of magnitude
less than $1/7$, so it joins the walls convexly and contains all
remaining grid vertices below it.

Here and throughout, the smallness choices are effective. To make
this explicit, first compute all rational bounds at the zero tiling,
including a strict separating projection gap for each disjoint pair,
using polygon edge normals. Take the required perturbation smaller
than a tenth of these gaps for normalized normals and smaller than
the contact margins just described. The seam coordinates, line
coefficients, vertices and $I_0$ are rational functions of $\tau$ of
bounded degree and polynomial coefficient bit size. In particular
each changed $\lambda$ is affine with fixed sign choice, and the
top vertices use intersections with lines of nonzero limiting
slope or with vertical sides. The limiting vertices at a split
edge are specified directly. All tests for preserving the orders,
strict margins, convex corners, and upper slope bounds above are
polynomially many rational sign tests. For the estimates uniform
in a solution use $C_1\tau^2$, e.g.\ require
$1000C_1\tau^2<\tau$, $\tau W^2<1/10$ and $\tau W<1/100$. Coordinate changes of that
size in the upper chain change a slope by at most $20C_1\tau^2$
because horizontal separations are at least $1/2$ at zero.
Clear denominators in each test. For an integer polynomial of
degree $e$ and coefficient bound $B$, the sign at
$0<\tau<1/(2(e+1)(B+1))$ is that of its lowest nonzero coefficient.
This supplies a common dyadic scale of polynomial bit length and
requires no bound on the separation of roots of the encoded system.
\end{proof}

\subsection{The exact area bound}\label{sec:pay}

This subsection proves the inequality of the accounting step (S4) of
\cref{sec:template}; the proof of \cref{thm:cham} then applies case (A)
of \cref{lem:template}.

We prove soundness for an arbitrary budget-feasible placement.
\Cref{lem:settings} makes the following local inequalities applicable.
Let the wall translations be $(l,e_L),(r',e_R)$, where $e_L,e_R\ge0$
by the base contacts. Put
\[
 U=|l|+|r'|,\qquad
 Z=Y_{H,1}+Y_{H,W},\qquad B=U+\alpha Z.
\]
Both terms of $Z$ are nonnegative. The two outer columns start at
zero, and their vertical displacements are nondecreasing and bounded
by $Z$. Every unpaired row gives
$l\le X_{i1}\le\cdots\le X_{iW}\le r'$, so $l\le r'$.

\paragraph{Reading one value per row pair.}
For rows $i,i+1$ of a pair, adding the left anchor inequalities
eliminates the vertical displacement of the triangle. Its horizontal
displacement is at least $l$. The two right inequalities have the
reverse sense and use the right anchor's horizontal displacement,
which is at most $r'$. Therefore
\[
 2l-\alpha Z\ \le\ X_{i1}+X_{i+1,1}
 \ \le\ X_{iW}+X_{i+1,W}\ \le\ 2r'+\alpha Z .
\]
For example the two left inequalities for anchor displacement $(u,v)$
are $X_{i1}-aY_{i1}\ge u-av$ and
$X_{i+1,1}+aY_{i+1,1}\ge u+av$.
Each row is nondecreasing, so its total increase is at most
$2(r'-l)+2\alpha Z\le 2B$. Read its signal
from the first column of the lower row. At every column the two
horizontal displacements differ from the signal and its negative,
respectively, by at most $5B$. Zero rows have error at most $U$.
No range assumption on the signals is needed.

Consequently every path delivers at least its prescribed form at
the read signals minus $2000B$, since each of at most four steps
has error at most $10\lambda B$ with $\lambda\le40$. There is no
loss on a straight vertical step. The same lower bound holds with
the maximum with zero for a linear test. For a moving tip, the two
top supports have horizontal errors at most $U$. By
\eqref{eq:support} its actual displacement obeys
\begin{equation}\label{eq:payV}
 y\ge y_*+g|x-x_*|-3000B .
\end{equation}
The ideal displacements here always use the signals just read.

\paragraph{Cost outside the top chain.}
The hull contains the two nominal-height wall tops shifted only
horizontally, since the walls moved slightly upwards. In particular
use the endpoints $(l,H),(W+r',H)$. Let $I$ be the integral relative
to height $H$ of the polygonal chain joining these endpoints through
the actual posts, linear tips, $Q$ tips and balance tips, omitting
all $P$ tips. The abscissae are strictly increasing by the displacement
bound. Joining points in this order gives a lower bound even if some
are interior to the hull. We claim
\begin{equation}\label{eq:wall}
 \area(\text{hull})\ \ge\ A+I+TU/5 .
\end{equation}
For a wall let $z$ be its outward horizontal displacement, namely
$-l$ or $r'$, and let $e$ be its upward displacement. Join the
outer base corner at height $0$ to the horizontally shifted outer
wall corner at height $H-1$, then follow the horizontally shifted
wall top. Relative to the original outline the change up to height $H-1$ is
$(H-1)z/2$ on that side. The horizontal change
grows linearly from $0$ to $z$, and above this level the change is $z$ for
one unit of height. Thus the total is $(H+1)z/2$ when including
that last strip. Equivalently this coefficient is the half difference
of the heights of the neighbors of the two translated vertices in
the shoelace formula, summed over those vertices. For $z>0$ we can further replace the side from
height $-T$ to $H-1$ by the two segments via the actual outer wall
foot at height $e$. The extra area is $(T+H-1-e)z/2$ by the
trapezoid rule. All vertices of this outline are in the hull.
The chain stays above $H-1$ and between the two inner wall
abscissae, so the resulting outline is simple. The signed terms sum to a nonnegative quantity since
$r'-l\ge0$, and the positive $z$'s sum to at least $U/2$.
This proves \eqref{eq:wall}.

\paragraph{Cost on the top chain.}
We next show
\begin{equation}\label{eq:chainlower}
 I\ \ge\ I_0+\tfrac12 Z+
 6\sum_{\text{linear tests}}\max(0,c+\textstyle\sum a_i u_i)
       -10^5 W B .
\end{equation}
For fixed abscissae the coefficient of an internal height is half
the distance between its two neighbors in abscissa. Each post has
nonnegative lift and its coefficient is at least $1/2$. Remove all
post lifts, retaining the term $Z/2$. Next put the endpoints, posts,
vertical outputs and balance tips back at their nominal
\emph{abscissae}, leaving their heights unchanged and the $Q$'s
untouched. Each horizontal change is at most $U$ because the top row
is unpaired. This costs at most $2WU$: all heights relative to $H$
are bounded by $1$ (take $\tau W^2<1/10$), and the derivative of
the integral with respect to one abscissa has magnitude at most $1$.

Every block now has its two nominal posts and one intermediate
point. A vertical output's height has coefficient $K/2=6$. A $Q$
tip changes the area from its ideal value by
$6((y-y_*)-b(x-x_*))\ge-18000B$ by \eqref{eq:payV}, since
$|b|<1<g$. Thus we can replace the retained tips by their ideal
values at cost at most $18000B$ per block. The linear tests keep
their nonnegative contributions, and \eqref{eq:balance} cancels
each ideal $Q$ change exactly. This proves \eqref{eq:chainlower}.

\begin{proof}[Proof of \cref{thm:cham}]
We apply case (A) of \cref{lem:template} with $\kappa_P=\kappa_G=1$,
the read signals as the point $z$, and the penalty $\mathcal P=\mathcal E$
below. Let $\hat G$ be the sum of the areas of
the triangles $OPQ$ over the blocks whose actual $P$ lies above the
line $OQ$. By the displacement bound of \cref{lem:settings}(a) and the
nominal abscissas $0<d<D$, every actual $P$ lies strictly between its
$O$ and $Q$ in abscissa. Inserting
these $P$ into the chain of \eqref{eq:wall} keeps the chain monotone in
abscissa and its vertices in the hull, so
$\area(\text{hull})\ge A+I+TU/5+\hat G$. Together with
\eqref{eq:chainlower},
\[
 \mathcal E:=\area(\text{hull})-L-\hat G\ \ge\
 (T/5-10^5 W)U+(\tfrac12-10^5W\alpha)Z
 +6\sum_{\text{linear tests}}\max(0,c+\textstyle\sum a_i u_i)\ \ge0 .
\]
Both coefficients are strictly positive.

Suppose $\mathcal E=0$. Then $U=Z=B=0$ and all linear tests hold, so $R=0$.
All retained tips must be at their intended positions: posts and
vertical outputs can only rise, with strictly positive area
coefficient, and moving $Q$ horizontally costs at least
$6(g-|b|)|x-x_*|$, after which any additional lift costs strictly
positive area. In particular $I=I_0$. Each $P$ is between its $O$ and
$Q$ in abscissa. The slope of $OQ$ has magnitude below $1$ by the
nominal slopes and the displacement bound. By \eqref{eq:payV} with
$B=0$, the actual $P$ is at least as high relative to this line as
the ideal $P$. The ideal $P$ is above $OQ$ exactly when
$\det(P,Q)<0$, and then its triangle has area $-\det(P,Q)/2$. By
\eqref{eq:detexact} the two blocks of an $F$-test have determinants
$\pm dDk\,F(r,t)$, so
\[
 \hat G\ \ge\ G(z):=\sum_{F\text{-tests}}\tfrac12dDk\,\abs{F(r,t)} .
\]
If moreover $\hat G=0=G_0$, then every $F$-test holds and $z$ is a
solution of the area core. Since $\hat G\ge0=G_0$ always, this is
case (A), and by \cref{lem:template} a placement within the budget
yields a solution of the area core; \cref{lem:areacore}(a) recovers a
solution of the input.

Conversely a solution of the input gives, by \cref{lem:areacore}(b)
(applicable since $\epsilon=\tau^2<10^{-4}$ by the choice of $\tau$ in
\cref{lem:settings}), a solution of the area core with $|u_i|\le8\epsilon$, and it extends to a
placement by \cref{lem:settings}(b). Its hull has area $A+I_0$ by the cancellations
and collinearities in \cref{sec:small}. The construction has
$O(WH)$ polygons. Every interior rectangle can be cut only at the
southwest and northeast corners. A side cell can have at most one
such cut and one anchor cut. A top cell can have only the southwest
cut and at most one support cut or one extra upper tip. The frame
pieces have at most five vertices, and the remaining pieces are
triangles and quadrilaterals. Thus every polygon has at most six
vertices.
All choices above take polynomial time with rational arithmetic.
Membership follows from \cref{thm:member}.
\end{proof}

\section{Translational perimeter and a single length budget}\label{sec:length}
\newcommand{\plen}[1]{\left\lVert #1\right\rVert_2}

The area construction tests whether a moving point crosses a chord.
For perimeter we want each local change of the boundary to contribute
a prescribed length. The following problem separates the discrete
choice of linear constraints from the cost of the resulting vectors.

\begin{definition}\label[definition]{def:als}
An instance of \ALS{} consists of a rational linear system in
$x\in[-1,1]^n$ and $b\in\{0,1\}^q$, a list of rational affine maps
$A_i(x,b)$ into $\R^2$, and a rational $T$. All numbers are in binary.
Is there a solution of the linear system with
\[
                   \sum_i\plen{A_i(x,b)}\le T\ ?
\]
The linear system permits equations and weak inequalities. Equivalently
one can use a bounded disjunction of linear alternatives at each gate,
by introducing indicator bits and using the box bounds to deactivate
unselected inequalities.
\end{definition}

\begin{theorem}\label{thm:als}
Under deterministic polynomial-time many-one reductions,
\[
 \HPP^{\tr}[\cv]\ \equiv_m^p\ \HPP^{\tr}[\simp]\ \equiv_m^p\ \ALS{} .
\]
The target instance specifies only convex pieces and a perimeter threshold.
There is no prescribed container.
\end{theorem}

\subsection{The upper reduction}\label{sec:alsupper}

Choose separating edges for all pairs of triangles as in
\cref{def:cells}. Budgets $L\le0$ are trivial for positive-area input pieces. Fix the first piece
and use a reference vertex on each piece. All placed vertices are
within $L/2$ of the first reference vertex by \cref{lem:diameter}.
Translate the latter to the origin. Use bits to sort all placed vertices
$(x_j,y_j)$ by nondecreasing abscissa, allowing any order of ties.
The sorting can use a permutation matrix of bits with conditional
linear equalities on the permuted coordinates. All piece offsets
are bounded by fixing an input vertex of each piece as its local
origin. Thus the conditional constraints have rational bounds of
polynomial bit length.

At each abscissa introduce two heights $u_j\ge y_j\ge l_j$ within
$[-L/2,L/2]$. Traverse the upper points from left to right and the
lower points from right to left and close the walk, including the two
vertical end segments. Require its total Euclidean length to be at most
$L$. This is one \ALS{} test after rescaling bounded variables. The
convex hull of the walk contains the input points. Its perimeter is
at most the walk length, since in each direction the variation of
the closed projected walk is at least twice its width, and integration
over a half-turn gives the result. Conversely take the two endpoints
of each vertical slice of the actual hull. This gives exactly its
boundary length, even with repeated abscissae and vertical sides.
No constraint on the turns of the walk is required.

\subsection{An algebraic core}\label{sec:core}

The geometric part of the reduction uses \ALS{} only through a
restricted problem, which we call the \emph{core}. The core keeps
a linear system in normal form, and replaces the sum of lengths by
a sum of corner increments, one for each cut of the roof
(\cref{sec:alsplan}). This subsection reduces \ALS{} to the core by linear algebra
alone. The remaining subsections reduce the core to
$\HPP^{\tr}[\cv]$.

\paragraph{Directions and angle parameters.}
The roof of the construction uses the rational unit directions
\[
 e(t)=(\cos(4\arctan t),\sin(4\arctan t))
 =\frac{(1-6t^2+t^4,\,4t(1-t^2))}{(1+t^2)^2}.
\]
For rational $\sigma\in(0,1)$ put
\[
 \gamma_\sigma=\frac{1-6\sigma^2+\sigma^4}{(1+\sigma^2)^2},\qquad
 C_\sigma=\frac{1-\sigma^2}{1+\sigma^2},\qquad
 S_\sigma=\frac{2\sigma}{1+\sigma^2},
\]
so that $\gamma_\sigma=\cos(4\arctan\sigma)$,
$C_\sigma^2+S_\sigma^2=1$ and $\gamma_\sigma=C_\sigma^2-S_\sigma^2$.
For $X,Y\ge0$ define the \emph{clip}
\begin{equation}\label{eq:clipsigma}
 \operatorname{clip}_\sigma(X,Y)=\sqrt{X^2+Y^2+2\gamma_\sigma XY}-X-Y .
\end{equation}
The clip is nonpositive, positively homogeneous of degree one, and
vanishes if $X=0$ or $Y=0$. If $1+tt'\ne0$ and
$\sigma=(t-t')/(1+tt')$, the tangent difference formula gives
$e(t)\cdot e(t')=\gamma_\sigma$. Hence a corner of the roof turning
from $e(t)$ to $e(t')$, cut by $U,V\ge0$ along its two edges, has the
perimeter increment
\[
 \plen{Ue(t)+Ve(t')}-U-V=\operatorname{clip}_\sigma(U,V).
\]
Only the single rational number $\sigma$ of the corner enters.

\begin{definition}\label[definition]{def:core}
An instance of the \emph{core} consists of rationals
$\sigma_0,\ldots,\sigma_h\in(0,1/10]$ with $h\ge1$, a system
$\Sigma$ of linear tests in real variables $z_1,\ldots,z_n\in[-1,1]$
and bits $\beta_1,\ldots,\beta_q$, pairs $(X_j,Y_j)$ of real
variables among the $z_i$ for $j=0,\ldots,h$, where $X_j=Y_j$ is allowed, and a rational $G_0$ with
$|G_0|\le2$. The system is in \emph{normal form}: every test reads
\[
 \textstyle\sum_{l=1}^{\ell}c_lw_l+c_0\le0,\qquad \ell\le4,
\]
with distinct variables $w_l$ (real variables or bits),
$c_l\in\{\pm\frac12,\pm1,\pm2\}$ for $1\le l\le\ell$, and
$c_0\in\frac12\Z\cap[-2,2]$. The system $\Sigma$ includes the two
box inequalities for each real variable and the tests $-X_j\le0$ and $-Y_j\le0$. The question is
whether some $(z,\beta)$ satisfying $\Sigma$ has
\[
 G(z)=\sum_{j=0}^{h}\operatorname{clip}_{\sigma_j}(X_j,Y_j)\le G_0 .
\]
Here and in \cref{lem:core}, \emph{size} counts tests and variables.
Running times also account for the bit lengths of the rational data.
\end{definition}

\paragraph{Comparison with the area core.}
The area core of \cref{def:areacore} has a similar linear part, tests
with few terms and bounded coefficients; it has no bits and no box on
its signals, and its constants are scaled by $\epsilon$. The essential
difference lies in the nonlinear part. In the area core every $F$-test is a
separate equation. In the perimeter core all nonlinear terms enter one
sum of clips, compared with one threshold, and for fixed bits the
feasible set is convex (\cref{lem:clipconvex}).
\Cref{sec:template} traces this difference to the outline functional
of perimeter, which is linear in the positions for fixed directions.

\begin{lemma}\label[lemma]{lem:core}
Given an instance $I$ of \ALS{} with $h\ge1$ terms and rationals
$\sigma_0,\ldots,\sigma_h\in(0,1/10]$, one can compute an instance
of the core with these angle parameters that has the same answer as
$I$. The time is polynomial in $|I|$ and the bit lengths of the
$\sigma_j$, and the size is at most $\mathrm{poly}(|I|)$ times one
plus the largest bit length of a $\sigma_j$.
\end{lemma}

\begin{proof}
The pair with index $0$ balances the others. Pairs $1,\ldots,h$
correspond to the terms $A_1,\ldots,A_h$ of $I$.

\emph{Scaling.} Divide the maps $A_i$ and the threshold $T$ by a
common positive rational so that all lengths $\plen{A_i(x,b)}$ and
$|T|$ are at most $1/4$ on the box. Coefficient sums give such a
rational.

\emph{Narrow cones.} For rational $u$ the rotation
\[
 R_u=\frac1{1+u^2}\begin{pmatrix}1-u^2&-2u\\2u&1-u^2\end{pmatrix}
\]
through $2\arctan u$ is rational and preserves the length.
Let $0<\tau\le1$ and let $v\in\R^2$ satisfy $v_1\ge0$ and
$|v_2|\le\tau v_1$. Then $v'=R_{-\tau/4}v$ if $v_2\ge0$, and
$v'=R_{\tau/4}v$ otherwise, satisfies $v'_1\ge0$ and
$|v'_2|\le\frac34\tau v'_1$. Both conditions are linear in $v_2$,
so it suffices to check them at $v_2=0$ and at $v_2=\pm\tau v_1$,
where they reduce to $\frac23\le1-\tau^2/16$ and
$\frac12-\frac{\tau^2}{16}\le\frac34(1+\frac{7\tau^2}{16})$.

For a term $A_i$ put $v=A_i(x,b)$. Choose by bits one of the four
quarter turns, after which $|v_2|\le v_1$, and then by one bit per
step one of $R_{\pm\tau_k/4}$ with $\tau_k=(3/4)^k$, for
$k=0,\ldots,K_i-1$, where $K_i$ is the least integer with
$\tau_{K_i}\le\sigma_i$. Thus $K_i=O(\log(1/\sigma_i))$. Every
choice is a conditional linear equation, imposed with an indicator
bit and relaxed by a rational bound on its residual over the box
as in \cref{def:als}. Denote the final rotated vector by $v'$
and introduce two fresh variables $\xi_i,\eta_i$. Impose
\begin{equation}\label{eq:conecoord}
 v'=\bigl(C_{\sigma_i}(\xi_i+\eta_i),\,S_{\sigma_i}(\xi_i-\eta_i)\bigr),
 \qquad \xi_i,\eta_i\ge0 .
\end{equation}
If $v'_1\ge0$ and $|v'_2|\le\sigma_i v'_1$, set
\[
 \xi_i+\eta_i=v'_1/C_{\sigma_i},\qquad
 \xi_i-\eta_i=v'_2/S_{\sigma_i}.
\]
Both variables are nonnegative since $\sigma_i C_{\sigma_i}\le S_{\sigma_i}$.
Thus every
solution of $I$ extends. Conversely, for every choice of the
rotations and every solution of \eqref{eq:conecoord},
\[
 \plen{A_i(x,b)}^2=C_\sigma^2(\xi_i+\eta_i)^2+S_\sigma^2(\xi_i-\eta_i)^2
 =\xi_i^2+\eta_i^2+2\gamma_{\sigma}\xi_i\eta_i ,
\]
with $\sigma=\sigma_i$, that is,
$\operatorname{clip}_{\sigma_i}(\xi_i,\eta_i)=\plen{A_i(x,b)}-\xi_i-\eta_i$.
No length is approximated. Since $C_\sigma\ge\frac12$, the first
coordinate gives $\xi_i+\eta_i\le2\plen{A_i(x,b)}\le\frac12$.

\emph{Balancing.} Put $\kappa=2-2C_{\sigma_0}=4\sigma_0^2/(1+\sigma_0^2)$,
which is rational with $0<\kappa<1$, and
$\operatorname{clip}_{\sigma_0}(X,X)=-\kappa X$ for $X\ge0$, because
$\sqrt{2+2\gamma_{\sigma_0}}=2C_{\sigma_0}$. Set
\[
 \mu=\frac{\kappa}{4h+4},\qquad S=\sum_{i=1}^h(\xi_i+\eta_i),\qquad
 (X_i,Y_i)=(\mu \xi_i,\mu \eta_i),\qquad X_0=Y_0=\frac{2h-S}{4h+4}.
\]
The pair with index $0$ is one real variable taken twice.
The outputs lie in $[0,1/2]$. By homogeneity of the clip,
\begin{equation}\label{eq:ginc}
 G=\mu\sum_{i=1}^h\bigl(\plen{A_i(x,b)}-\xi_i-\eta_i\bigr)-\kappa X_0
 =\mu\Bigl(\sum_{i=1}^h\plen{A_i(x,b)}-2h\Bigr).
\end{equation}
With $G_0=\mu(T-2h)$ the test $G\le G_0$ is the test of $I$, and
$|G_0|\le\mu(2h+1)<\kappa<2$.

\emph{Normal form.}
Compile the resulting linear constraints using sums, negations,
halves and the constant $1$. Keep the output variables explicit
and include both unit box rows for every real variable directly,
with no rescaling. For the other rows, first clear denominators
and divide by a power of two larger than twice the sum of absolute
coefficients including the constant. Compute each resulting dyadic
term by successive halves and additions of bits times the operand,
then sum. Equations are pairs of inequalities. Thus all continuous
quantities stay in $[-1,1]$ and all tests are in normal form.
Use fresh copies to avoid other coefficients on repeated operands.
A dyadic multiple is computed by scanning its fractional digits
from right to left, adding the appropriate half operand to half the
current value. Thus the compilation uses a linear number of
elementary operations per encoded coefficient. Delete constant true
tests, and map a constant false system to a fixed no-instance.

\emph{Size.} Term $i$ uses $K_i=O(\log(1/\sigma_i))$ rotations, and
the coefficients of the rotations and of \eqref{eq:conecoord} have
bit length $O(1+\operatorname{bit}(\sigma_i))$. The compilation is
linear in the bit length of the coefficients.
\end{proof}

The geometric part checks the tests of the core one at a time, and
reads an approximate solution from an almost feasible placement. The
next estimate turns small residuals into nearby solutions. It is a
statement about normal form systems alone. For bounds
$B,C\in\{0,1\}^q$ let $\Sigma^{B,C}$ be the linear system obtained
from $\Sigma$ by replacing each bit $\beta_j$ with a real variable
$b_j$ and adding the two tests
\begin{equation}\label{eq:bit}
           B_j-b_j\le0,\qquad C_j+b_j-1\le0 .
\end{equation}
If $B_j\ne C_j$ these tests set $b_j=B_j$, and $B_j=C_j=1$ makes
them infeasible. In the construction $B,C$ are supplied by a
permutation of as many ones as zeros, two entries per bit. A feasible
permutation must give one of each per pair, and every assignment of
the bits is realizable in this way.

The dichotomy follows from an error bound for homogeneous systems
with integer coefficients.

\begin{lemma}\label[lemma]{lem:homhoff}
Let $A$ be an integer matrix with $r$ rows and $m$ columns and
entries at most $S$ in absolute value, where $S\ge\max(r,m,1)$. Put
$C=S^{4r+2}$ and $g=C+1+mSC$. If $\varepsilon\ge0$ and every row
satisfies $a_jx\le\varepsilon$, then there is $y$ with $Ay\le0$ and
$\lVert x-y\rVert_\infty\le g^r\varepsilon$.
\end{lemma}

\begin{proof}
We prove more generally: if $J$ is a set of linearly independent rows
with $a_jx=0$ for $j\in J$, and at most $k$ rows lie outside $J$,
then the conclusion holds with $g^k$ in place of $g^r$. If $Ax\le0$ take $y=x$.
Otherwise some row has $a_ix>0$. Then $i\notin J$, and $a_i$ is not
a combination of the rows in $J$, since these vanish at $x$. Let $B$
be the matrix of the rows in $J\cup\{i\}$. The integer matrix $BB^{\top}$
is nonsingular, so its determinant is at least $1$, and by Cramer's
rule $z=B^{\top}(BB^{\top})^{-1}e_i$ has entries at most $C$ in
absolute value. It satisfies $a_iz=1$ and $a_jz=0$ for $j\in J$. Put
$u=x-(a_ix)z$. Then $a_ju=0$ for $j\in J\cup\{i\}$,
$\lVert x-u\rVert_\infty\le C\varepsilon$, and every row satisfies
$a_ju\le\varepsilon+mSC\varepsilon=(g-C)\varepsilon$. Induction with
$J\cup\{i\}$, $k-1$ and $(g-C)\varepsilon$ gives $y$ with
$\lVert u-y\rVert_\infty\le g^{k-1}(g-C)\varepsilon$, hence
$\lVert x-y\rVert_\infty\le g^k\varepsilon$. Starting from $J=\emptyset$
and $k=r$ proves the lemma.
\end{proof}

\begin{lemma}\label[lemma]{lem:coreerr}
Let $\Sigma$ be in normal form and let $s$ be at least ten times
the number of rows and variables of $\Sigma^{B,C}$. Put $M=s^{s^2}$.
For $w=(z,b)\in\R^{n+q}$ let $R(w)$ be the largest positive part of a
residual of a test of $\Sigma^{B,C}$ at $w$, or zero. For every
$B,C\in\{0,1\}^q$, either
\begin{enumerate}[itemsep=1pt]
\item $\Sigma^{B,C}$ is infeasible and every point $w$ has $R(w)\ge1/M$, or
\item $\Sigma^{B,C}$ is feasible and every point $w$ has distance at
most $MR(w)$ in infinity norm to a solution.
\end{enumerate}
\end{lemma}

\begin{proof}
Clear halves, so that every test of $\Sigma^{B,C}$ reads $a\cdot w+c\le0$
with integer $a,c$ of absolute value at most $4$. The residual of a
cleared test is at most twice the original one, hence at most
$\varepsilon=2R(w)$. The box rows and \eqref{eq:bit} give
$\lVert w\rVert_\infty\le1+R(w)$, and every solution has norm at most $1$.
Homogenize: the test becomes $a\cdot w+ct\le0$ in the variables
$(w,t)$, and the point $w$ becomes $(w,1)$. The homogeneous matrix has
$r\le s/10$ rows, at most $s$ columns, and entries at most $4$.
Since there are at least two rows and variables, $s\ge20$, and
\cref{lem:homhoff} with $S=s$ applies with the constant $F=g^r$. As
$g\le3s^{4r+4}\le s^{4r+5}$ and $r(4r+5)\le s^2/10$, we have
$10F\le M$.

Suppose $F\varepsilon\le1/2$. \Cref{lem:homhoff} gives $(y,t)$ with
$a\cdot y+ct\le0$ for every test and with $|t-1|$ and $|w_j-y_j|$ at
most $F\varepsilon$. Then $t\ge1/2$, so $y/t$ is a solution, and
\[
\Bigl|w_j-\frac{y_j}{t}\Bigr|
 \le\frac{|t-1|\,|w_j|+|w_j-y_j|}{t}
 \le2F\varepsilon\,(2+R(w))\le5F\varepsilon=10FR(w)\le MR(w),
\]
using $R(w)\le\varepsilon\le1/2$. Hence if $\Sigma^{B,C}$ is
infeasible, then $F\varepsilon>1/2$ at every point, which is
$R(w)>1/(4F)\ge1/M$. If it is feasible, the points with
$F\varepsilon\le1/2$ are treated above. At the other points
$R(w)>1/(4F)$, and any solution $w^*$ satisfies
$\lVert w-w^*\rVert_\infty\le2+R(w)\le(8F+1)R(w)\le MR(w)$.
\end{proof}

\subsection{Design of the lower reduction}\label{sec:alsplan}

We now reduce the core of \cref{def:core} to the problem with convex pieces.
The reduction follows the template of \cref{sec:template}.
We need three facts about perimeter. The first two give the local
term and the outline functional of step (S3).
\begin{enumerate}[itemsep=2pt]
\item Cut a corner with incoming and outgoing unit directions $a,b$
by moving backwards by $U$ and forwards by $V$ along the two rays.
The perimeter increment is
\begin{equation}\label{eq:clip}
                 \plen{Ua+Vb}-U-V .
\end{equation}
Both lengths may be zero. A further cut with equal distances cancels
the linear terms, up to a constant.
\item A cycle of unit directions in circular order gives a lower bound
on the perimeter even when the selected points are off the hull. More
precisely for a cyclic list $p_i$ in a convex set $C$ and unit vectors
$e_i$ turning clockwise once in that order,
\begin{equation}\label{eq:cal}
  \per C\ \ge\ \sum_i e_i\cdot(p_{i+1}-p_i)
             =\sum_i(e_{i-1}-e_i)\cdot p_i .
\end{equation}
Integrate the support inequality at $p_i$ between the successive
outward normals (the left normals of $e_{i-1},e_i$), clockwise.
The integral of the unit normal is $e_{i-1}-e_i$.
Equality holds on a convex polygon with these edge directions.
In particular, changing the horizontal coordinate of a vertex between
nearly horizontal directions has much less effect than changing
its height.
\item A pair of congruent convex pieces at their minimum perimeter
can leave two triangular pockets. The vector between the pieces
has a tangential freedom to first order. We give the lower pocket
a raised tip chosen so that this freedom has zero total coefficient
in \eqref{eq:cal}.
\end{enumerate}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.89, line join=round, font=\small]
 \begin{scope}
  \filldraw[fill=blue!9] (0,0) rectangle (2.7,-2.7);
  \foreach \x in {.45,.9,1.35,1.8,2.25}{
   \draw[blue!30] (\x,0)--(\x,-2.7) (0,-\x)--(2.7,-\x);}
  \filldraw[fill=orange!24] (0,-2.7)--(0,-4.5)--(2.7,-2.7)--cycle;
  \filldraw[fill=orange!24] (2.7,-2.7)--(2.7,0)--(6.75,0)--cycle;
  \draw[very thick] (0,0)--(0,-4.5)--(6.75,0);
  \draw[thick,blue!70!black] (-.65,0)--(.2,.57)--(1.5,.65)--(2.5,.59)--(2.7,.55)--(7.35,0);
  \node[fill=white,inner sep=2pt] at (1.35,-1.35) {grid};
  \node at (1,-3.16) {lower};
  \node at (4.05,-.73) {right};
  \node[above] at (1.45,.65) {upper chain};
  \node[below left] at (0,-4.5) {};
  \node[left] at (0,0) {$0$};
  \node[below right] at (6.75,0) {$A$};
 \end{scope}
 \begin{scope}[xshift=8cm,yshift=-.45cm]
  \draw[dashed] (0,-1.25)--(2.25,.45)--(5,-.9);
  \draw[thick] (0,-1.25)--(1.2,-.343);
  \draw[very thick,blue!75!black] (1.2,-.343)--(3.45,-.139);
  \draw[thick] (3.45,-.139)--(5,-.9);
  \node at (1.28,.37) {$U$};
  \node at (3.28,.52) {$V$};
  \node at (2.38,-.73) {$Ua+Vb$};
  \begin{scope}[yshift=-3.4cm]
   \filldraw[fill=blue!8] (0,0)--(0,1.15)--(.5,1.15)--(1.2,.45)--(2.5,1.15)--(3.8,.45)--(4.5,1.15)--(5,1.15)--(5,0)--cycle;
   \draw (1.2,0)--(1.2,.45) (2.5,0)--(2.5,1.15) (3.8,0)--(3.8,.45);
   \filldraw[fill=orange!30] (.5,1.15)--(1.2,.45)--(2.5,1.15)--(2.5,1.55)--cycle;
   \filldraw[fill=orange!30] (4.5,1.15)--(3.8,.45)--(2.5,1.15)--(2.5,1.55)--cycle;
   \foreach \x/\z in {.6/1,1.85/2,3.15/3,4.4/4}{\node at (\x,.22) {$t_{\z}$};}
  \end{scope}
 \end{scope}
\end{tikzpicture}
\caption{Upper pocket and a cut, schematically. Left: the two sloped
edges below the grid belong to the same supporting line of the right
copy. Upper right: a cut replaces two lengths by one. Lower right:
the two tip pieces before moving apart, supported by four columns.
Heights and angles are exaggerated.}\label{fig:percuts}
\end{figure}

We reuse the row contacts of \cref{sec:contacts}. Two new difficulties
require different arguments. The binary choices need genuine exchanges
of pieces. Also a very small angular interval needs many bits of
routing information. We give an inverse-polynomial estimate for
recognizing the grid, so that the number of those bits is only
logarithmic in the grid side. The order of parameter choices is
specified at the end of \cref{sec:alsgrid}.

\paragraph{Scales.}
Use an integer $N\equiv1\bmod 12$, $N\ge10^6$, large enough for the
rows and columns below. The large lower bound avoids optimizations
of constants. Write
\[
 p=N^{-1000},\qquad D=p/N^4,\qquad d=D/N^4,\qquad \varepsilon=p^4 .
\]
These are rational. Unit directions on the roof are the rational
directions $e(t)$ of \cref{sec:core}. In particular $\plen{e(t)+e(t')}$ is rational here, by the half-angle
formula. Slopes of these directions are denoted by $s(t)$.

\subsection{Frame and nominal roof}\label{sec:alsframe}

Put $m=12/5$ and $A=N+N/m$. Use two copies of the rectangle
$[-w,0]\times[-10w,0]$ with the upper-left and lower-left corners
removed by lines of absolute slope $m$, each cut having horizontal
extent $A$. Call this hexagon $K$. Put the other copy at $(w,0)$.
Here $w$ will be between $7N$ and $12N$. The sides have rational
lengths as $\sqrt{1+m^2}=13/5$. Write $B_{\rm frame}$ for the hull of the two
copies and $P_0=\per K+2w$ for its perimeter. The upper pocket is
\[
       0\le x\le A,\qquad m(x-A)\le y\le0 .
\]
The lower one is its reflection across the horizontal midline.
In either pocket use local coordinates with the positive vertical
axis pointing outwards, and height zero on the horizontal rim.

Tile the upper pocket by the grid $[0,N]\times[-N,0]$ and two fillers
\[
 \conv\{(0,-mA),(0,-N),(N,-N)\},\qquad
 \conv\{(N,-N),(N,0),(A,0)\}.
\]
We call these the lower and right fillers, respectively.
The nominal upper chain starts at $(-w+A,0)$, has posts at
abscissae $1/2,N-1/2$, one corner between them per block of twelve
columns, then a corner on the right filler at $N$, and ends at
$(w,0)$. More precisely block $j$ starts at column $12j+1$,
$0\le j<(N-1)/12$. Its corner abscissa is either $12j+6.5$
(a vertical test or an unused block) or the top grid seam after
column $12j+6$ (a cut). These seam abscissae, fixed below independently
of all signals, are within $N^{-4}$ of the indicated integers.

Use first direction $e(21p/80)$, last direction $e(-p/4)$ and
direction $e(-p/8)$ from the last post to the right filler. Between
the posts start at parameter $0$ and decrease the parameter at each
corner by $d/4$ for a cut and $D/4$ for any other block. These
angles decrease, with total interior change at most $2ND$.
Each cut turns by between $d/2$ and $2d$, each ordinary block by
between $D/2$ and $2D$. The three remaining turns at the posts and
right filler are each between $p/3$ and $2p$.
Write $a_0=s(21p/80)$ and $b_0=-s(-p/4)$. Let $J$ be the signed
rise between the first post and the right filler. Close the chain by
solving
\[
      a_0(w-A+1/2)+J=b_0(w-N).
\]
Here $|J|\le p$ and $a_0/p=1.05+O(p^2)$, $b_0/p=1+O(p^2)$.
Consequently $7N<w<12N$, and all internal heights are positive
and at most $20Np$. Raise the right filler's vertex at $N$ to its
assigned height. Its edge to $(A,0)$ stays below the chain.

In the bottom pocket use just one filler, the entire triangle with
one extra vertex on its outward side. This vertex is the intersection
of the two rays from the same endpoints with slopes $a_0,-b_0$ in
local coordinates. Its abscissa is
$(a_0 A-(a_0-b_0)w)/(a_0+b_0)=(b_0N+a_0/2+J)/(a_0+b_0)$,
strictly between $0$ and $A$. The resulting quadrilateral is convex.
All unmodified rim points of either copy are below the corresponding
chain. Call the perimeter obtained by replacing the two horizontal
edges of $B_{\rm frame}$ by these two chains $P_*$. The chains join the remaining
boundary convexly. Since every prescribed direction is rational,
$P_*$ is rational and
\begin{equation}\label{eq:smallper}
              0<P_*-P_0< 500 N p^2 .
\end{equation}
Indeed a horizontal span $h$ at slope of magnitude at most $2p$
costs at most $2hp^2$ extra.

\subsection{The cuts and the target perimeter}\label{sec:alslinear}

Let an instance of the core with $h+1$ pairs be given. Use one cut
per pair, as the first $h+1$ blocks of the roof, in the order
$j=0,\ldots,h$. Cut $j$ turns from $e(-jd/4)$ to $e(-(j+1)d/4)$, so by
the tangent difference formula its angle parameter is
\begin{equation}\label{eq:roofsched}
 \sigma_j(N)=\frac{d/4}{1+j(j+1)d^2/16}\in(0,1/10] .
\end{equation}
The construction applies to the core with these parameters. Its
tests, outputs and bits are used as they are, and $G_0$ is the
threshold of the core. Let $M$ be the constant of
\cref{lem:coreerr} for this system.

\paragraph{Attenuation.}
Choose a dyadic $\rho=2^{-k}$ with $k\ge1$ minimal such that
$\rho M\le d^2/N^4$. For each output use $k$ new halving equations
to obtain a signal representing $\rho$ times that output. The two
resulting signals per cut are denoted by $u,v$. The budget is
\begin{equation}\label{eq:realbudget}
                       L=P_*+8\varepsilon\rho G_0 .
\end{equation}
All signals are represented physically by $\varepsilon$ times their
value. Errors in the halving equations are treated separately from
errors in the tests of the core. In particular their number will not amplify an error
at the last gate.

\subsection{The grid and its outputs}\label{sec:alsgrid}

Use $N$ rows and $N$ columns. Each signal has two consecutive
rows carrying opposite horizontal translations as in
\cref{sec:contacts}, with at least one zero row between pairs
and at least two zero rows at each extreme. Use the side anchors
of that construction with $1/a$ distinct integers starting at
$100$ (so $a\le 1/100$). The walls are now the edge of $K$ at
$x=0$ and the left edge of the right filler. The floor is the
horizontal edge of the lower filler. In the flat template their
coordinates are exactly the sides of the grid. The paired rows
receive side clearance $p$ as before. Use only the rightward steps
\eqref{eq:step}. We specify the flat template and the changes to
it below.

\paragraph{Seams.}
Start the lowest row with widths
$1+(2j-N-1)N^{-7}$ for $j=1,\ldots,N$. Their sum is $N$.
Start the far left column with unit heights. At each junction take
a distinct horizontal run
\[
       l_{ij}= N^{-12}+((i-1)N+j)N^{-15}
\]
and use \eqref{eq:stagger} to propagate the seams from bottom to
top and from left to right. In particular the abscissae are
independent of all slopes. The two opposite corners of each
overlapping pair are truncated as in \cref{sec:tileproof}. Use
$\lambda=4$ at all undesignated junctions and recess both sides of
each such diagonal by $p$ in vertical intercept in the output.
Below we specify the other $\lambda$'s. They lie in $[1/5,4]$.
For the template only, set the roof slopes to zero in these
coefficients, keeping the routing and number of rows fixed.
The sign choices for steps do not change. In the nominal grid the
bottom widths deviate from one by at most $N^{-6}$, and each
vertical line shifts left by at most $2N^{-11}$ from bottom to
top. This proves the abscissa bound used in setting the roof.

\paragraph{Linear tests and plugs.}
Use a separate ordinary block per inequality. The vertical path
for a test with $\ell$ terms starts $\ell$ columns before the
center column, as in \cref{sec:contacts}. Its initial floor bound
is $\varepsilon$ times the constant term. Intermediate columns
start at $-10^4\varepsilon$, and the center column at zero.
Center a tip at the specified roof point on that column.
An unused block and each post have a zero floor bound and no
incoming step. Remaining unconstrained columns start at zero.
For a bound $h_j$ move the bottom edge up from the floor by
$-h_j$, as in the area reduction. The two sides of a vertical tip
join the prescribed point to the ends of the top of the cell at
height zero. In the flat template the upper edges are flat and all
floor bounds vanish.

For \eqref{eq:bit} the starting column is immediately to the left
of the center. At its bottom right corner cut off a right triangle
with horizontal leg $1/20$, vertical leg $1/2$, and hypotenuse of
slope $10$. Use those triangles as separate plugs. In the output, half have
vertical leg $1/2+\varepsilon$ with the same slope. Cut the slots before adjusting
the floor bounds. For the second test of each pair move both lower
supporting lines of its starting cell (the horizontal line and
the cut) up by $\varepsilon$ for the constant $-1$.
A plug rests on the floor with its vertical side against the next
bottom cell, whose floor bound is zero. A tall plug thus adds
$\varepsilon$ to the starting bound. In the intended position the
starting cell may move by the resulting bound, including
$-\varepsilon$ in the second slot with a short plug.

\paragraph{Cut blocks.}
Let $j$ be the index of the central seam of such a block.
Insert two triangles on the top boundary of the flat grid. The
left one occupies columns $j-1,j$ and the right one $j+1,j+2$.
Their horizontal bases meet at the central seam. The downward
apices lie on the intervening seams after columns $j-1$ and $j+1$.
The two sides running from the apices to the central seam have
absolute slopes $g_-,g_+\in(0.09,0.10)$, respectively. The two
outer sides have absolute slopes $f_-,f_+\in(0.34,0.35)$.
Use distinct equally spaced multiples of $N^{-4}$ in each interval,
separated by at least $N^{-3}$. These data determine the triangles, since
the inner horizontal runs are prescribed and the heights determine
the outer runs. Cut the triangles from the cells and use them as
separate pieces. The outer runs are less than $1/3$. In the
output give each triangle the same extra upper vertex on the
central seam, at the prescribed corner height, keeping the
original vertices. The two new vertical edges coincide in the
unmoved drawing. The pieces are convex quadrilaterals.
Each supporting cell has only one additional truncation. At the central seam the two supporting
cells meet along a vertical edge.

Let $a,b$ now denote the incoming and outgoing roof unit vectors
at this cut. The desired displacements in units of $\varepsilon$
are $(x_L,y_L)=-8ua$ and $(x_R,y_R)=8vb$. In columns
$j-1,j,j+1,j+2$ respectively we want the four vertical signals
\begin{equation}\label{eq:fourvals}
 t_1=y_L+f_-x_L,\quad t_2=y_L-g_-x_L,\quad
 t_3=y_R+g_+x_R,\quad t_4=y_R-f_+x_R .
\end{equation}
They force the minimum of each two-sided support as in
\eqref{eq:support}. To supply all four on one path, allocate a
fresh signal $z$ between the row pairs for $u$ and $v$, and
include the two ordinary tests for
\begin{equation}\label{eq:join}
                         z=t_3-t_2 .
\end{equation}
These tests are outside the core. There are no dependency cycles
in the intended placement. Each term uses its own halving chains,
so the last signals $u,v$ are distinct even for the balance cut.

Start in column $j-2$ at zero. Enter the four columns by successive
steps adding $t_1,t_2-t_1,z,t_4-t_3$, leaving a vertical continuation
at each destination. Their initial bounds are $-10^4\varepsilon$.
The first coefficient on $u$ is negative and the next positive,
so use the first two boundaries of the same pair. The $z$ step has
coefficient one, and the last coefficient on $v$ is negative.
In the flat template the four slopes in magnitude are
$8f_-,4(f_-+g_-),1/2,8(f_++g_+)$.
The two tests for \eqref{eq:join} use coefficients of magnitude
$1,8g_-,8g_+$ in the template. These and the ordinary coefficients
give the slope bounds above. For the actual roof all these step
slopes differ from their template values by at most $100p$.

\paragraph{Size and order of construction.}
First reserve the cut blocks. All other blocks have the same nominal
corner whether used or not. The horizontal runs fix all roof
abscissae. Thus the roof directions, $M$, $k$ and the extra tests can
be computed in this order, before the vertical seams are integrated in
height. The number of rows and blocks needed is polynomial in the size
$s$ of the core instance and in $\log M$, and $\log M$ is polynomial
in $s$. No height obtained by summing over the whole roof is used
before this point. Exact sums for the actual coordinates, width $w$
and budget have polynomial bit length. Hence there is a polynomial
$N_0$ such that the layout fits whenever $N\ge N_0(s)$.
All polygons have at most six vertices. An interior cell has at
most two diagonal cuts. A boundary cell has at most one such cut
and at most one additional corner cut or tip.

\paragraph{Completeness.}
Use the supplied bits of a solution to distribute the plugs. Set
the row translations and side anchors as in \cref{sec:contacts},
and propagate each path by taking the maximum of the straight
and diagonal lower bounds. The intermediate floor bounds are
inactive since the partial sums have magnitude below
$10^4\varepsilon$. Each test tip has zero lift. Translate the
two cut pieces as prescribed. This separates the two inner
vertical sides even when both translations vanish. It also
separates each from the opposite supporting cell across the seam.
Their own support inequalities hold by \eqref{eq:fourvals}.
All axis contacts, anchor contacts, plugs and active diagonals
have their designated separating lines. At the recessed sides
and diagonals the clearance $p$ exceeds the travel, which is below
$10^5 N\varepsilon$. At the point of the template where two cut
pieces and two supports meet, the vertical separations just checked
handle the extra contacts. Elsewhere the grid junctions have
three incident cells sharing edges pairwise. The plugs have
only the stated floor, side and sloped contacts. The grid corner
contacts with the fillers separate on the horizontal or vertical
sides of the grid. At the bottom right corner the cell also touches
the second copy at one point. Its bottom and right sides stay at
$-N$ and $N$, so it stays above the bevel of that copy. All disjoint template pairs remain disjoint
by the size estimates in the next subsection.

The intended chain is the nominal roof with the indicated corners
cut off. Every original segment has horizontal span at least
$1/2$, so the cuts cannot interfere. The new segments have directions
in their assigned cones, or vanish. All other grid vertices are
below the chain by the positive height margin (at least $p$ over
the grid for large $N$), apart from the specified chain vertices.
The lower boundary is unchanged. Hence the perimeter is exactly
$P_*+8\varepsilon\rho G$ by \eqref{eq:clip}. This proves completeness.

\subsection{Forcing the grid with a perimeter budget}\label{sec:alsregister}

\begin{lemma}\label[lemma]{lem:perlock}
In every budget-feasible placement, after a common translation and
interchange of the two copies if necessary, $K$ is fixed and its
other copy is translated by $(w+\Delta_x,\Delta_y)$ with $\Delta_x\ge0$.
Every remaining piece is within $N^{-30}$ in translation of the
displayed position, allowing a permutation of the plugs.
All intended edge inequalities, including those on the two sides
of a cut piece and at a plug, are necessary in this neighborhood.
\end{lemma}

\begin{proof}
We give quantitative details to avoid using a precision bound that
depends exponentially on the grid side.

\paragraph{From perimeter to small gaps.}
The width of $K$ is $w$ horizontally. The widths at the normals
of its other sides exceed $2w$, since it contains a rectangle
of height $10w-2mA$ across its entire width and the slant normals
have vertical component $5/13$. By \cref{lem:two-translates} and
\eqref{eq:smallper}, the distance between the copies' reference
points is at most $w+300Np^2$. A separating edge normal therefore
has to be horizontal. This gives $\Delta_x\ge0$ and
$\Delta_x+|\Delta_y|<200Np$. The hull of the two copies is within $200Np$
in Hausdorff distance of $B_{\rm frame}$.

The full hull is within $N^{-950}$ of $B_{\rm frame}$. Indeed if a point
extends beyond the hull of the two copies by distance $h'$, it
increases the support function by $h'$ in the direction from a
nearest point. The increase is Lipschitz on the circle with
constant at most $10^4 N$ by the diameter bound. Its integral is
at least $(h')^2/(4\cdot10^4 N)$. Compare with $500Np^2$.

Replace the placed pieces by their flat templates at the same
displacements. All individual vertex errors are below $N^{-940}$,
allowing extra vertices on old edges. This follows from the
$100p$ slope changes, the seam recurrences, the roof height bound
and the side recesses. All template intersections used in cutting corners
have inverse sine below $10^4N$. At the new upper tips the vertices
are specified directly, including the extra vertex which merges
with a flat-template endpoint. Each nonframe template contains
a disk of radius $N^{-5}$ (use the displayed legs, or the central
square of a truncated cell). Shrinking it about such a center by
a factor $1-N^{-850}$ gives a subset of the placed piece at distance
at least $N^{-860}$ from its boundary. In particular these shrunken
pieces have disjoint interiors and lie in the two reference pockets:
a ball of this radius lies in the $N^{-950}$ enlargement of $B_{\rm frame}$
and the frame copies differ from the reference copies by less
than $N^{-950}$. Equivalently one may use the support inequalities
for the containing hull and the erosion of each placed piece.
By connectedness each shrunken piece lies in one pocket.
For the next argument compare the two pockets in the original
global coordinates. The bottom triangular template cannot go in the upper pocket.
At full size it has horizontal span $A$ with a horizontal base at
its lowest height, while the upper pocket has span $A$ only on its
top line. More quantitatively, a horizontal segment of length
$(1-N^{-850})A$ would have to be within $mAN^{-850}$ of the top,
leaving no room for the triangle above it. In the bottom pocket
its translation is within $N^{-830}$ of the reference position
by the two coordinate spans. Its remaining area there is less
than $N^{-820}$, so all other pieces are in the upper pocket.
In both pockets the total uncovered area is below $N^{-820}$
since the unshrunk areas sum to the two pocket areas.

\paragraph{Matching the sloping edges.}
Here are useful details of the small-gap argument. In the shrunken
packing every edge, apart from a subset of length below $N^{-300}$,
faces a parallel opposite edge within $N^{-390}$, including the
boundary of the pocket as a possible mate with exterior on the
occupied side. The same holds starting from the pocket boundary.
Indeed take the outward strip of thickness $N^{-400}$ over the
edge (inward for a pocket edge). The set of base points whose normal
segment meets no obstacle has length at most $N^{-420}$ by area.
There are fewer than $100N^2$ edges. Every nonparallel segment
accounts for projected length at most $2N^{-400}/|\sin\theta|$
inside the strip, where $\theta$ is the angle with the original
edge. Distinct unoriented template edge directions have sine separation
at least $N^{-15}$. To see this choose all $f_\pm,g_\pm$ at grid
multiples of $N^{-4}$ with the indicated spacing. Apart from verticals
the slope list consists of signed integers of size $O(N)$,
fixed fractions, these four types of parameters and
their listed linear combinations, all with common denominator
dividing $100N^4$. Parallel first hits have the opposite facing
except at finitely many endpoints. This proves the estimate.

Only the two upper filler hypotenuses have the required slope
and facing to cover the upper pocket hypotenuse. Their lengths
sum to its length before shrinking. Hence one starts at each end,
with their far ends meeting, to within $N^{-280}$.
Indeed their projections cover the full interval up to $N^{-300}$
in length and their total length is no larger. This gives either
the displayed order or its reversal. In either case the remaining
rectangle, up to boundary errors below $N^{-270}$, has width and
height $(N,N)$ or $(N/m,mN)$ respectively.

Each side anchor and each upper triangle has just one possible
mate per sloping side. The slopes are reserved for this purpose:
the unsigned slope ranges of the two support sides are
$(.09,.10),(.34,.35)$, those of the ordinary steps come from
$1/4,1/2,1,2$, and the additional steps come from
$8f_-,4(f_-+g_-),8(f_++g_+),8g_\pm,4g_\pm$.
No latter value is in either reserved interval. The anchors have
distinct absolute slopes at least $100$. The plugs use positive
slope $10$. Since matched sides have equal length, a unique pair
has endpoints agreeing within $N^{-280}$.

For the plugs we must also exclude a match split between slots.
Group all slope-$10$ edges by sorting their signed normal offsets
in a common direction and breaking at gaps larger than $N^{-385}$.
Each group has offset span below $N^{-380}$, and all the matches
from the strip estimate stay within the group. Project its edges
onto their common direction. The resulting intervals have identical
length $l$ since we are using shrunken flat templates.
Within either facing, two intervals overlap in length less than
$N^{-330}$. Otherwise, at the midpoint of the overlap both pieces
extend inwards along the normal by at least $N^{-345}$. Indeed,
take the triangle from the edge to the center of the inscribed
disk used for shrinking. A section at depth $N^{-345}$ retracts
at each end by at most $O(N)N^{-345}/(N^{-5}/2)$.
The two interiors would intersect.

It follows that the two interval counting functions differ in
$L^1$ norm by less than $N^{-292}$. The uncovered lengths contribute
at most $100N^2 N^{-300}$ and the pairwise overlaps within each
facing contribute at most $(100N^2)^2 N^{-330}$. In particular the
counts agree, since their difference times $l$ is smaller in
absolute value than $l$. Match the intervals by sorted starts.
If the $k$th starts satisfy $a_k<b_k$, the first list has total
length to the left of $b_k$, counted with multiplicity, at least
$(k-1)l-N^{-320}+\min(l,b_k-a_k)$, by the same overlap estimate.
The second has at most $(k-1)l$. Integrating the counting functions
and interchanging the lists if needed gives $|a_k-b_k|<N^{-290}$.
This recovers the slots up to permutation with endpoint error
below $N^{-280}$.

Undo these cuts, keeping the cell translations. This restores the
rectangles with staggered corners up to $N^{-250}$ errors. To spell
out this use of approximate gluing, the cells incident to each cut
are within $N^{-270}$ of the displacement of its matching piece.
In reconstructing one group, put them at that common displacement.
Each undoing then gives the exact local union, which can be
repartitioned along the old axial seam. Different cuts under
discussion use disjoint groups of cells. Moving from shrunken
to full size and aligning a group moves any constituent by less
than $N^{-260}$ in Hausdorff distance. The sum of the areas of
all symmetric differences is below $N^{-240}$ by the perimeter
bounds. Thus the area missed, the area outside the remaining
rectangle, and the integral of the excess covering multiplicity
are each below $N^{-230}$. The matched cells still have their
original staggered corner cuts.

\paragraph{Recovering the grid positions.}
The width of each underlying cell rectangle differs from $1$ by
at most $2N^{-6}$ and the height by at most $N^{-5}$.
For rescanning the rectangle we use horizontal and vertical lines
avoiding $10N^{-12}$-neighborhoods of all parallel cell sides.
The total excluded transverse length is less than $N^{-8}$.
By integration, outside a further set of transverse length
$N^{-100}$ the total one-dimensional covering error is below
$N^{-100}$. Every intersected cell on such a line is cut in a
full width or height. These statements apply also on lines chosen
through a prescribed middle third of a cell: a cell cannot project
outside the target rectangle by more than $N^{-4}$, since it
contains its rectangle inset by $10N^{-12}$.
Consequently a horizontal scan gives a total length within $N^{-3}$
of an integer. This excludes the reversal, because $N/m=5N/12$
is at distance $5/12$ from the nearest integer. On the square,
scanning through the middle third of any cell in each direction
places its lower left corner within $N^{-3}$ of an integer position.
Indeed the intervals encountered are ordered with total gaps,
overlaps and overshoots below $N^{-100}$, and all lengths are
within $N^{-5}$ of one. The positions are distinct by the overlap
bound and hence give a bijection to the $N^2$ slots.

At this point every northeast truncation can match only the
southwest truncation of the cell one unit up and right. In fact
both endpoints are within $3N^{-3}$ of their corresponding integer
corner and the two possible facings are prescribed. The sloping
edge estimate on the original shrunken pieces applies, since the
gluing translations were below $N^{-260}$. For these diagonals
the other facing cannot come from a special cut or a filler by
the slope list. The two horizontal runs therefore agree to
within $N^{-200}$, identifying the junction by its distinct run.
The $(N-1)^2$ original diagonal links thus realize all $(N-1)^2$
available links. Each complete southwest-to-northeast chain
occupies a chain of the same length, in order. On a square the only
remaining possibility is to exchange the two chains of a common
length less than $N$.

Every such exchange replaces one bottom-row cell from column
$j>1$ by a first-column cell. The former has width larger by at
least $2N^{-7}-4N^{-11}$ by the prescribed lowest widths and
the total stagger of any seam. No exchange increases the bottom
row sum. A good horizontal scan through the middle third of that
row has sum within $N^{-100}$ of $N$, ruling out any exchange.
All cells are now identified. Accumulating their exact widths
on a good line in each row and heights in each column recovers
the original coordinates within $N^{-90}$. The same holds to
within $N^{-80}$ before gluing, including all matched triangles.

Finally all used template contacts have shared lengths at least
$N^{-16}$. At their midpoints all other bounding lines of the
two incident pieces have slack in distance at least $N^{-25}$
by the stated lengths and angles (combine collinear sides).
At a split top edge use the limiting upper half-plane. Thus the
local half-plane argument of \cref{lem:settings} applies. For
clarity, at the new central seam the short vertical contact between
the two \emph{raised} vertices is not used as a necessary inequality.
Only the two lower sloping sides of each cut piece are used.
For the separation of nonincident pieces in completeness, all
nonframe template coordinates in a pocket can be taken with
individual denominators below $N^{30}$. Indeed the vertical
offsets sum multiples of $1/(100N^{19})$, and cutting an anchor
or an upper triangle adds at most a further factor $100N^5$.
A positive separating projection gap on an edge normal is then
at least $N^{-150}$ by clearing denominators at the two extremal
vertices and the listed slopes. For frame contacts the local
pocket sides themselves have rational data of constant denominator.
This also verifies the separation margin used in completeness.
\end{proof}

\subsection{Soundness of the perimeter reduction}\label{sec:alsbound}

This subsection proves the inequality of the accounting step (S4) of
\cref{sec:template} and applies case (B) of \cref{lem:template}.

Fix an arbitrary placement within the budget and apply
\cref{lem:perlock}. Work relative to the indicated coordinates.
For the top grid measure vertical translations after subtracting
$\Delta_y-m\Delta_x$. For the bottom filler, in outward coordinates, subtract
$-\Delta_y-m\Delta_x$. These are the shifts of the two sloping supporting
lines at fixed abscissa.

\paragraph{Errors at the outputs.}
The lower filler in the top pocket has nonnegative horizontal
translation by its contact with the left copy. Hence its adjusted
vertical translation is nonnegative by its sloping contact with
the right copy. Write $r$ for the horizontal translation of the
right filler. The unpaired rows give $r\ge0$ and their horizontal
displacements lie in $[0,r]$. The right filler's adjusted lift
is at least $mr$. The bottom filler has horizontal translation
$r_b\ge0$ and adjusted lift at least $mr_b$ by the same two contacts.

Let $Z$ be the sum of the adjusted lifts of the first and last
posts, both nonnegative, and put $E=r+Z$. The vertical displacements
in the two outer columns, in adjusted coordinates, lie between
$0$ and $Z$. Read each signal $u$ as the first horizontal
translation of its lower row divided by $\varepsilon$.
By the anchor calculation of \cref{sec:pay} every displacement
in that pair differs from the intended $\pm\varepsilon u$
by at most $5E$. The common vertical adjustment cancels in the
anchor sum. For a plug, its horizontal translation is at most
$r$ by the neighboring cell, and its adjusted lift is nonnegative.
The line of slope $10$ thus supplies the intended starting
bound with loss at most $10r$.

Let $R$ denote the maximum positive residual of the system
$\Sigma^{B,C}$ of \cref{lem:coreerr} at these read values, with
$B,C$ supplied by the actual plugs.
Let $S'$ be the maximum absolute residual among the new halving
and joining equations. Empty maxima of violations are zero.
By \eqref{eq:step}, each path loses at most
$10r+4\cdot 4\cdot10E\le 200E$. Its ordinary test tip therefore
has adjusted lift at least $\varepsilon$ times the positive part
of the test residual minus $200E$, using also the zero bound in
the final column. This holds for both signs of an equation.
Unused tips have nonnegative adjusted lift.

In a cut, compare with the four intended support values
\eqref{eq:fourvals} at the read $u,v$. The last two may additionally
lose $\varepsilon S'$ by \eqref{eq:join}. Thus if $(x,y)$ is
the displacement of either cut piece in adjusted coordinates,
and $(x_*,y_*)$ denotes the displacement from the read signals
including the factor $\varepsilon$, its two support inequalities give
\begin{equation}\label{eq:perV}
     y\ge y_*+.09|x-x_*|-300E-\varepsilon S'.
\end{equation}
Here the horizontal errors of the supporting cells are at most $r$.
This estimate is valid even when the read cut lengths are negative.

\paragraph{A lower bound using fixed directions.}
At each cut choose a unit direction $c$ anywhere in the closed
arc from $a$ to $b$ and insert it between them in the list of
nominal directions. In \eqref{eq:cal} use the actual cut tips in
their labeled order, including both even if they coincide.
The contribution of their intended translations is
$8\varepsilon$ times
\[
       (c\cdot a-1)u+(c\cdot b-1)v .
\]
Let $F_c$ denote the sum of these forms over all cuts, with
independent choices of $c$. All coefficients have magnitude at
most $2d^2$. For nonnegative arguments the maximum over these
choices is precisely the sum in \eqref{eq:clip}, as in \eqref{eq:clipmax}: choose the
direction of $ua+vb$, using either endpoint for a zero vector.

For the upper and reflected lower chains a coefficient
$w=e_{\rm in}-e_{\rm out}$ at an internal point satisfies
$w_y\ge0$ and $|w_x|\le 3p w_y$ in the respective local
coordinates. This follows by the mean value theorem on the small
arc. Hence in \eqref{eq:perV} the loss from horizontal motion
is covered by the absolute-value term even if one of the weights
vanishes. The total vertical weight of the two cut points is at
most $2d$. At ordinary tests the weight is between $D/3$ and $2D$.
At the two outer posts and right filler it is between $p/4$ and
$3p$. The bottom filler contributes nonnegatively after adjustment
since $m>3p$.

We give the frame accounting explicitly. Translate the right
endpoints of both nominal chains by $(\Delta_x,\pm \Delta_y)$ in their
respective coordinates. The remaining right side of the frame
moves rigidly and contributes no change to the sum of directed
edge projections. On either chain the internal vertical weights
sum to $e_{{\rm first},y}-e_{{\rm last},y}$. After restoring
the common adjustment, the coefficient on $\pm \Delta_y$ is therefore
$e_{{\rm first},y}$ including the last endpoint. These two
terms cancel. The horizontal endpoint contributions are at least
$1.9\Delta_x$ together, whereas the two adjustments $-m\Delta_x$
cost at most $6mp\Delta_x$. This leaves at least $\Delta_x$.
The post and right filler terms retain at least
$p(Z+mr)/4-27p^2 r$, including their horizontal changes.
Summing now gives, for every choice of $c$,
\begin{equation}\label{eq:perbound}
 \per(\text{hull}) \ge P_*+\Delta_x+\frac p{10}E+
       \frac{\varepsilon D}{10}(R+S')+8\varepsilon F_c .
\end{equation}
Indeed the losses from the ordinary and cut tips involving $E$
sum to at most $2000ND E$. The positive test terms include
$\varepsilon D\max(R,S')/3$, and the remaining loss is at most
$2Nd\varepsilon S'$. These inequalities use $D=p/N^4$ and
$d=D/N^4$. The calculation requires neither that the selected
points be on the boundary nor that the actual chain be concave.

\paragraph{Exactness.}
We apply case (B) of \cref{lem:template}. The bits range over the
pairs $(B,C)$ realized by permutations of the plugs, and in a placement
they are those supplied by the actual plugs; $z$ in the abstract lemma
is the entire read vector $(z_{\rm real},b)$, including the real
representatives $b$ of the bits. The function $G$ ignores these
extra coordinates. The error $\mathcal D$ of \cref{lem:template} is $S'$ (so $\mathcal P=S'+R$), and
$\hat G=\max_cF_c/\rho$. For such bits a feasible point has $b=B$:
if some $B_j=C_j=0$ then another position has $B_k=C_k=1$, and
\eqref{eq:bit} is infeasible there. So a solution of the core in the
sense of \cref{lem:template} is a solution of \cref{def:core}. The term
$\Delta_x$ of \eqref{eq:perbound} is nonnegative by \cref{lem:perlock}
and the term $\frac p{10}E$ by the
errors at the outputs; we drop both. With the budget \eqref{eq:realbudget}, \eqref{eq:perbound} gives
the first inequality of case (B) with
\[
  \kappa_P=\frac{\varepsilon D}{10},\qquad\kappa_G=8\varepsilon\rho .
\]
Every core output satisfies $\abs{X_j-X_j^+}\le R$ by the test
$-X_j\le0$. Summing the geometric series of halving errors, every
read cut input $u$ differs from $\rho X_j$ by at most $2S'$, hence
from $\rho X_j^+$ by at most $2S'+\rho R$, and likewise for $v$. For
nonnegative arguments $\max_cF_c$ is the sum of clips, so
$\max_cF_c(\rho X^+,\rho Y^+)=\rho G(z)$ by homogeneity. Each $F_c$ is
linear with coefficients of magnitude at most $2d^2$ in at most $2N$
inputs (there are at most $(N-1)/12$ blocks, hence fewer than $N$
cuts), and a maximum of functions that each change by at most
$\delta$ changes by at most $\delta$. Hence
\[
  \abs{\hat G-G(z)}\le\frac{4Nd^2(2S'+\rho R)}{\rho}
  \le K_1(S'+R),\qquad K_1=\frac{8Nd^2}\rho .
\]
Since $\bigl|\lVert Xa+Yb\rVert-\lVert X'a+Y'b\rVert\bigr|\le
\abs{X-X'}+\abs{Y-Y'}$ for unit vectors $a,b$, and the positive part is
$1$-Lipschitz, each clip of positive parts is $4$-Lipschitz in infinity
norm, and $G$ satisfies the condition of case (B) with $K_2=4N$ and
$G(0)=0$. By \eqref{eq:bit}, $b_j-1\le C_j+b_j-1\le R$ and
$-b_j\le B_j-b_j\le R$, so together with the box tests
$\lVert z\rVert_\infty\le1+R$. The dichotomy for the linear tests is
\cref{lem:coreerr}.
Finally $\kappa_P\ge2\kappa_G K_1$ reads $D\ge1280Nd^2$, which holds
since $d=D/N^4$, and
\[
  4\kappa_G M(2K_2+\abs{G_0})\le32\varepsilon\rho M(8N+2)
  \le\frac{320\varepsilon d^2}{N^3}<\kappa_P
\]
by $\rho M\le d^2/N^4$ and $\abs{G_0}\le2$. By \cref{lem:template}
every placement within the budget yields a solution of the core, and
with the completeness shown in \cref{sec:alsgrid} the core has a
solution if and only if some placement is within the budget.

\paragraph{Composition.}
Given an instance $I$ of \ALS{}, the core instance of
\cref{lem:core} with the parameters \eqref{eq:roofsched} has size
at most $s(N)=c(|I|+1)^c\log N$ for a constant $c$. Let $N$ be the
least integer with $N\equiv1\bmod12$, $N\ge10^6$ and
$N\ge N_0(s(N))$. It exists and has $O(\log|I|)$ bits, since $N_0(s(N))$
grows polylogarithmically in $N$. With this $N$, \cref{lem:core}
and the construction above give the reduction from \ALS{}.
Together with completeness and the upper reduction this proves
\cref{thm:als}.
\hfill$\square$

\subsection{Completeness via complex basis pursuit}
\label{sec:class}

Write $\CBP$ for the exact threshold version of complex basis
pursuit \cite{YangZhangXie2012-complex}. Given a matrix $A$ and
a vector $b$ over the Gaussian rationals $\Q(\mathrm i)$ and a
rational threshold $T$, decide whether
\[
             \exists z\in\mathbb C^s\qquad
             Az=b,\qquad \sum_{j=1}^s|z_j|\le T .
\]
All input rationals are given as binary numerators and denominators. There is no promise of a gap at $T$.

For the proof, write $\mathcal L_2$ for a continuous version of
\ALS{}. Given a rational polytope $Q\subseteq[-1,1]^{2s}$ by
inequalities including the box and a rational threshold $T$,
decide whether some $x\in Q$ satisfies
\[
            f(x):=\sum_{j=1}^s\sqrt{x_{2j-1}^2+x_{2j}^2}\le T .
\]

\begin{corollary}\label[corollary]{cor:alsclass}
Both translational perimeter problems are complete for
$\RmNP{\CBP}$ under deterministic polynomial-time many-one reductions.
\end{corollary}

\begin{proof}
\emph{From complex equations to a polytope.}
A negative threshold gives a fixed no instance. Otherwise set
$D_0=\max\{1,T\}$. Write $z_j/D_0=x_{2j-1}+\mathrm i x_{2j}$,
split $A(z/D_0)=b/D_0$ into real and imaginary parts and use
threshold $T/D_0$. Since $|z_j|\le T$ in every solution, imposing
the box on $x$ loses no solutions.

\emph{Removing the inequalities in the reverse direction.}
Test emptiness of $Q$ by rational linear programming and return a
fixed no instance if it is empty. Write $Q=\{x:Gx\le h\}$ with
integer data after clearing denominators by positive row factors.
Let $n=2s$, set $K=\max(\{1\}\cup\{|G_{ij}|\}_{i,j})$ and put
$M=n!K^n$. We show that for $f_*=\min_Q f$ and every $x\in\R^n$,
\begin{equation}\label{eq:cbppenalty}
       f(x)+M\sum_i (G_i x-h_i)_+\ \ge\ f_* ,
       \qquad r_+=\max\{r,0\}.
\end{equation}
Indeed $f(x)=\max_{v\in D}v^\top x$ for the product $D$ of $s$
closed unit disks. By minimax \cite{Sion1958-minimax} on $Q\times D$
there is a $v\in D$ with $\min_Q v^\top x=f_*$. Linear programming
duality gives an optimal basic solution
\[
       \lambda\ge0,\qquad G^\top\lambda=-v,\qquad -h^\top\lambda=f_* .
\]
Its positive entries correspond to independent rows of $G$.
Solve for them using a nonsingular square minor. The denominator
determinant has magnitude at least one, and each numerator has
magnitude at most $M$ by expansion, since $|v_j|\le1$.
Thus $f(x)\ge v^\top x=f_*-\lambda^\top(Gx-h)$ gives
\eqref{eq:cbppenalty}. The reduction needs only $M$, which has
$O(n\log(nK+1))$ bits.

Set $r_i=h_i-G_i x$ and $U_i=|h_i|+\sum_j |G_{ij}|$, so that
$0\le r_i\le U_i$ on $Q$. Add two real scalar coordinates per
row, constrained by equalities to be $M r_i$ and $M(U_i-r_i)$.
Their absolute values sum to $M U_i$ on $Q$ and to at least
$M U_i+2M(-r_i)_+$ everywhere. By \eqref{eq:cbppenalty} the
minimum with just the defining equalities is exactly
$f_*+M\sum_i U_i$. Shift the threshold by the same constant.

\emph{Making all equations complex-linear.}
Identify each original coordinate pair with one complex variable
and each added scalar with a complex variable of zero imaginary
part. All remaining real-linear equations, including those zero
imaginary parts, have the form $Pz+R\bar z=c$ over $\Q(\mathrm i)$
by substituting $(z+\bar z)/2$ and $(z-\bar z)/(2\mathrm i)$ for
the real and imaginary coordinates, respectively.
Write $S=T+M\sum_i U_i$. Use independent complex vectors $u,w$
and the $\CBP$ instance
\[
 Pu+Rw=c,\qquad \bar R u+\bar P w=\bar c,\qquad
                  \|u\|_1+\|w\|_1\le2S .
\]
A solution $z$ gives $(u,w)=(z,\bar z)$. Conversely the equations
are invariant under $(u,w)\mapsto(\bar w,\bar u)$. Averaging the
two solutions gives $(z,\bar z)$ with $z=(u+\bar w)/2$ and
$\|z\|_1\le S$. The conversion preserves equality at the threshold
and takes polynomial time.

\emph{Adding the Boolean choices.}
The two reductions imply $\RmNP{\CBP}=\RmNP{\mathcal L_2}$ by
composition after the guess.
To reduce \ALS{} after guessing the bits, allow extra uncharged
variables and affine images in $\mathcal L_2$ as follows.
Scale all charged coordinates and the threshold down by a common
rational factor so that the charged coordinates fit in the box,
and include their defining equations. For each extra variable
$u\in[-1,1]$ use the two additional blocks $((1+u)/2,0)$ and
$((1-u)/2,0)$, at constant total cost one. Eliminate $u$ by
substitution, impose that the two first coordinates sum to one
and lie in $[0,1]$, and increase the threshold by one.
Consequently guessing the bits of \ALS{} gives membership in
$\RmNP{\mathcal L_2}$.

Conversely let $L\in\RmNP{\mathcal L_2}$ via $F$ as in
\cref{sec:prelim}. On input $w$ simulate $F(w,y)$ by a
polynomial-size Boolean circuit with bits for the guess $y$
and the wires, and linear constraints for the gates.
Make the circuit reject malformed outputs, pad dimensions and row
counts, clear rational denominators by positive factors and output
binary signed integer rows and a common positive denominator for
the threshold. These operations have polynomial output size.
For a coefficient bit $\beta$ and bounded real $u$, a fresh
variable equal to $\beta u$ can be imposed by two conditional
linear equalities. This implements all rows of the computed query
by fixed rational linear constraints, including sign bits.
For a threshold $a/b$ with $b>0$, form $b x_j$ by the same method
and compare the sum of the resulting block norms to $a$.
For a variable right side $a$ use one further block $(C-a,0)$
and fixed threshold $C$, where $C$ bounds $|a|$ from its bit
length. Any new real variables are rescaled to the unit box.
This constructs a single \ALS{} instance. Apply \cref{thm:als}.

\end{proof}

\section{Checking arithmetic circuits with one length budget}
\label{sec:circuits}

\Cref{cor:alsclass} reduces the classification of translational
perimeter to a question about complex basis pursuit. We start with
the reduction from arithmetic circuits.

\begin{theorem}\label{thm:circuit-lower}
A list of $\PosSLP$ instances with prescribed yes or no answers
reduces in polynomial time to one instance of $\CBP$ that is feasible
exactly when every prescribed answer is correct. In particular,
$\PosSLP\le_m^p\CBP$ and $\NPS\subseteq\RmNP{\CBP}$.
\end{theorem}

An integer circuit can produce numbers with exponentially many bits.
We encode each number by a very small angle. Multiplication of unit
complex numbers will give addition of angles, and a second difference
of a fixed nonlinear function of the angle will give approximate
multiplication. We first explain how linear equations and a single
budget can specify the required directions. All directions in the
construction are rational, but the reduction never expands their
coordinates.

\subsection{Fixing directions while allowing variable lengths}
\label{sec:calibrate}

Identify $\mathbb C$ with the real plane and use the real inner
product. Consider rational real-affine forms
\[
             f_i(Y)=a_i+\sum_{j=1}^N B_{ij}Y_j\in\R^2,
             \qquad Y_j\in\R^{d_j}.
\]
The parameters $Y_j$ occur only in the proof. Suppose that at some
$Y^*$ all $u_i=f_i(Y^*)$ are unit vectors. Partition the forms into
$N$ groups and a set of outputs. Group $j$ uses only $Y_1,\ldots,Y_j$.
For a fixed $\eta>0$ require
\begin{equation}\label{eq:span}
 \conv\{B_{ij}^{\mathsf T}u_i:i\text{ in group }j\}
       \supseteq \{v\in\R^{d_j}:\|v\|\le\eta\}.
\end{equation}
Add a spare constant form $(1,0)$. Introduce an actual variable
$w_i\in\R^2$ for each form, including the spare, and impose
\begin{equation}\label{eq:calibration}
 \sum_i B_{ij}^{\mathsf T}w_i=0\quad(1\le j\le N),\qquad
 \sum_i a_i\cdot w_i=C,\qquad \sum_i |w_i|\le C .
\end{equation}

\begin{lemma}\label[lemma]{lem:align}
Every solution of \eqref{eq:calibration} satisfies
$w_i=\lambda_i u_i$ for some $\lambda_i\ge0$.
Conversely, let $M\ge1$ bound the operator norms of the $B_{ij}$.
Any prescribed nonnegative multiples of the output directions with
total length at most $L$ extend to a solution if
$C\ge L(1+M/\eta)^N$.
\end{lemma}
\begin{proof}
Substitute $Y^*$ in the forms. The balance equations give
\[
              C=\sum_i u_i\cdot w_i\le\sum_i |w_i|\le C .
\]
Equality holds term by term, proving the first assertion.
For the converse, work backwards from group $N$ to group $1$.
If the current residual in equation $j$ is $v\ne0$, express
$-\eta v/\|v\|$ as a convex combination in \eqref{eq:span}.
Multiply its coefficients by $\|v\|/\eta$ to cancel the residual.
A zero residual needs no contribution. All later equations remain
unchanged. If the total length so far is $S$, the added length is
at most $MS/\eta$. Put the remaining length into the spare form.
Alignment and the balance equations give the scalar equality.
\end{proof}

For an output $u=e^{\mathrm i a}$ with $|a|\le1/4$, prescribing
$\Re w=1$ reads out $\Im w=\tan a$ at a cost of at most two.
To require this value to be nonnegative, equate it to the real
coordinate of a further output in the constant direction $(1,0)$.
All imposed equations are real-linear. The conjugate-pair construction
in the proof of \cref{cor:alsclass} converts them and their one budget
to $\CBP$ by doubling the budget.

\subsection{A product of two directions}\label{sec:unit-product}

\begin{lemma}\label[lemma]{lem:unit-product}
Given earlier forms with intended values $z=e^{\mathrm i a}$
and $w=e^{\mathrm i b}$, $|a|,|b|\le2^{-40}$, a constant number
of new groups give an affine form with intended value $zw$.
The inputs can coincide. All groups satisfy \eqref{eq:span}
with $\eta=2^{-20}$.
\end{lemma}

\begin{proof}
The product is bilinear in the two inputs. To represent its mixed
terms, we will introduce a matrix of parameters. The difficulty is
to surround zero in the full space of these parameters, as required
by \eqref{eq:span}. We first provide each input with a second direction
that gives enough independent linear forms.

\paragraph{One input.}
For $t=\tan(a/2)$ set
\[
 z=\frac{1+\mathrm i t}{1-\mathrm i t},\qquad
 h(z)=\frac{10-5t+8\mathrm i t}{10-5t-8\mathrm i t},
 \qquad G(z)=(h(z),z/h(z),z,zh(z))^{\mathsf T}.
\]
Let $X(z)=(\Re z-1,\Im z,\Re h(z)-1,\Im h(z))^{\mathsf T}$.
Clearing the two linear denominators gives
$G(z)=\mathbf1+(R+\mathrm i J)X(z)$, where
$D=\operatorname{diag}(1,349,1,29)$ and
\begin{equation}\label{eq:unitmat}
 DR=\begin{pmatrix}
 0&0&1&0\\61&-80&-11&100\\1&0&0&0\\61&80&-11&-100
 \end{pmatrix},\qquad
 DJ=\begin{pmatrix}
 0&0&0&1\\80&61&100&11\\0&1&0&0\\-80&61&100&-11
 \end{pmatrix}.
\end{equation}
Use the earlier form for $z$ in the first two entries of $X$.
Introduce its last two entries as a free parameter block. Rows
$1,2,4$ of $\mathbf1+(R+\mathrm i J)X$ form the new group.
At the intended parameters all three forms have unit length,
and the first supplies $h(z)$. At $z=1$ the three vectors of
\eqref{eq:span} are
\[
           (1,0),\qquad (-11,100)/349,\qquad (-11,-100)/29 .
\]
Their weighted sum with weights $22,349,29$ vanishes. For any unit
vector, at least one absolute inner product is at least $1/10$,
as is seen from the first two vectors. Hence the maximum inner
product is at least $22/(400\cdot10)$.

\paragraph{Two inputs.}
Prepare $X=X(z)$ and $Y=X(w)$ as above. Introduce a block of
$16$ real parameters arranged as a $4\times4$ matrix $T$, with
intended value $XY^{\mathsf T}$. Write $U_i=R_i+\mathrm i J_i$ for
row $i$ and $U_j^\pm=R_j\pm\mathrm i J_j$. Use the $32$ forms
\begin{equation}\label{eq:tensor}
      F_{ij}^\pm=1+U_i X+U_j^\pm Y+U_i T(U_j^\pm)^{\mathsf T}
          \qquad(1\le i,j\le4).
\end{equation}
Each expression is affine in the parameters. At the intended values
the two forms are $G_i(z)G_j(w)$ and $G_i(z)\overline{G_j(w)}$,
so both have unit length. In particular $F_{33}^+=zw$.
No equation for the outer product is included in the instance.

\paragraph{The span in dimension sixteen.}
Equip the matrix space with the Frobenius inner product.
At $z=w=1$ all directions equal $1$ and the vectors of
\eqref{eq:span} are
$V_{ij}^\pm=R_i^{\mathsf T}R_j\mp J_i^{\mathsf T}J_j$.
To find a positive dependence, use the row vectors
\[
       p=(22,349,22,29),\qquad q=(-198,3141,0,-261)/10 .
\]
They satisfy $pR=qJ=(144,0,0,0)$ and $|q_i|\le0.9p_i$.
Consequently the weights
\[
  \lambda_{ij}^\pm=\frac{p_i p_j\pm q_i q_j}{2\cdot422^2}
\]
sum to one, are each greater than $1/4000$, and give
\[
 \sum_{i,j,\pm}\lambda_{ij}^\pm V_{ij}^\pm
       =\frac{(pR)^{\mathsf T}(pR)-(qJ)^{\mathsf T}(qJ)}{422^2}=0 .
\]
The inverse
\[
 J^{-1}=\begin{pmatrix}
 -11/80&349/160&0&-29/160\\
 0&0&1&0\\
 0&349/200&-61/100&29/200\\
 1&0&0&0
 \end{pmatrix}
\]
has Frobenius norm less than four. For $\|W\|_F=1$ we have
$\|JWJ^{\mathsf T}\|_F>1/16$, so some entry has magnitude
greater than $1/64$. This entry is the inner product of $W$ with
$(V_{ij}^--V_{ij}^+)/2$. Thus some absolute inner product exceeds
$1/64$. By the positive dependence the maximum inner product is at
least $1/(64\cdot4000)$. Separation gives the same lower bound on
the radius in \eqref{eq:span}.

\paragraph{Uniformity near the identity.}
Writing $h(e^{\mathrm i x})=e^{\mathrm i\psi(x)}$ with $\psi(0)=0$,
we have $|\psi(x)|\le2|x|$ for $|x|\le1/4$ by the formula for $\psi'$ at the start of \cref{sec:gates}. Hence every direction in \eqref{eq:tensor} changes by at most
$6\cdot2^{-40}$ from its value at $z=w=1$. The one-input directions
satisfy the same estimate. The complex rows in \eqref{eq:unitmat}
after division by $D$ have norm below eight, so the coefficient
maps on the new blocks have norms at most eight and $64$,
respectively. Each support value decreases by at most
$64\cdot6\cdot2^{-40}$. Both radii remain above $2^{-20}$.
\end{proof}

\subsection{Simulating integer gates}\label{sec:gates}

Products and conjugation add and negate arguments. To obtain
multiplication at a small scale, consider
\[
 \Delta(a,b)=\psi(a+b)-\psi(a)-\psi(b).
\]
The unit number of argument $\Delta(a,b)$ is
$h(zw)\overline{h(z)}\,\overline{h(w)}$. Differentiation gives
\[
 d(x)=1-\tfrac12\sin x-\tfrac{11}{100}\sin^2(x/2),\qquad
 \psi'(x)=4/(5d(x)),\qquad \psi''(0)=2/5 .
\]
For $|x|\le1/4$, $d\ge1/2$ and $|d'|,|d''|\le1$, whence
$|\psi'''|\le20$. Integrating $\psi''(u+v)$ over the oriented
rectangle from $(0,0)$ to $(a,b)$ shows that for $|a|+|b|\le1/4$,
\begin{equation}\label{eq:phase-error}
 \left|\Delta(a,b)-\tfrac25 ab\right|
              \le20|ab|(|a|+|b|).
\end{equation}
In particular, for $0<s\le 2^{-60}$,
\begin{equation}\label{eq:phase-scale}
       \tfrac3{10}s^2\le\Delta(s,s)\le\tfrac12s^2 .
\end{equation}

\begin{lemma}\label[lemma]{lem:phase-circuit}
For a layered integer circuit of depth $m\ge1$ with inputs $0,1$,
one can construct in polynomial time a system of groups as above
and output forms with arguments $\theta_g$ for each final value $g$,
such that for a common $s>0$,
\[
             |\theta_g/s-g|<1/4,\qquad |\theta_g|\le2^{-40}.
\]
\end{lemma}
\begin{proof}
Allow copy gates so each input comes from the previous layer.
All true values have magnitude at most $H=2^{2^{m+1}}$.
Start with the rational unit point $(1+\mathrm i t)/(1-\mathrm i t)$,
$t=2^{-80}$. Apply $s\mapsto\Delta(s,s)$ to its argument
$2m+12$ times. By \eqref{eq:phase-scale} the result satisfies
$0<s_0\le 2^{-60}H^{-10(m+2)}$.
Use angles $0,s_0$ for the inputs and put
$s_{j+1}=\Delta(s_j,s_j)$. For input angles $a,b$ at layer $j$,
the angles at layer $j+1$ are given by
\[
\begin{array}{c|ccc}
\text{gate}&\text{product}&\text{sum or difference}&\text{copy}\\ \hline
\text{angle}&\Delta(a,b)&\Delta(a\pm b,s_j)&\Delta(a,s_j).
\end{array}
\]
In particular even a copy advances to the next scale.

Let $e_j$ be the maximum error after dividing the angles at layer
$j$ by $s_j$. Assuming $e_j\le1$, each scaled input has magnitude
at most $2H$. For $|u|,|v|\le4H$,
\eqref{eq:phase-error} and \eqref{eq:phase-scale} give
\[
 \left|\frac{\Delta(s_j u,s_j v)}{\Delta(s_j,s_j)}-uv\right|
 \le\frac{20}{0.3}|uv|(|u|+|v|+2)s_j
 \le 2^{16}H^3s_0 .
\]
The product of the scaled inputs differs from the true product
by at most $3H e_j$. Addition and subtraction cost at most $2e_j$.
Thus, starting at $e_0=0$,
\[
 e_{j+1}\le4H e_j+2^{16}H^3s_0,\qquad
 e_j\le(4H)^m2^{16}H^3s_0<1/4.
\]
This proves the induction. All intermediate arguments in each gate
have magnitude at most $64Hs_0$, within the range of
\cref{lem:unit-product}. The initial scale iterations also stay
in range by the starting value of $t$.

Only the affine forms are constructed. Each update combines
constantly many earlier forms and new parameters with coefficients
from a fixed finite set of rationals. At each step the common
denominator and the maximum coefficient magnitude grow by at most
constant factors. Updating vectors of coefficients in circuit order
therefore takes polynomial bit cost even with fan-out.
An integer upper bound $M$ in \cref{lem:align} can be taken from
the sums of absolute entries of the resulting matrices.
\end{proof}

\begin{proof}[Proof of \cref{thm:circuit-lower}]
For each claimed positive output $g$ form $2g-1$, and for each
claimed nonpositive output form $1-2g$. These integers are odd.
A claim is correct precisely when its new value is positive.
Combine the circuits and pad by copies to a common depth.
By \cref{lem:phase-circuit} each output angle has the sign of
the corresponding odd integer, including when the original output
was zero. Require its tangent to be nonnegative as in
\cref{sec:calibrate}. The two output vectors for each claim have
total length at most three. By \cref{lem:align} the single budget
can accommodate all claims simultaneously, with polynomial bit
length. Conversely every feasible solution reads all the intended
signs. The empty list gives a fixed yes instance.

For a nondeterministic oracle computation, guess a branch and
the answers on that branch. Replay it to generate the actual
queries, rejecting a nonaccepting branch. The construction checks
all answers in a single positive query. This proves the inclusion
even for adaptive access.
\end{proof}

\section{Short certificates for exact complex basis pursuit}
\label{sec:certificates}

\begin{theorem}\label{thm:cbp-upper}
$\CBP\in\NPS$.
\end{theorem}

We will approximate an optimum far more accurately than a polynomial
number of bits might permit. The certificate will describe the
approximation by a polynomial-size rational arithmetic circuit.
The challenge is to prove that such short circuits exist. We first
smooth the objective. At an optimum of the smoothed problem we
choose scales for the variables, accurate only to a factor of two.
Even in these coordinates the Hessian can be extremely ill-conditioned.
We solve a sequence of restrictions to coordinate subspaces, increasing
the dimension by one at each stage. Each stage achieves the precision
needed to start the next, regardless of the ratio of consecutive
eigenvalues. The choices of coordinates need only exist. The verifier
will check the final certificates without reconstructing the stages.

\subsection{Precision and smoothing}\label{sec:smooth}

Split the complex equations into real and imaginary parts. Reusing $A,b$
for the resulting rational data, write
\[
  L=\{x\in\R^n:Ax=b\},\qquad f(x)=\sum_{i=1}^r\|x_i\|,\qquad
  x_i\in\R^2,\quad n=2r .
\]
Here and below unmarked norms are Euclidean or their induced operator
norms. We test $\min_L f\le T$. Handle $T<0$, $L=\varnothing$
and $r=0$ directly. Find a rational $x^0\in L$ by elimination.
Divide $x,b,T$ by $\max(1,T,\|x^0\|_1)$, where the last norm sums
the absolute values of all real coordinates. Thus $0\le T\le1$ and
$\|x^0\|_1\le1$ in the new instance.

We include a quantitative separation bound to specify the number
of iterations needed when the minimum equals the threshold.

\begin{lemma}\label[lemma]{lem:box-gap}
Given an integer polynomial $F$ of degree at most four nonnegative
on $[0,1]^n$, one can compute in polynomial time a positive integer
$b$ in binary such that the minimum is zero or at least $2^{-b}$.
The same $b$ works for every polynomial with the same bounds on
$n$ and on the sum of the absolute coefficients.
\end{lemma}
\begin{proof}
Let $\Lambda\ge 2$ bound that sum, set $s=4n+4$, $m=5^n$, and
$\tau=\lceil\log_2\Lambda\rceil$. For $\lambda>0$ minimize
$F+\lambda\sum_i x_i^6$ on the box. Along a sequence
$\lambda\downarrow0$ take minimizers in the relative interior of
one fixed face, of dimension $k$. The values of $F$ there tend to
the desired minimum by uniform convergence. Write $f$ for $F$
on this face, whose coefficient sum in absolute value is still at
most $\Lambda$. In the free coordinates of a minimizer,
\[
                   6\lambda x_i^5=-\partial_i f .
\]
For each monomial $p$ with all exponents less than five, expand
$f p$ and use these identities to replace powers $x_i^5$ until
only such monomials remain. Always choose the first eligible
coordinate in a term. Each replacement lowers the total degree,
so every branch has at most $s$ steps. This gives a matrix
$M(\lambda)$ with integer polynomial entries taking the vector
of monomial values at a minimizer to $(6\lambda)^s f$ times
that vector, after clearing denominators by $(6\lambda)^s$.
Each row has absolute coefficient sum at most
$\Lambda(6+4\Lambda)^s$. Each replacement costs at most
$4\Lambda$ in coefficient sum, and each unused step contributes
$6\lambda$. This argument needs only evaluation, with no assertion
of independence in a quotient ring.

The vector includes $1$. Hence the nonzero polynomial
\[
               \det((6\lambda)^s t I-M(\lambda))
\]
vanishes at $t=f$ at each chosen minimizer. Its highest power of
$t$ has a nonzero coefficient. Its absolute coefficient sum is at
most $m!(6^s+\Lambda(6+4\Lambda)^s)^m$, including the case $k=0$.
Divide out the largest common power of $\lambda$ and let
$\lambda$ tend to zero. The desired minimum is a root of a
nonzero integer polynomial with the same bound on coefficient sum.
The bound is at most $2^b$ for
$b=m(3n+(s+2)(\tau+4)+4)$, which has polynomial bit length.
After removing powers of $t$, the constant term has magnitude at
least one. No positive root can lie below $2^{-b}$.
\end{proof}

Put $M=100(n+1)^2$. We can compute a positive integer $b_0$ of
polynomial bit length such that, for $\delta=2^{-b_0}$,
\begin{equation}\label{eq:cbp-gap}
 \delta\le M^{-100(n+1)},\qquad
 \min_L f>T\ \Longrightarrow\ \min_L f>T+(r+5)\delta .
\end{equation}
Indeed, take real coordinates in $[-1,1]$, length variables
$\ell_i$ and a slack $s$ in $[0,1]$, and use
\[
  Ax=b,\qquad \ell_i^2=x_i^{\mathsf T}x_i,\qquad \sum_i\ell_i+s=T .
\]
Map the box to a unit cube, clear denominators, and sum the squares
of the residuals. This polynomial vanishes somewhere precisely on
yes instances. If $x\in L$ and $f(x)\le T+\xi$ for $\xi\ge0$, use
$x/(1+\xi)$, its true lengths, and the nonnegative part of the
remaining budget as slack. The original linear residual is
$-b\xi/(1+\xi)$ and the budget violation is at most $\xi$.
Thus the polynomial has value at most $K^2\xi^2$ for a
polynomial-bit integer $K\ge1$ computed from $b$ and the clearing
factors. With $b'$ the exponent in \cref{lem:box-gap}, it suffices
to choose $K(r+5)\delta<2^{-b'}$ and the stated bound on $\delta$.
Powers of two with polynomial-bit exponents have short circuits by
repeated squaring and reciprocation.

Define
\[
 \rho_i(x)=\sqrt{\delta^2+\|x_i\|^2},\qquad
 f_\delta(x)=\sum_i\rho_i(x).
\]
We have $f\le f_\delta\le f+r\delta$. The function $f_\delta$
is coercive with positive definite Hessian, so it has a unique
minimizer $x^*$ on $L$. Put $r_i=\rho_i(x^*)$. Then
$\delta\le r_i\le f_\delta(x^0)\le2$.

\subsection{Coordinates at the optimum}

\begin{lemma}\label[lemma]{lem:coords}
For a $k$-dimensional subspace $E\subseteq\R^l$ there is a
coordinate $k$-plane $V$ such that the orthogonal projection
$P_E:V\to E$ is invertible with inverse norm at most $l+1$.
\end{lemma}
\begin{proof}
Let $Q$ have orthonormal columns spanning $E$. Choose $k$ rows $S$
maximizing $|\det Q_S|$. Every entry of $Q Q_S^{-1}$ is bounded
by one in absolute value by the determinant formula for replacing
one row. Thus
$\|Q_S^{-1}\|=\|Q Q_S^{-1}\|\le\sqrt{lk}$.
On the coordinate plane indexed by $S$ the projection has matrix
$Q_S^{\mathsf T}$ in the indicated bases.
\end{proof}

Choose powers of two $r_i/2\le d_i\le r_i$, and let $D$ be block
diagonal with blocks $d_i I_2$. Their exponents have polynomial
bit length. Put $d=\dim L$. Take a rational basis matrix $B$ for
$D^{-1}\ker A$ with $d$ rows forming the identity and all entries
bounded in absolute value by one. Such a matrix is $Q Q_S^{-1}$
in the preceding proof for that subspace. Given the row indices,
the unique basis with these identity rows can be computed by rational
elimination, independently of the choice of $Q$.
We have $\|t\|\le\|Bt\|\le n\|t\|$.

For the analysis we use the following coordinates centered at $x^*$.
\[
 x(t)=x^*+DBt,\qquad \Phi(t)=f_\delta(x(t)),\qquad
 H_t=\nabla^2\Phi(t),\quad H=H_0,\quad |h|_H=\sqrt{h^{\mathsf T}Hh}.
\]
The circuit keeps the current point $x$ and applies corrections
$DBh$. It can compute the derivatives in these coordinates from $x$.
If $d=0$, $x^0=x^*$ and we can skip the iterations.

Let $\epsilon_1=M^{-10d-20}$. Each component of $D^{-1}x^*$ has
magnitude at most two. Guess a dyadic approximation to each within
$\epsilon_1/(2n)$, using polynomially many bits. Orthogonally
project onto $D^{-1}L$ and multiply by $D$ to obtain $x(t_1)$.
Projection does not increase the distance to $D^{-1}x^*$, so
$\|t_1\|\le\|Bt_1\|\le\epsilon_1$. The projection uses rational
operations on independent rows.

\subsection{Comparing curvature in two norms}\label{sec:hess}

Let $B_i$ consist of the two rows of $B$ for block $i$. In three
dimensions set
\[
 u_i=(x_i^*,\delta)/r_i,\qquad S_i h=(d_i B_i h,0)/r_i,\qquad
 v_i(t)=u_i+S_i t,\qquad P_i(t)=I-\frac{v_i(t)v_i(t)^{\mathsf T}}{\|v_i(t)\|^2}.
\]
We have $\|u_i\|=1$, $\|S_i\|\le M$, and
$\Phi(t)=\sum_i r_i\|v_i(t)\|$. Differentiating gives
\[
 L_t h=\left(\sqrt{\frac{r_i}{\|v_i(t)\|}}\,P_i(t) S_i h\right)_{i=1}^r,
 \qquad H_t=L_t^{\mathsf T}L_t .
\]
On the horizontal plane $P_i(0)$ preserves at least a fraction
$\delta/r_i$ of every length. Using $d_i\ge r_i/2$, $r_i\le2$
and the bounds on $B$ yields
\begin{equation}\label{eq:spectral}
           (\delta^2/8) I\preceq H\preceq 2M^2 I .
\end{equation}

The next estimate controls changes in the direction of a block by
the component of motion perpendicular to that block. A bound only
in terms of the smallest eigenvalue in \eqref{eq:spectral} would
require too accurate an initial guess.

\begin{lemma}\label[lemma]{lem:curvature}
For $\|t\|\le1/(128M)$,
\begin{align}
 \|(L_t-L_0)h\|&\le16M(\|t\|\,|h|_H+\|h\|\,|t|_H),\label{eq:curved}\\
 \tfrac14 |t|_H^2&\le\Phi(t)-\Phi(0)\le |t|_H^2 .\label{eq:local-gap}
\end{align}
Writing $|h|_{H_t}=\|L_t h\|$, we also have
\begin{equation}\label{eq:third}
 |D^3\Phi(t)[h,v,w]|\le2M\big(
 \|h\|\,|v|_{H_t}|w|_{H_t}+\|v\|\,|w|_{H_t}|h|_{H_t}
 +\|w\|\,|h|_{H_t}|v|_{H_t}\big).
\end{equation}
\end{lemma}
\begin{proof}
We have $1/2\le\|v_i(t)\|\le3/2$ and
$|\|v_i(t)\|^{-1/2}-1|\le2M\|t\|$.
The norm of the difference of two orthogonal projections onto
lines is the sine of the angle between the lines. Applying this
to $I-P_i(t)$ and $I-P_i(0)$ gives
\[
        \|P_i(t)-P_i(0)\|=\frac{\|P_i(0)S_i t\|}{\|v_i(t)\|}.
\]
Split $L_t-L_0$ into the change of scalar factors times $P_i(0)$
and the change of projections times the new factors.
The corresponding bounds after summing in Euclidean norm are
$2M\|t\|\,|h|_H$ and $4M\|h\|\,|t|_H$, proving \eqref{eq:curved}.
For $0\le\alpha\le1$, $\|L_{\alpha t}t\|$ is between
$3|t|_H/4$ and $5|t|_H/4$. Integrate the second derivative twice,
using $\nabla\Phi(0)=0$, to get \eqref{eq:local-gap}.
For \eqref{eq:third}, differentiating the block Hessian gives
three terms. One is the negative of
$\langle v_i(t),S_i h\rangle/\|v_i(t)\|^2$ times the block
Hessian evaluated at $v,w$. The scalar has magnitude at most
$2M\|h\|$. Sum by Cauchy--Schwarz and add the two cyclic permutations.
\end{proof}

\subsection{Selecting coordinates by decreasing curvature}

Let $\lambda_1\ge\cdots\ge\lambda_d>0$ be the eigenvalues of $H$
and set $\lambda_{d+1}=0$. At the start of stage $k$ we require
\begin{equation}\label{eq:stage}
 \|t_k\|\le\epsilon_k,\qquad |t_k|_H\le\epsilon_k\sqrt{\lambda_k},
 \qquad\epsilon_k=M^{5(k-1)}\epsilon_1 .
\end{equation}
This holds at $k=1$. The Euclidean bound keeps us near the optimum,
and the second bound gives an initial accuracy appropriate for
the least curvature in the next restricted solve.

\begin{lemma}\label[lemma]{lem:slice}
Write $\epsilon=\epsilon_k$. Some coordinate $k$-plane $V$ satisfies
$|h|_H\ge\sqrt{\lambda_k}\|h\|/M$ for $h\in V$. For that choice the
minimizer $z$ of $\Phi$ on $t_k+V$ satisfies
\begin{equation}\label{eq:slice}
      \|z\|\le10M^2\epsilon,\qquad
      |z|_H\le4M\epsilon\sqrt{\lambda_{k+1}} .
\end{equation}
\end{lemma}
\begin{proof}
Apply \cref{lem:coords} to a span $E$ of the first $k$
orthonormal eigenvectors. The lower bound on $V$ follows from
$\|P_E h\|\ge\|h\|/M$. The point
\[
                 y=t_k-(P_E|_V)^{-1}P_E t_k
\]
belongs to $t_k+V$ and is orthogonal to $E$. Hence
$\|y\|\le2M\epsilon$ and $|y|_H\le2M\epsilon\sqrt{\lambda_{k+1}}$.
For $k=d$ we have $y=z=0$.

Otherwise take the closed $H$-ball in $t_k+V$ centered at $y$
of radius $8M\epsilon\sqrt{\lambda_{k+1}}$.
The lower bound on $V$ puts the entire ball within Euclidean
distance $10M^2\epsilon$ of zero. As $\epsilon\le M^{-20}$,
\eqref{eq:local-gap} applies. At the center the increase over
$\Phi(0)$ is at most $4M^2\epsilon^2\lambda_{k+1}$.
On the boundary $|t|_H\ge6M\epsilon\sqrt{\lambda_{k+1}}$,
so the increase is at least $9M^2\epsilon^2\lambda_{k+1}$.
The minimum in the ball is interior and by convexity minimizes
on the whole affine plane. The center bound and the lower bound
in \eqref{eq:local-gap} give \eqref{eq:slice}.
\end{proof}

The point $y$ is used only to prove existence. At each stage the
circuit needs just the coordinate indices of $V$. The sets of
indices at consecutive stages need not be nested.

\subsection{Restricted Newton iteration}

At stage $k$ start at $t=t_k$. Use the gradient and Hessian restricted
to the coordinates of $V$ to make the update
\[
       t^+=t-(\nabla^2_V\Phi(t))^{-1}\nabla_V\Phi(t),
\]
embedding the correction in $V$. First allow exact square roots.

\begin{lemma}\label[lemma]{lem:restrict-newton}
For $t\in t_k+V$ with $|t-z|_H\le6M\epsilon\sqrt{\lambda_k}$,
\begin{equation}\label{eq:quadratic-newton}
 |t^+-z|_H\le\frac{32M^2}{\sqrt{\lambda_k}}\,|t-z|_H^2 .
\end{equation}
\end{lemma}
\begin{proof}
By \cref{lem:slice} we have $\|t\|\le16M^2\epsilon$ and
$|t|_H\le10M\epsilon\sqrt{\lambda_k}$ throughout this ball.
For $h\in V$, the right side of \eqref{eq:curved} is at most
$416M^3\epsilon |h|_H\le |h|_H/4$. Thus
\[
             \tfrac34 |h|_H\le |h|_{H_t}\le\tfrac54|h|_H
                 \qquad(h\in V).
\]
In particular the restricted Hessian dominates half the restriction
of $H$. For three vectors in $V$, \eqref{eq:third} is bounded by
$16 M^2 |h|_H |v|_H |w|_H/\sqrt{\lambda_k}$.
Put $e=t-z$. Since $\nabla_V\Phi(z)=0$,
\[
 \nabla^2_V\Phi(t)(t^+-z)=
 \int_0^1\big(\nabla^2_V\Phi(t)-\nabla^2_V\Phi(z+\alpha e)\big)e\,d\alpha .
\]
Pair both sides with $t^+-z$. The Hessian lower bound on the left
and the third derivative bound along the segment on the right give
\eqref{eq:quadratic-newton}.
\end{proof}

By \eqref{eq:stage} and \eqref{eq:slice}, the starting point is
within the stated ball. The quantity
$32M^2|t-z|_H/\sqrt{\lambda_k}$ starts below $1/2$ and each update
bounds it by the square of its previous value. Use the least $p$
with $2^p\ge20b_0+10\lceil\log_2 M\rceil$ iterations per stage.
By \eqref{eq:spectral} the final error from $z$ is at most
$\delta^{16}$ in the $H$ norm and $4M\delta^{15}$ in Euclidean norm.
If $k<d$, then $\sqrt{\lambda_{k+1}}\ge\delta/4$ and
$\delta\le M^{-100(n+1)}\le\epsilon_k$.
Adding the two errors to \eqref{eq:slice} gives \eqref{eq:stage}
at $k+1$, since $\epsilon_{k+1}=M^5\epsilon_k$.
For $k=d$ we have $z=0$, so the error in the original coordinates
is at most $\|DB\|\,4M\delta^{15}\le\delta^{12}$.
The iteration count depends polynomially on the bit length of
$b_0$, even if the precision itself is exponential.

\subsection{Replacing the square roots}\label{sec:replace-roots}

\begin{lemma}\label[lemma]{lem:rat-circuit}
Consider a polynomial-size circuit with rational arithmetic and
positive square roots. Suppose that all intermediate values have
magnitude at most $U=2^{2^q}$, every divisor has magnitude at least
$1/U$, and every square-root argument is at least $1/U$, for a
polynomially bounded integer $q\ge1$. There exists a polynomial-size
rational circuit approximating all outputs within $1/U$.
\end{lemma}
\begin{proof}
If all input errors at a gate are at most $1/(2U)$, the maximum
input error is amplified by at most $32U^4$ in any operation.
For a circuit with $s$ gates, approximate each square root on its
current rational input to error at most $(32U^4)^{-2s-3}$.
Induction over the gates bounds the accumulated error by $1/(2U)$.
For each root, divide the current argument by a power $4^j$ that
puts it in $[1,4]$. The exponent has polynomial bit length and we
need only the existence of the correct choice. Starting at $a_0=2$,
iterate $a_{i+1}=(a_i+u/a_i)/2$ on the normalized input $u$.
The error $a_i-\sqrt u$ starts in $[0,1]$ and its next value is
its square divided by $2a_i$. Even after multiplying back by $2^j$,
$O(q+\log(s+2)+1)$ steps suffice. Powers of two are generated
by repeated squaring.
\end{proof}

\paragraph{Checking the hypotheses.}
The initial rational calculations use elimination on independent
rows. For these calculations alone, the bit lengths of numerators
and denominators grow at most by a factor of two plus a constant
per gate. This bounds both magnitudes and reciprocals of nonzero
divisors by $2^{2^{\mathrm{poly}(n')}}$, where $n'$ denotes the
input length. For the iterations involving roots we use explicit
bounds instead.

Every current point has $\|x\|\le3$ by the bounds on $t$ and $x^*$.
The gradient and Hessian of each block of $f_\delta$ are
\[
              x_i/\rho_i(x),\qquad
              I_2/\rho_i(x)-x_i x_i^{\mathsf T}/\rho_i(x)^3 .
\]
Here $\rho_i(x)\ge\delta$. Pull these derivatives back along the
selected columns of $DB$. The eigenvalues of each restricted
Hessian at an iterate lie in $[\delta^2/16,4M^2]$ by
\eqref{eq:spectral} and the proof of \cref{lem:restrict-newton}.
Compute the inverse by cofactors, with determinant at least
$(\delta^2/16)^n$. For clarity, all required determinants of
matrices $G$ of order $l\le n$ can be computed via the recurrence
for the coefficients of $\det(I+tG)$,
\[
 a_0=1,\qquad a_j=\frac1j\sum_{i=1}^j(-1)^{i-1}
                    a_{j-i}\operatorname{tr}(G^i).
\]
It follows by logarithmic differentiation, with $a_l=\det G$.
The entries are bounded by $4M^2$, so the powers, traces and all
intermediate sums are bounded by $(10nM)^{O(n^2)}$, by expansion
of the powers and induction in the recurrence.
Each update returns to the bounded region above. Thus a common
polynomially bounded $q$ suffices for all stages in
\cref{lem:rat-circuit}.

\subsection{Verifying the certificate}

\begin{proof}[Proof of \cref{thm:cbp-upper}]
Choose $q$ large enough to make the approximation error per
coordinate at most $\delta^{12}/(10n)$. Project the rational
output orthogonally onto $L$, using exact rational arithmetic.
This does not increase the distance to $x^*$. Consequently there
is a polynomial-size rational circuit for a point $x'\in L$ with
$\|x'-x^*\|\le\delta^{10}$.

Guess rational circuits for $x'$ and scalar bounds $t_i$, and verify
\[
 Ax'=b,\qquad t_i\ge0,\qquad t_i^2\ge\|x'_i\|^2,\qquad
             \sum_i t_i\le T+(r+2)\delta .
\]
No false positive is possible by \eqref{eq:cbp-gap}.
If $\min_L f\le T$, then $f_\delta(x^*)\le T+r\delta$ and
$f_\delta(x')\le f_\delta(x^*)+\sqrt r\,\delta^{10}$.
Approximate $\rho_i(x')$ to within $\delta/(4r)$ using
\cref{lem:rat-circuit} and add the same amount to obtain $t_i$.
Thus the certificates exist even at equality.

All checks reduce to sign tests on integer circuits as described in
\cref{sec:complexity}. The number of gates and tests is polynomial in
the binary input length.
\end{proof}

\section{Proof of the classification}\label{sec:conclusion}
\begin{proof}[Proof of \cref{thm:main}]
By \cref{thm:member}, all eight problems are in $\ER$.
For rigid motions, \cref{thm:rigid-convex} supplies the lower
bound for both objectives on convex inputs. The identity map
extends each lower bound to simple polygons. For translations
and area the same reasoning applies by \cref{thm:cham}.

For translations and perimeter, \cref{thm:als,cor:alsclass} give
completeness for $\RmNP{\CBP}$ in both input families.
By \cref{thm:circuit-lower}, a guessed accepting computation
with all its proposed oracle answers can be checked by one
instance of $\CBP$. This gives $\NPS\subseteq\RmNP{\CBP}$.
Conversely, guess the reduction witness, compute its instance
of $\CBP$ and run the nondeterministic verifier of
\cref{thm:cbp-upper} with the same $\PosSLP$ oracle.
This gives $\RmNP{\CBP}\subseteq\NPS$ and finishes the proof.
\end{proof}

\paragraph{Use of generative AI.}
Generative AI tools were used extensively to develop the constructions,
derive and check mathematical arguments, and prepare the exposition.

\appendix
\section{Formal verification in Lean 4}\label{sec:lean}

\subsection{Statement and scope}
The Lean theorem \texttt{Hull.classification} quantifies over motions,
objectives and input families. Its conclusion, \texttt{Hull.Classification},
requires both membership and hardness for every entry of
\cref{thm:main}. Its sole explicit hypothesis is a polynomial-time
reduction from the existential theory of the reals to packing rational
convex polygons into the unit square by translations and rotations.
We use the packing theorem of Abrahamsen, Miltzow and Seiferth
\cite{AbrahamsenMiltzowSeiferth2024-packing} for this hypothesis.
Only the four rigid-motion entries use it.

The formal problem takes a nonempty list of valid rational polygons and
a rational threshold. Straight-angle vertices are excluded in the
encoding. If present in a simple polygon, they can be deleted by exact
orientation and betweenness tests in polynomial time, preserving the
closed region. The interiors used for non-overlap are Jordan interiors.
Area is planar volume and perimeter is the one-dimensional Hausdorff
measure of the boundary of the convex hull. For a polygon, its boundary
edges intersect only at finitely many endpoints after collinear edges
are merged, so this measure equals the sum of the edge lengths.
A reduction includes a polynomial-time Turing machine computing the
encoded output and an equivalence of the acceptance predicates.

\begin{center}
\small
\begin{tabular}{@{}p{.47\linewidth}p{.46\linewidth}@{}}
\toprule
Claim in the classification & Declaration or module in the formalization\\
\midrule
Common existential upper bound (\cref{thm:member}) &
\texttt{etr\_upper} in \texttt{Upper.lean}\\
Rigid-motion lower bounds (\cref{thm:rigid-convex}) &
\texttt{square\_to\_rigid} in \texttt{PerimeterReduction.lean}\\
Area under translations (\cref{thm:cham}) &
\texttt{EtrInvTM.lean} and \texttt{Cham/AreaTM.lean}\\
Length budget to convex packing (\cref{thm:als}) &
\texttt{Per.TM.als\_hard} in \texttt{Per/PerTM.lean}\\
Oracle hardness (\cref{sec:class,sec:circuits}) &
\texttt{CircuitLower.lean} and \texttt{GuessALSTM.lean}\\
Perimeter upper bound (\cref{sec:alsupper,sec:certificates}) &
\texttt{PerimeterGuess.lean} and \texttt{CBPOracle.lean}\\
\bottomrule
\end{tabular}
\end{center}

The correspondence is at the level of results. For example, the
formal existential upper bound uses supporting lines instead of the
scan in \cref{thm:member}. The machine-checked statement concerns the
complexity classes in the table. It makes no claim about bounds on the
number of vertices per piece or hardness with small coefficients.

\subsection{Oracle access}
For clarity we give the model conversion used to interpret the formal
result. The predicate \texttt{OracleNP} in \texttt{Classification.lean}
uses a polynomially bounded guess and a polynomial-time verifier
with a list of queries paired with proposed answers. Each pair
must be correct, including those claiming a nonpositive output.
The following equivalence with the usual machine convention is a
mathematical argument outside the Lean theorem.

Given an adaptive nondeterministic oracle machine with time bound
$p(n)$, guess its branch choices and at most $p(n)$ answer bits.
Simulate the machine for the allotted time, reading the next guessed
answer whenever it asks a question. Record the actual query generated
at that step and the bit just read. Reject a simulation that fails to
accept. Equivalently, if the verifier must always produce a list,
emit a single false claim in this case, such as positivity of zero.
The list has polynomial total length. On a genuine accepting run all
claims are true. Conversely, induction on the number of queries shows
that a simulation with all claims true follows the genuine oracle run
on the same branch, even when a query depends on earlier answers.
In the reverse direction guess the verifier witness and check the
resulting list by asking each query and comparing the answer with
its claimed bit. This costs polynomial time and proves the equivalence.

\subsection{Reproducing the verification}
The \href{https://github.com/ogiekako/hull-lean/tree/e94e8cc233b757062d830943ac7d788752250bb8}{public Lean distribution}
is available at \url{https://github.com/ogiekako/hull-lean}.
With Git and elan installed, run
\begin{verbatim}
git clone https://github.com/ogiekako/hull-lean.git
cd hull-lean
git checkout --detach e94e8cc233b757062d830943ac7d788752250bb8
bash check.sh
\end{verbatim}
The script fetches the pinned version of \texttt{conn-lean}, builds
the dependencies and checks 529 main modules and 9 auxiliary modules
with warnings treated as errors. It runs \verb|leanchecker --fresh|
separately on the two import groups and prints the axioms of
\texttt{Hull.classification}. The expected list is
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The square-packing reduction appears as a hypothesis in the theorem
statement in \texttt{Per/PerTM.lean}, so it does not appear in that list.

\end{document}